\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[inner=27mm,outer=27mm,top=25mm,bottom=26mm,headheight=14pt,headsep=12pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,enumitem,microtype,fancyhdr,xcolor}
\definecolor{linkink}{RGB}{17,76,98}
\usepackage[colorlinks=true,allcolors=linkink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Fast Exact Gaussian Elimination and LU Decomposition over the Integers},pdfauthor={Jianwei Li},pdfsubject={Bit complexity of exact linear algebra},
  pdfkeywords={Exact LU decomposition, Gaussian elimination, exact Cholesky decomposition, rank profile, bit complexity, MSC 2020 68W30 15A23 68Q25}}
\setlist[enumerate]{leftmargin=*,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{plain}
\newtheorem{extension}{Theorem}

\newtheorem{refinement}{Proposition}

\newcommand{\bits}{\operatorname{bits}}
\newcommand{\hff}{H_{\mathrm{ff}}}
\newcommand{\sff}{S_{\mathrm{ff}}}
\newcommand{\SO}{\widetilde O}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\LL}{\mathcal L}
\newcommand{\UU}{\mathcal U}
\newcommand{\op}[1]{\lVert #1\rVert}
\newcommand{\mx}[1]{\lVert #1\rVert_{\max}}
\newcommand{\sm}{\sigma_{\min}}
\newcommand{\I}{\mathcal I}
\newcommand{\ee}{\varepsilon}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\htq}{\operatorname{ht}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\algname}[1]{\textsc{#1}}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\step}[1]{\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\cost}{\mathcal B}

\newcommand{\F}{\mathbb F}
\newcommand{\nnz}{\operatorname{nnz}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Rg}{\mathcal R}
\title{\vspace{-1.6em}\bfseries\LARGE Fast Exact Gaussian Elimination and\\[3pt] LU Decomposition over the Integers}
\author{Jianwei Li\\[1pt]\small\texttt{lijianweithu@gmail.com}}
\date{\normalsize 31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We determine the worst-case bit complexity of explicit LU decomposition
over the integers up to polylogarithmic factors. For an $n\times n$
matrix with $b$-bit entries, we compute both reduced rational and
fraction-free factors deterministically in $\SO(n^3b)$ bit operations
using classical matrix multiplication. For comparison, scalar
fraction-free elimination costs $\SO(n^4b)$, and direct modular
recovery with fast integer matrix multiplication gives a bound of
$\SO(n^{13/4+o(1)}b)$ once the pivot order is known.

The lower bound is robust. For every $b\ge1$ and $n\ge r\ge128$,
some rank-$r$ input forces \emph{each} rational factor to occupy
$\Omega(nr^2b)$ bits under every valid row and column pivot order
and every invertible rational diagonal rescaling. We count separately
written entries in lowest terms.

For positive definite inputs and $b\ge2$, exact Cholesky decomposition
in the given order also has worst-case bit complexity
$\widetilde\Theta(n^3b)$. We encode each entry by its sign and reduced
square. The lower bound holds even for matrices with at most four
nonzeros per row and spectral condition number below ten.

Let $\hff$ be the maximum of $b$ and the entry bit lengths of the
fraction-free factors $\LL,\UU$ in the pivot order chosen by modular
elimination. Without knowing $\hff$, we compute both forms in
$\SO_\ee(n^{9/4+\ee}\hff)$ bit operations for every fixed $\ee>0$.
This matches the integer matrix multiplication bound when
$\hff=\SO(b)$.

At unknown rank $r$ the cost is $\SO((n^{2+o(1)}+nr^2)b)$.
We attain $\SO((n^2+nr^2)b)$ outside a narrow range near $\sqrt n$,
and at every rank when leading squares capture enough of the rank
of the corresponding rows and columns. This includes all semidefinite
inputs and certain low-rank perturbations.
For arbitrary matrices, attaining this bound at all ranks is
equivalent to verifying $n\times k$ by $k\times n$ integer products
in $\SO((n^2+nk^2)b)$ bit operations for every $1\le k\le n$.
\end{abstract}

\noindent\textbf{Keywords.} Exact Gaussian elimination, LU decomposition,
Cholesky decomposition, rank profile, product verification, bit complexity.

\smallskip
\noindent\textbf{Mathematics Subject Classification (2020).}
Primary 68W30. Secondary 15A23, 68Q25.

\section{Introduction}\label{sec:intro}

How much does it cost to write down the exact factors produced by
Gaussian elimination? For an $n\times n$ matrix with $b$-bit integer
entries, the worst-case answer is $\widetilde\Theta(n^3b)$ bit
operations. Our deterministic algorithm computes both standard
normalizations in this time. Even if the algorithm chooses all
pivots and rescales the factors, writing either rational factor
alone can require $\Omega(n^3b)$ bits.

\step{Why the upper bound is cubic.}
One elimination step contributes just one column of $L$ and one row
of $U$. Recording all trailing matrices can require $\Omega(n^4b)$
bits (Corollaries~\ref{cor:trailing} and~\ref{cor:rattrail}).
We recover the required rows and columns directly by sharing
orthogonal projections across successive steps.

\step{Why the lower bound survives cancellation.}
Large minors alone would not suffice. Fraction-free factors can
have large common divisors~\cite{MJK}. We bound the sizes of ratios
within a row or column, which are invariant under rescaling.
One input works simultaneously for all pivot orders and both
factors (Theorem~\ref{thm:lower}).

\step{When fast multiplication helps.}
Once we know the rank $r$, we can certify a candidate product of
rank at most $r$ on just $r$ rows and $r$ columns whose intersection
is nonsingular. This lets us stop lifting as soon as both factors
are exact (Propositions~\ref{prop:adaptive} and~\ref{prop:rational}).

\subsection{The output}\label{sec:output}

Let $A\in\Z^{m\times n}$ have rank $r$ over $\Q$, with $|A_{ij}|<2^b$
and $b\ge1$. Read the columns from left to right. The indices
of the columns that increase the rank form the \emph{column rank profile}
$J=(j_1,\ldots,j_r)$. We return $r$, $J$, a row permutation $P$ and
two forms of the same decomposition,
\begin{equation}\label{eq:target}
                  PA=LU=\LL D^{-1}\UU .
\end{equation}
Here $L\in\Q^{m\times r}$ is unit lower trapezoidal and
$U\in\Q^{r\times n}$ is in echelon form with pivots in columns $J$.
The integer factors $\LL,\UU$ consist of signed bordered minors.
Each diagonal entry of $D$ is the product of two consecutive pivot
minors (Section~\ref{sec:basic}). At rank zero we return $P=I_m$
and empty factors.

\step{Explicit factors.}
We write each entry in full, including repetitions. Integers use
signed binary and rationals use lowest terms with positive denominators.

\step{Prefixes.}
Step $i$ gives column $i$ of both lower factors, row $i$ of both
upper factors and $D_{ii}$. A request for $s$ steps returns the
first $q=\min(s,r)$ steps with their pivot indices and a consistent
row order. If $r<s$, we also return the rank.

\subsection{Cost of explicit LU}\label{sec:results}

We count bit operations, including addressing and data movement,
on a logarithmic-cost random-access machine. Each input entry has
$b$ magnitude bits and one sign bit. An indexed read costs $\SO(b)$.
All logarithms are binary and $\SO$ hides powers of $\log(2mnb)$.
Subscripts indicate fixed parameters. Write
$h=b+\lceil\log(2\max(m,n))\rceil$ and $\theta=9/4+\ee$ for
$0<\ee<3/4$.

For square matrices, reading the input and writing the factors give
the target cost
\[
                  \cost(n,r,b)=(n^2+nr^2)b .
\]
Only the input term carries a possible overhead. For an order $N$ put
\begin{align}
 \Lambda(N)&=(\log(2N))^{3/5}(\log\log(4N))^{2/5},\nonumber\\
 \tau(N)&=N^{1/2-\delta_N},\qquad
 E(N)=2^{\Theta(\Lambda(N))},\qquad F(N)=E(N)^{1+o(1)},\nonumber\\
 K(N)&=\lceil\sqrt{N F(N)}\rceil,\label{eq:scales}\\
 \Phi(N,t)&=\min\big\{1+t/\tau(N),\ E(N)(1+t/\sqrt N),\ F(N)\big\}.
 \label{eq:phi}
\end{align}
Section~\ref{sec:product} gives explicit formulas for $E,F$ and $\delta_N$. As $N$ grows,
\[
 \delta_N=\Theta\big((\log\log\log N/\log\log N)^{2/3}\big),\qquad
 \tau(N)=N^{1/2-o(1)},\quad K(N)=N^{1/2+o(1)}.
\]

\begin{theorem}[Worst-case optimal explicit LU]\label{thm:full}
Explicit LU on square inputs takes $\widetilde\Theta(n^3b)$
deterministic bit operations in the worst case. Classical matrix
multiplication suffices for the upper bound.

More precisely, a deterministic algorithm computes~\eqref{eq:target} for an $n\times n$
integer matrix of unknown rank in
\begin{equation}\label{eq:full}
     \SO\big((n^2\Phi(n,r)+nr^2)b\big)
     \ \subseteq\ \SO\big((n^2\,2^{O(\Lambda(n))}+nr^2)b\big)
\end{equation}
bit operations. This is $\SO(\cost(n,r,b))$ when $r\le\tau(n)$
or $r\ge K(n)$. For a prefix of $s$ steps, replace $r$ by $q=\min(s,r)$.

For an $m\times n$ matrix with $u=\min(m,n)$, the first $s$ steps cost
\begin{equation}\label{eq:rectfull}
    \SO\big((mn\,\Phi(2u,q)+(m+n)q^2)b\big)
    \ \subseteq\ \SO_\ee\big((mn\,u^\ee+(m+n)q^2)b\big).
\end{equation}
Taking $s=u$ gives the full decomposition. Given the first $s$
pivot columns, $1\le s\le r$, computing these steps costs $\SO((m+n)s^2b)$.

The algorithm allows a prescribed valid row order, exact partial
pivoting or the least eligible original row index. The last rule
also gives the rank profile matrix for complete LU.
\end{theorem}

\step{When is this optimal?}
The input and output terms balance at $r=\sqrt n$.
Proposition~\ref{prop:width} uses the actual product width to replace
$\Phi$ by $\Phi_*\le\Phi$. For $n\ge2$ and fixed $0<c\le1$, the resulting
bound is $\SO_c(\cost(n,r,b))$ whenever
\[
     r\le \tau_c(n) \quad\text{or}\quad r\ge K_*(n),
     \qquad \tau_c(N)=N^{1/2-c\delta_N}.
\]
Here $\tau_1=\tau$. For $c<1$ the low-rank range grows by a factor
$n^{(1-c)\delta_n}$, larger than any fixed power of $\log n$.
The high-rank cutoff $K_*(n)$ sharpens $K(n)$ for the same $E(n)$.
Both are sufficient bounds of order $\sqrt n\,E(n)^{1/2+o(1)}$.
At $r=\lfloor\sqrt n\rfloor$ our upper bound still contains $E(n)$.

\step{When the rank is unknown.}
Given the pivot columns, recovering the factors costs
$\SO(nr^2b)$. Finding these columns accounts for the remaining gap.
Theorem~\ref{th:eq} shows that attaining the target at every rank
is equivalent to deterministic verification of a proposed product
$XY=Z$ of inner dimension $k$ in $\SO(\cost(n,k,b))$ bit operations
for every $k$. The reduction to verification uses at most one call
of width at most $(1+\xi)r$ for any fixed $0<\xi\le1$.

Two classes attain the target throughout the gap. The first permits
scattered blocks of high rank (Theorem~\ref{th:scattered}). The
second requires that at every order $t$ the leading square have
rank within $a(n)=n^{1-o(1)}$ of both the first $t$ rows and
the first $t$ columns (Theorem~\ref{th:inertia}). It includes
semidefinite matrices plus perturbations of rank at most $a(n)$.
Neither the rank nor the decomposition is needed.

\step{Exact Cholesky decomposition.}
For a symmetric positive definite matrix, the pivot order is known
and every pivot is positive. The same minors give the sign and
rational square of each entry of the Cholesky factor. For $b\ge2$
this gives a worst-case optimal $\SO(n^3b)$ algorithm in the given
order (Corollary~\ref{cor:chol}). The matching lower bound needs
a separate construction. In Theorem~\ref{thm:chol-lower} the graph
of the input is a tree. Eliminating a path first produces many
nonzero entries so small that their squared values need long
denominators even after reduction.

\subsection{Compact storage and exact queries}

For the rest of the introduction take $m=n$ unless stated otherwise.
A compact representation lets us recover a single entry, an entire
step or a prefix on demand. Its construction costs at most
$\SO_\ee(n^\theta b)$, even at full rank.

For the sharper bound, set $a_t=\log t/\log n$ for $1\le t\le n$
(with $a_1=0$ if $n=1$), $\rho=\max(1,r)$ and
\[
 f(a)=\begin{cases}2&0\le a\le1/2,\\
                   1+a+1/(4a)&1/2<a\le1 .
       \end{cases}
\]
Section~\ref{sec:skinny} gives three ways to find the profile.
We use the least of their costs,
\begin{equation}\label{eq:budget}
 C_\ee(n,r)=\min\{n^2\Phi(n,r)+nr^2,\ n^2\rho^{a_\rho/4+\ee},\
                        n^{f(a_\rho)+\ee}\}\le n^\theta .
\end{equation}

\begin{theorem}[Prefixes and exact queries]\label{thm:prefix}
In $\SO_\ee(C_\ee(n,r)b)$ deterministic bit operations we can encode
both factorizations in~\eqref{eq:target}, including $P$ and $J$.
We store the pivot rows and columns of $PA$ and their indices.
Given $n$ and $b$, this takes $O(1+nrb)$ bits, optimal in the worst
case up to a constant factor for $r\ge1$.

At step $i$, one entry costs $\SO_\ee(i^\theta b)$ bit operations
to recover and the entire step costs $\SO_\ee(n i^{1+a_i/4+\ee}b)$.

For $1\le s\le r$ we can also return the first $s$ steps explicitly
and encode the full factorization with the same $P$ in
\begin{equation}\label{eq:prefix}
                \SO_\ee\big((C_\ee(n,r)+ns^2)b\big)
\end{equation}
bit operations. We can fix $P$ before learning $s$ and answer a
later prefix request in $\SO(ns^2b)$ additional bit operations.
\end{theorem}

\subsection{Faster recovery when the factors are small}\label{sec:heightintro}

The cubic bound allows for minors with $\Theta(nb)$ bits. We can
often stop much earlier. Fix the row order from
Section~\ref{sec:prime}, chosen by elimination modulo a prime that
preserves the independence of the profile columns. All heights
below refer to this order. We use $\bits(z)=\max\{1,\lceil\log(1+|z|)\rceil\}$
for an integer $z$ and put
\[
 \hff=\max\big\{b,\ \bits(z):z\text{ is an entry of }\LL,\UU
                        \text{ or a pivot minor }\Delta_i\big\}.
\]

\begin{refinement}[Adaptive recovery of both forms]\label{prop:adaptive}
For unknown rank $r\ge1$ we can compute~\eqref{eq:target}
deterministically in
\begin{equation}\label{eq:adaptive}
 \SO_\ee\!\left(C_\ee(n,r)b+
        \min\{nr^2b,\ nr^{\theta-1}\hff\}\right)
\end{equation}
bit operations without knowing $\hff$.
\end{refinement}

At full rank the cost is
$\SO_\ee(\min\{n^3b,n^\theta\hff\})$.
In particular, if $\hff=\SO(b)$, both explicit forms fit the
integer matrix multiplication bound $\SO_\ee(n^{9/4+\ee}b)$.
This includes totally unimodular inputs, since all their minors
belong to $\{0,1,-1\}$. More generally, for fixed $0<\eta<3/4$,
the bound is subcubic in $n$ when $\hff=O(n^{3/4-\eta}b)$ and
$0<\ee<\eta$.

The reduced rational factors can be small even when the minors
are large. For a rational matrix $M$, let $a(M)$ and $c(M)$ be the
maximum bit lengths of the least common denominators of its
individual rows and columns, respectively. A zero row or column
has denominator one. For each of $L$ and $U$ we may choose the
less expensive orientation independently. Let $H$ be the maximum
of $b$, the bit lengths of all reduced numerators and denominators
in $L,U$, and the two numbers
\[
           \min\{a(L),c(L)\},\qquad \min\{a(U),c(U)\}.
\]
By~\eqref{eq:out}, each lower column and each upper row already has
a common denominator given by a pivot minor. Thus $H\le\hff$.
Write $\sff$ for the total bit length of $\LL,\UU$ and the diagonal
of $D$, including zeros in the two factors.

\begin{refinement}[Rational recovery and integer expansion]\label{prop:rational}
For unknown rank $r\ge1$ we can compute $P,J,L,U$ in
\begin{equation}\label{eq:rational}
             \SO_\ee\!\left(C_\ee(n,r)b+nr^{\theta-1}H\right)
\end{equation}
deterministic bit operations without knowing $H$. Returning
the integer factors as well adds $\SO(\sff)$ to this bound.
\end{refinement}

Sections~\ref{sec:adaptive} and~\ref{sec:rational} prove these
bounds. We double the working precision and certify each candidate
by exact rank tests on the pivot rows and columns. The tests also
explain why the common denominators enter~\eqref{eq:rational}.
Proposition~\ref{prop:compactwidth} sharpens the preprocessing term
in both bounds. At rank zero a single scan suffices.

\subsection{Output size and the cost of a prefix}

The lower bounds depend on which pivot orders and rescalings we allow.

\begin{theorem}[Output size]\label{thm:lower}
Let $n\ge r\ge128$. Each part gives a rank-$r$ input that works
simultaneously for all indicated prefix lengths and pivot orders.
We count separately written binary entries.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{it:rat} For $b\ge b_0(r)=\Theta(r)$ an explicit family
forces $\Omega(ns^2b)$ bits in the first $s$ rows of $U$ for every
$1\le s\le r$, every valid row and column pivot order and every
nonzero rational rescaling of the rows.
\item\label{it:int} For every $b\ge1$ the first $s$ rows of the
standard integer factor $\UU$ can require $\Omega(ns^2b)$ bits for
all $1\le s\le r$ and all row and column pivot orders.
\item\label{it:all} For every $b\ge1$, each of $U$ and $L$ can
require $\Omega(nr^2b)$ bits under arbitrary row and column pivoting
and rational diagonal scaling. On the same input the first $s$ rows
of $U$ and the first $s$ columns of $L$ each require $\Omega(ns^2b)$
bits whenever $b\ge C\log(2r/s)$ for an absolute $C$.
\item\label{it:fixed} With the column order fixed, for every $b\ge1$
the first $s$ rows of $U$ can require $\Omega(ns^2b)$ bits for every
$1\le s\le r$, every valid row order and every nonzero rational
rescaling of these rows.
\end{enumerate}
\end{theorem}

Parts~\ref{it:rat} and~\ref{it:int} give explicit rank cutoffs.
Parts~\ref{it:all} and~\ref{it:fixed} are existence results with
absolute constants. The rational bounds allow one common denominator
per upper row if all numerators are written out.

For short prefixes, column order makes a difference. If
$s\le\log r/(15b)$, the best choice of both pivot orders reduces
the worst-case size of the rational prefix to $\Theta(nsb)$
(Theorem~\ref{thm:short}). For full LU with a supplied rank cap $R$,
the optimal worst-case cost over $r\le R$ is
$\SO((mn+(m+n)R^2)b)$ (Theorem~\ref{thm:cap}).

\step{How many steps fit in matrix multiplication time?}
The answer comes from comparing the output term $ns^2b$ with the
available multiplication bound $n^{9/4+\ee}b$. This gives a second
threshold, distinct from the input--output balance at $\sqrt n$.

\begin{corollary}[Rank and prefix thresholds]\label{cor:threshold}
Fix $0<\ee<3/4$. The largest $\alpha\in[0,1]$ for which
$\SO_\ee(n^\theta b)$ bit operations suffice for explicit LU on
all inputs of rank $r\le n^\alpha$ is
\[
                   \alpha=\frac{\theta-1}{2}
                          =\frac58+\frac{\ee}{2}.
\]
The largest exponent that works for every fixed $\ee>0$ is $5/8$.
The same thresholds hold for the number of explicit steps on
full-rank inputs. Both are sharp even at $b=1$ in the original
column order.
\end{corollary}
\begin{proof}
Write $t=r$ for complete LU and $t=s$ for a full-rank prefix.
The input term in~\eqref{eq:full} is $n^{2+o(1)}b$ up to logarithms.
For $t\le n^\alpha$ the output term fits whenever $1+2\alpha\le\theta$.
For $t=\lfloor n^\alpha\rfloor$,
Theorem~\ref{thm:lower}\ref{it:fixed} forces
$\Omega(n^{1+2\alpha}b)$ output bits, even at $b=1$.
Any fixed excess in the exponent dominates every polylogarithm.
For $\alpha=5/8+\eta$ with $\eta>0$, take
$0<\ee<\min(2\eta,3/4)$.
\end{proof}

The corollary makes no claim about the optimal exponent for matrix
multiplication.

\subsection{Comparison with previous work}\label{sec:prior}

\step{Explicit factors.}
Bareiss elimination~\cite{Bareiss} uses exact integer divisions.
Zhou and Jeffrey~\cite{ZJ} developed a fraction-free LU form with
a separate diagonal factor. By Hadamard's inequality the scalar
updates operate on $O(nh)$-bit integers. Thus $O(n^3)$ updates
give $\SO(n^4b)$ with fast integer arithmetic.

Storjohann~\cite[Algorithm 2.14 and Proposition 2.15]{Stor}
computes a fraction-free Gauss transform. At precision $B=O(nh)$,
substituting the multiplication cost $\SO_\ee(n^{9/4+\ee}B)$
of~\cite[Section 4.3]{Pass} gives $\SO_\ee(n^{13/4+\ee}b)$ for
the transform. The uniform bound of Ye and Zhang~\cite[Proposition
B.1]{YZ} replaces $\ee$ by $o(1)$. For both explicit LU factors,
Section~\ref{sec:direct} derives the same bounds by modular recovery once the pivot order
is known.

\begin{table}[!htb]
\centering\small
\caption{Worst-case bit bounds on square inputs. The first three
rows combine existing methods with fast arithmetic. Modular recovery
assumes a known pivot order. The Cholesky bound uses the given
order and separately encoded signs and squares.}\label{tab:costs}
\renewcommand{\arraystretch}{1.18}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Method or lower bound & Bit cost & Basis for the comparison\\
\midrule
Scalar elimination & $\SO(n^4 b)$ & Bareiss~\cite{Bareiss}\\
Gauss transform & $\SO_\ee(n^{13/4+\ee}b)$ & \cite{Stor,Pass}\\
Gauss transform & $\SO(n^{13/4+o(1)}b)$ & \cite{Stor,YZ}\\
Direct modular LU & $\SO(n^{13/4+o(1)}b)$ & Section~\ref{sec:direct}, \cite{YZ}\\
\midrule
\textbf{Explicit LU} & $\boldsymbol{\SO(n^3b)}$ & Theorem~\ref{thm:full}\\
Either rational factor & $\Omega(n^3b)$ & Theorem~\ref{thm:lower}\,\ref{it:all}\\
Exact Cholesky ($b\ge2$) & $\widetilde\Theta(n^3b)$ & Theorem~\ref{thm:chol-lower}, Corollary~\ref{cor:chol}\\
\bottomrule
\end{tabular*}
\end{table}

\step{Rank and partial output.}
Jeannerod, Pernet and Storjohann~\cite{JPS} give rank-sensitive
field operation counts for the CUP decomposition. Our bit bounds
also count coefficient growth and output. Table~\ref{tab:ranks}
compares profile computation, explicit LU and prefix queries.
Corollary~\ref{cor:optimal} gives the lower bound
$\Omega(\cost(n,r,b))$ at unknown rank, including input inspection.
With a supplied cap $R$, the worst case uses $R$ in place of $r$.

\begin{table}[!htb]
\centering\small
\caption{Deterministic bit bounds for $n\times n$ matrices.
Here $q=\min(s,r)$, $0<c\le1$ is fixed and $\Phi_*=\min\{\Phi,G\}$
as in Section~\ref{sec:width}. Direct modular recovery uses known
pivot indices. The last two rows assume $\hff=\SO(b)$.}\label{tab:ranks}
\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Task & Bit operations & Reference\\
\midrule
Rank and column profile & $\SO_\ee(n^{9/4+\ee}b)$ & \cite[Thm.~1.2]{ZW}, \cite{Pass}\\
Direct modular prefix, $s\le r$ & $\SO_\ee(ns^{9/4+\ee}b)$ & Section~\ref{sec:direct}\\
\midrule
LU at unknown rank & $\SO((n^2\Phi_*(n,r)+nr^2)b)$ & Proposition~\ref{prop:width}\\
$r\le\tau_c(n)$ or $r\ge K_*(n)$ & $\SO_c((n^2+nr^2)b)$ & Proposition~\ref{prop:width}\\
LU with cap $R$ & $\SO((n^2+nR^2)b)$ & Theorem~\ref{thm:cap}\\
Scattered exceptions & $\SO((n^2+nr^2)b)$ & Theorem~\ref{th:scattered}\\
Leading rank condition & $\SO((n^2+nr^2)b)$ & Theorem~\ref{th:inertia}\\
First $s$ steps & $\SO((n^2\Phi_*(n,q)+nq^2)b)$ & Proposition~\ref{prop:width}\\
Known pivot columns, $s\le r$ & $\SO(ns^2b)$ & Proposition~\ref{prop:known}\\
\midrule
Small factors, any rank & $\SO_\ee(n^{9/4+\ee}b)$ & Proposition~\ref{prop:adaptive}\\
Small factors, $r=\lfloor n^{3/4}\rfloor$ & $\SO(n^{25/12}E(n)b)$ & Propositions~\ref{prop:adaptive},~\ref{prop:compactwidth}\\
\bottomrule
\end{tabular*}
\end{table}

Birmpilis, Labahn and Storjohann~\cite[Theorem 22]{BLS} reduce
nonsingular system solving to matrix multiplication. Zhou and
Wang~\cite[Theorem 1.2]{ZW} compute the rank, column rank profile
and signed determinant, and solve a system with one right-hand
side, deterministically in $\SO_\ee(n^\theta b)$ for $b$-bit data.
We use their algorithms on small matrices. Taking the internal
exponent $9/4+\ee/2$ leaves $\ee/2$ to absorb subpolynomial factors.
The rank and determinant alone do not specify the successive pivot
rows and columns required for explicit LU.

\subsection{Proof outline}

\step{Recover the factors.}
A pivot row, a pivot column and two consecutive pivot minors
determine one step of both factorizations. We use the finite abelian
group pairing and its restriction maps from exact
orthogonalization~\cite{LiQR}. For LU, we share projections
onto the orthogonal complement of earlier pivot rows and later
coordinate vectors. This works even when the row choices are adaptive.
The projections stay bounded, and exact division recovers the
Schur entries (Sections~\ref{sec:basic}--\ref{sec:rows}). Choosing
the least eligible row also gives the rank profile matrix~\cite{DPS}.

\step{Find the pivot columns.}
Section~\ref{sec:complete} splits the columns in half recursively.
Once we know the left pivots, we compute their dot products with
the right half in one batch~\cite{ABZ}. Storing projection corrections
separately makes the cost of each new test depend on the number
of earlier pivots. This proves the fixed-$\ee$ bound without a
fast square rank algorithm.

\step{Certify a rank bound.}
Section~\ref{sec:unknown} first guesses a rank cap. If the cap holds,
folded evaluation maps~\cite{FG} preserve the required dependencies.
We check a modular product built from the candidate columns. A match
bounds the rank by twice the number of candidates. A mismatch
disproves the cap. Two thin multiplication algorithms~\cite{thin,Pei}
give~\eqref{eq:phi}.

\step{Reduce LU to verification.}
For $q$ independent columns $C$, choose rows $I$ with $W=C[I,:]$
invertible. The interpolant $CW^{-1}A[I,:]$ agrees with $A$ on
the selected rows and columns. Its difference from $A$ has rank
$r-q$. Section~\ref{sec:verify} tests integrality and, when the test
passes, writes the interpolant as a product of short integer matrices
of inner dimension at most $q+\lfloor\xi q\rfloor$ for any fixed
$0<\xi\le1$. At most one verification call is needed.

The choice of $I$ controls the entry lengths. Shah and
Urschel~\cite{ShahU} bound expected growth under volume sampling for
nonsingular real matrices. For rectangular column bases,
Appendix~\ref{app:small} uses maximum-volume exchanges~\cite{MaxVol}
and rounding to bound growth by a quasipolynomial at every prefix.
For verification a single selection gives $\op{CW^{-1}}_2\le6n$.

Sections~\ref{sec:local}--\ref{sec:limits} use block ranks,
bivariate evaluation~\cite{FS} and coding methods~\cite{BGGW} to
verify products and recover missing entries. They also identify
limitations of these tests. Section~\ref{sec:encoding} combines Smith
generators~\cite{ZW} and rectangular products~\cite{ABZ} for exact
queries. It also gives the adaptive algorithms for explicit factors
and bounds the cost of converting reduced rationals to integers.
Section~\ref{sec:lower} proves the LU output bounds.
Section~\ref{sec:chol} treats exact Cholesky decomposition.

\section{Elimination identities}\label{sec:basic}

The pivot row and column of the residual form a \emph{pivot cross}.
Its entries are ratios of signed minors.

For ordered index lists $I,J$, let $B[I,J]$ denote the corresponding
submatrix. Write $I+u$ to append $u$ to $I$, and use a colon for the
full index range. Set $B=PA$, $I_k=(1,\ldots,k)$ and
$J_k=(j_1,\ldots,j_k)$. Put
\[
 W_k=B[I_k,J_k],\qquad \Delta_k=\det W_k,\qquad \Delta_0=1 .
\]
Assume $\Delta_i\ne0$ for $1\le i\le s$. After $k$ steps the
residual, with zeros in the eliminated rows and columns, is
\begin{equation}\label{eq:schur}
 S_0=B,\qquad S_k=B-B[:,J_k]W_k^{-1}B[I_k,:]\quad (k\ge1).
\end{equation}
At step $i=k+1$ write $c=S_k[:,j_i]$ and $a=S_k[i,:]$.

\begin{lemma}[One pivot]\label{lem:pivot}
For $i=k+1\le s$, the pivot and the new residual satisfy
\begin{equation}\label{eq:update}
 c_i=a_{j_i}=\frac{\Delta_i}{\Delta_k},\qquad
 S_i=S_k-\frac{ca}{c_i}.
\end{equation}
The corresponding factor entries are
\begin{equation}\label{eq:out}
 \begin{aligned}
 L[:,i]&=c/c_i, & U[i,:]&=a,\\
 \LL[:,i]&=\Delta_k c, & \UU[i,:]&=\Delta_k a,
       &D_{ii}&=\Delta_k\Delta_i .
 \end{aligned}
\end{equation}
The entries of $\LL,\UU$ are signed minors of order $i$. Thus
$L[:,i]=\LL[:,i]/\Delta_i$ and $U[i,:]=\UU[i,:]/\Delta_k$.
\end{lemma}
\begin{proof}
The bordered determinant identity gives
\begin{equation}\label{eq:border}
        \Delta_k S_k[u,v]=\det B[I_k+u,J_k+v] .
\end{equation}
Repeated indices give zero. Setting $(u,v)=(i,j_i)$ gives the pivot.
Eliminating $W_i$ in two stages, first $W_k$ and then $c_i$, gives
the residual in~\eqref{eq:update}.

Both scalings in~\eqref{eq:out} give the rank-one term $ca/c_i$.
The first $k$ entries of $c$ vanish. So do the entries of $a$
before $j_i$, since $B[:,J_k]$ spans all earlier columns. At $s=r$
$B[:,J_r]$ spans $B$, so $S_r=0$. Summing the updates
gives~\eqref{eq:target}.
\end{proof}

For $s<r$ the updates sum to $B-S_s$. In both cases we need only
the pivot crosses and signed determinants. Hadamard's inequality
bounds the bit length of every order-$i$ minor, including $\Delta_i$,
by $O(ih)$. Step $i$ converts $O(m+n)$ scalars, one column and
one row together with the diagonal data. Fast multiplication,
division and gcd~\cite{BZ} give $\SO((m+n)ib)$ bit operations
including fraction reduction, or $\SO((m+n)s^2b)$ through step $s$.

\begin{example}[Skipped columns and a negative determinant]\label{ex:sign}
Let
\[
 B=\begin{pmatrix}-2&-4&1\\1&2&2\\3&6&-1\end{pmatrix}.
\]
The profile is $(1,3)$. Since $\Delta_1=-2$ and $\Delta_2=-5$,
the second pivot is $5/2$. The rational factors are
\[
 L=\begin{pmatrix}1&0\\-1/2&1\\-3/2&1/5\end{pmatrix},\qquad
 U=\begin{pmatrix}-2&-4&1\\0&0&5/2\end{pmatrix}.
\]
The integer factors have second upper row $(0,0,-5)$, second
lower column $(0,-5,-1)^T$ and $D_{22}=10$.
\end{example}

\section{Exact recovery from two panels}\label{sec:panels}

In this section $n$ is the square order, or an upper bound on both
dimensions for a rectangular input. We store the first $s$ pivot
columns and rows as two panels. They determine all $s$ pivot crosses.
Assume
$\Delta_i\ne0$ for $1\le i\le s$ and fix a known power of two $M$ with
\begin{equation}\label{eq:bound}
       \mx{S_k}<M/2\quad(0\le k<s),\qquad
       \log M=O(b+\log^2(2n))
\end{equation}
where $\mx{X}$ denotes the largest absolute entry of $X$. Each
entry of $S_k/M$ then equals its centered residue modulo one.
Appendix~\ref{app:small} constructs a suitable row order.
Section~\ref{sec:rows} uses bounded projections to dispense
with~\eqref{eq:bound}.

\subsection{Restricting a pairing}

For $G=\bigoplus_{\nu=1}^{m}\Z/d_\nu\Z$, $d_\nu\ge2$, let
$N=|G|=\prod_\nu d_\nu$ and define the pairing
\begin{equation}\label{eq:pair}
       \pair{x}{y}_G=\sum_{\nu=1}^m \frac{x_\nu y_\nu}{d_\nu}
                        \pmod 1\quad\text{in }\Q/\Z.
\end{equation}
Use least nonnegative representatives for the coordinates.
The empty list represents the trivial group. For $y\in G$, write
$\ord(y)$ for its additive order and
$y^\perp=\{x\in G:\pair{x}{y}_G=0\}$.

\begin{lemma}[Pairing restriction, {\cite[Lemma 2]{LiQR}}]\label{lem:restrict}
Given $G$ and $y\in G$, one can construct a product $H$ of cyclic groups
with $|H|=N/\ord(y)$, an isomorphism $\phi:y^\perp\to H$ and a surjection
$\psi:G\to H$ with kernel $\langle y\rangle$ such that
\[
          \pair{\phi(x)}{\psi(z)}_H=\pair{x}{z}_G
              \qquad (x\in y^\perp,\ z\in G).
\]
For $\lambda=1+\lceil\log N\rceil$, the construction and each map
evaluation take $\SO(\lambda)$ deterministic bit operations.
\end{lemma}

Appendix~\ref{app:pair} proves the cost bound for both maps.
To evaluate a pairing in $\SO(\lambda)$ bit operations, use a
balanced tree with leaves $(x_\nu y_\nu\bmod d_\nu,d_\nu)$.
Merge two nodes by
\[
       (a,d),(a',d')\longmapsto
       ((ad'+a'd)\bmod dd',\,dd').
\]
The tree has $O(\log(2\lambda))$ levels, each with total operand
length $O(\lambda)$. The root denominator is $N$ even if the
$d_\nu$ share factors.

\subsection{Updating one panel}\label{sec:onepanel}

Start with an integer panel $Y$ of size $O(n)\times s$. After $k$
pivots write $\Delta_k$ for their signed product, a minor of the
initial panel in our applications. For the current $F=Y/M$ store
one group element $x_u$ per row and $y_v$ per column, maintaining
\begin{equation}\label{eq:inv}
          F_{uv}\equiv\pair{x_u}{y_v}_G\pmod1,\qquad
          |G|=N=M^{s-k}|\Delta_k|.
\end{equation}
Start with $G=(\Z/M\Z)^s$, the input rows modulo $M$ and the
coordinate vectors for the columns. No symmetry is required.

At a nonzero pivot $(u,v)$, recover the integers
\begin{equation}\label{eq:gf}
        g=NF[:,v],\qquad f=NF[u,:],\qquad
        t=g_u=f_v,\qquad N'=|t|.
\end{equation}
Since all denominators divide $N$ and $|F_{uv}|<1/2$
by~\eqref{eq:bound}, centering the root numerator modulo $N$
gives~\eqref{eq:gf} exactly. For $i=k+1$ the pivot formula gives
\[
       t=M^{s-i}\sgn(\Delta_k)\Delta_i,\qquad
       N'=M^{s-i}|\Delta_i|.
\]

\begin{lemma}[Restoring the group order]\label{lem:update}
Two applications of Lemma~\ref{lem:restrict} give a representation
of $F'=F-gf/(Nt)$ on a group of order $N'$. The update, including
\eqref{eq:gf}, costs $\SO(n(1+\log N+\log N'))$ bit operations.
\end{lemma}
\begin{proof}
The pivot $t/N$ gives the Schur update $F'$. Encode its correction
by appending a cyclic factor of order $NN'$ with row coordinates
$-\sgn(t)g$ and column coordinates $f$, reduced modulo $NN'$.
They contribute $-gf/(Nt)$ modulo one. Both pivot coordinates
have magnitude $N'$ before reduction, hence order $N$. All old
orders divide $N$, so both augmented pivot elements have order $N$.

We now reduce the group order from $N^2N'$ to $N'$.
Since the pivot column of $F'$ vanishes, every row element is
orthogonal to its column element. Apply $\phi$ to the rows and
$\psi$ to the columns. The group order drops to $NN'$, and
injectivity of $\phi$ preserves the pivot row's order $N$.
The pivot row also vanishes, so we can exchange rows and columns
and repeat the restriction. This gives order $N'$ and preserves
all residual pairings.

Each restriction acts on $O(n)$ elements and is constructed once.
The largest group has order $N^2N'$, giving the stated cost.
\end{proof}

\subsection{Computing the two factors}\label{sec:two}

Use one panel for each side of the pivot cross.
\begin{equation}\label{eq:panels}
                    Y_1=B[:,J_s],\qquad Y_2=B[I_s,:]^T .
\end{equation}
Each panel has $s$ columns and at most $n$ rows. Pivot at $(i,i)$
in $Y_1$ and $(j_i,i)$ in $Y_2$. At step $i=k+1$, induction on~\eqref{eq:update}
gives the panels $S_k[:,J_s]$ and $S_k[I_s,:]^T$ with common
pivot $\Delta_i/\Delta_k$. Their columns $g$ in~\eqref{eq:gf}
are multiples of $c$ and $a^T$. Each update uses its own row $f$.

\begin{center}
\begin{minipage}{0.96\linewidth}
\hrule\smallskip
\noindent\textbf{Algorithm 1.} \algname{ExplicitPrefix}$(B,J_s,M)$
\smallskip\hrule\smallskip
\small
Initialize both representations in~\eqref{eq:panels} and set
$\Delta_0=1$. For $i=1,\ldots,s$, put $k=i-1$ and proceed as follows.
\begin{enumerate}
\item Center both pivot crosses as in~\eqref{eq:gf}. Denote the
columns by $g_1,g_2$ and the common pivot integer by $t$.
\item With $z=\sgn(\Delta_k)$ and $m=M^{s-i}$, compute
\[
  \LL[:,i]=z g_1/m,\qquad \UU[i,:]^T=z g_2/m,\qquad \Delta_i=z t/m .
\]
\item Write the integer factors for this step and $D_{ii}=\Delta_k\Delta_i$.
Write $\LL[:,i]/\Delta_i$ and $\UU[i,:]/\Delta_k$ in lowest terms.
\item Update each panel by Lemma~\ref{lem:update} using its own $g,f$.
\end{enumerate}
\smallskip\hrule
\end{minipage}
\end{center}

\begin{proposition}[Cost for a selected order]\label{prop:ordered}
Under~\eqref{eq:bound}, Algorithm~1 computes the first $s$ steps
of~\eqref{eq:target} in $\SO(ns^2b)$ bit operations.
\end{proposition}
\begin{proof}
Since $N/M=M^{s-i}|\Delta_k|$, equation~\eqref{eq:border} makes
all three divisions in step 2 exact. The sign $z$ matters even for a
positive pivot, as Example~\ref{ex:sign} shows. Lemma~\ref{lem:pivot}
gives the output at this step. Lemma~\ref{lem:update} preserves
\eqref{eq:inv} for the next step. The argument also covers $S_s\ne0$.

Hadamard's inequality gives $|\Delta_k|\le(\sqrt n\,2^b)^k$, so
$\log N,\log N'=O(s(b+\log^2(2n)))$. Updating $O(n)$ elements,
evaluating the pairings and converting the scalars cost $\SO(nsb)$
per pivot. The sum over $s$ pivots also covers initialization
and output.
\end{proof}

Using $s$ initial moduli instead of $n$ reduces the cost per
pairing from $\SO(nb)$ to $\SO(sb)$.

\section{Pivoting without a growth bound}\label{sec:rows}

Orthogonal projections stay bounded for every pivot order. We
project onto a line to identify the pivot column, then use a Gram
determinant to recover the signed minors. This permits adaptive
row selection.

\begin{proposition}[Ordered or adaptive pivots]\label{prop:known}
Given the indices of $s$ independent columns of an $m\times n$
matrix in a specified order, one can recover their pivot crosses and both
normalizations in~\eqref{eq:out} in $\SO((m+n)s^2b)$ deterministic
bit operations, using $\SO((m+n)sb)$ working bits apart from the
output. For the first $s$ profile columns this gives the LU prefix.

One may prescribe the row order, use exact partial pivoting or choose
the least eligible original row. With a prescribed order the algorithm
detects the first zero pivot.
\end{proposition}

\subsection{An implicit Gram matrix}

For the ordered columns $J_s$, form the labelled vectors
\[
 x_u=A[u,J_s]^T\quad (1\le u\le m),\qquad e_1,\ldots,e_s\in\Z^s .
\]
Give equal vectors distinct labels. For the least power of two
$M>2s\,2^{2b}$, use the vectors modulo $M$ on both sides of
$(\Z/M\Z)^s$. Their pairings represent the Gram matrix divided
by $M$ without forming it.

Choose $k$ independent constraints from these labels. Form $V$ with
their transposes as rows and put
\[
 \Pi_V=I-V^T(VV^T)^{-1}V,\qquad
 \Gamma_V=\det(VV^T),\qquad N=M^{s-k}\Gamma_V .
\]
For the empty list use $\Pi_V=I$, $\Gamma_V=1$. In a group of order
$N$, maintain two lists whose pairings give $x^T\Pi_V y/M$ modulo one.
The lists may differ after an update.

To add an independent constraint $v$, pivot at its two labels.
Independence gives $v^T\Pi_V v>0$. Orthogonal projection gives
\[
 |x^T\Pi_Vy|\le\op{x}_2\op{y}_2\le s\,2^{2b}<M/2 .
\]
Thus centering in~\eqref{eq:gf} is exact. Let $V'$ append $v^T$ to
$V$. The bordered Gram determinant identity gives the new group order
$Nv^T\Pi_Vv/M=M^{s-k-1}\Gamma_{V'}$. Lemma~\ref{lem:update} then
implements the projection formula
$\Pi_{V'}=\Pi_V-\Pi_Vvv^T\Pi_V/(v^T\Pi_Vv)$.

Each list has $m+s$ labels, and the initial group has $s$ cyclic
factors. Since $\log N=O(s(b+\log(2s)))$ by Hadamard's inequality,
each constraint costs $\SO((m+s)sb)$ bit operations.

\subsection{Sharing projections across steps}

Write $p_i$ for the original row selected at step $i$ and $v_i=x_{p_i}$.
Step $i$ projects off earlier rows and later coordinates. Every
step in an interval $[\ell,h']$ shares the constraints
\[
       v_1,\ldots,v_{\ell-1},\qquad e_{h'+1},\ldots,e_s .
\]
Start with $[1,s]$. For $\ell<h'$ put $j=\lfloor(\ell+h')/2\rfloor$.
\begin{enumerate}
\item Append $e_{j+1},\ldots,e_{h'}$ to a copy of the state.
Process $[\ell,j]$ and keep its pivot row indices and determinants.
\item Append $v_\ell,\ldots,v_j$ to the original state and process
$[j+1,h']$. Discard each state after its last use.
\end{enumerate}
The leading minor proves independence on the first $\ell-1$
coordinates for the left child and the first $j$ for the right.
In either case adjoining later coordinate vectors preserves
independence, as does taking any intermediate sublist. Stop at a
failed prescribed pivot before adding its row.

\step{Recovering a pivot column.}
At leaf $i$ order the constraints as
$v_1,\ldots,v_{i-1},e_{i+1},\ldots,e_s$. This leaves their row space
unchanged. Pair each $x$ with $e_i$ and center the numerator.
Since $k=s-1$, we obtain
\begin{equation}\label{eq:leaf}
 \begin{aligned}
 g_i(x)&=\Gamma_V x^T\Pi_V e_i
   =\det\left(\begin{bmatrix}V\\x^T\end{bmatrix}
               \begin{bmatrix}V\\e_i^T\end{bmatrix}^{\!T}\right)\\
 &=\Delta_{i-1}
    \det\left(\begin{bmatrix}v_1^T\\[-2pt]\vdots\\v_{i-1}^T\\x^T
                       \end{bmatrix}[:,1{:}i]\right).
 \end{aligned}
\end{equation}
The middle determinant follows by taking the Schur complement
of $VV^T$. For the last equality, expand the two determinants
separately. Moving each last row past $s-i$ coordinate rows
cancels the signs, including at $i=1$.

In particular $g_i(e_i)=\Delta_{i-1}^2$. By~\eqref{eq:border},
entry $u$ of the pivot column in original row order is
$g_i(x_u)/\Delta_{i-1}^2$.

For a prescribed order, use the specified row or report a zero pivot.
For adaptive pivoting choose $p_i$ with $g_i(v_i)\ne0$. Such a row
exists by independence of the first $i$ columns. For exact partial
pivoting maximize $|g_i(x_u)|$, breaking ties by original index. Compute
\[
 \Delta_i=g_i(v_i)/\Delta_{i-1},\quad D_{ii}=g_i(v_i),\quad
 \LL_{P(u),i}=g_i(x_u)/\Delta_{i-1},\quad
 L_{P(u),i}=g_i(x_u)/g_i(v_i),
\]
where $P(u)$ is the position of original row $u$. Use the signed
value of $\Delta_{i-1}$ in both integer divisions.

\begin{proof}[Completion of the proof of Proposition~\ref{prop:known}]
To recover the upper rows, form the $n$ length-$s$ columns
$A[(p_1,\ldots,p_s),j]$. Repeat the procedure on the transpose
with prescribed pivots $j_i$. Its leading blocks $W_i^T$ have the
same signed determinants. If $\widehat g_i(j)$ denotes its leaf
numerator, then
\[
       \UU_{ij}=\widehat g_i(j)/\Delta_{i-1},\qquad
       U_{ij}=\widehat g_i(j)/\Delta_{i-1}^2 .
\]
The unit diagonal of $L$ accounts for the two rational normalizations.
If the first pass fails at step $i$, run the second pass for $i-1$
steps to recover all completed crosses.

Each level adds at most $s$ constraints, and the leaves read $s$
columns of pairings. Replacing $m$ by $n$ for the transpose pass
and including the conversions of Section~\ref{sec:basic} gives the
time bound.

Depth-first traversal keeps $O(\log(2s))$ states. Stream the lower
entries with original labels and interpret them using the final
$P$, or repeat the first pass with $P$ known for permuted output.
Both meet the space bound.
\end{proof}

\begin{corollary}[Leading submatrix ranks]\label{cor:rpm}
Use the column profile and choose the least eligible original row.
The matrix with ones at $(p_i,j_i)$ and zeros elsewhere is the rank
profile matrix of~\cite{DPS}. In particular
\[
   \rk A[1{:}a,1{:}c]=\#\{i:p_i\le a,\ j_i\le c\}.
\]
\end{corollary}
\begin{proof}
Column $i$ of $P^{-1}L$ first becomes nonzero at $p_i$, since
earlier rows are either eliminated or ineligible. Row $i$ of $U$
first becomes nonzero at $j_i$. The rectangle therefore retains
exactly the marked pairs inside it. The retained lower columns
are independent by their distinct first nonzero positions, as are
the upper rows. Their product has the stated rank.
\end{proof}

\section{Finding pivot columns}\label{sec:complete}

Sections~\ref{sec:panels} and~\ref{sec:rows} reduce explicit LU to
finding the pivot columns in order. Our first algorithm
stops at any requested pivot, gives the fixed-$\ee$ bound
in~\eqref{eq:rectfull} and handles failed rank guesses. The second
uses a rank cap, which we certify in the next section.

\subsection{Projecting a new column}\label{sec:replay}

Let $A\in\Z^{m\times n}$, $u=\min(m,n)$ and
$h=b+\lceil\log(2\max(m,n))\rceil$. Soft bounds use logarithms
of $2mnb$. To test a new column we compute its squared norm after
projection off the accepted columns. Storing just the correction
to each dot product lets us process later columns without allocating
one cyclic coordinate per input column.

Let $v_1,\ldots,v_k$ be the accepted columns, $V_k=[v_1\ \cdots\ v_k]$,
$\Gamma_k=\det(V_k^TV_k)$ and $\Gamma_0=1$. Let $\Pi_k$ project
orthogonally off their span and set
\[
 H_k(x,y)=x^T\Pi_k y,\qquad
 M=\text{the least power of two strictly greater than }2m2^{2b}.
\]
Here $x,y$ may be any input columns, including those still to be
read. Contraction gives $|H_k(x,y)|<M/2$.

\begin{lemma}[Replaying accepted pivots]\label{lem:replay}
There are groups $G_k$ and two maps $a_k,b_k$ on input columns with
\begin{equation}\label{eq:replay}
 \frac{H_k(x,y)}{M}\equiv\frac{x^Ty}{M}
         +\pair{a_k(x)}{b_k(y)}_{G_k}\pmod1,\qquad
 N_k=|G_k|=M^{k+1}\Gamma_k .
\end{equation}
Given $x^Tv_i$ for $i\le k$ and $x^Tx$, one can test a new column
$x$ and record it as a pivot if independent in $\SO((k+1)^2 b)$
bit operations. Storing the data for all $k$ pivots takes
$\SO((k+1)^2 b)$ bits.
\end{lemma}
\begin{proof}
\step{Updating the correction.}
Start with $\Z/M\Z$ and two zero maps. For $N=N_k$ and candidate
$v$, add $(N/M)x^Tv$ to the pairing numerator and center modulo
$N$. Since $M\mid N$, this gives the integer
\[
                  g(x)=NH_k(x,v)/M .
\]
The value $t=g(v)\ge0$ vanishes exactly for dependent $v$,
which we discard. Otherwise the bordered Gram determinant gives
$\Gamma_{k+1}=\Gamma_k H_k(v,v)$ and the projection update is
\[
 \frac{H_{k+1}(x,y)}M=\frac{H_k(x,y)}M-\frac{g(x)g(y)}{Nt}.
\]
Append a cyclic factor of order $Nt$ to $G_k$. Extend $a_k(x)$ by
$-g(x)$ and $b_k(y)$ by $g(y)$ to obtain $\widehat a(x),\widehat b(y)$.
Their pairing gives the new correction. Each augmented pivot element
has order $N$ since its last coordinate is $\pm t$ and the other
orders divide $N$.

\step{Restricting the group.}
The projected dot product vanishes on the pivot. Its correction alone
satisfies
\[
 \pair{\widehat a(x)}{\widehat b(v)}\equiv -x^Tv/M,\qquad
 \pair{\widehat a(v)}{\widehat b(y)}\equiv -v^Ty/M\pmod1 .
\]
Multiplying both pivot elements by $M$ kills the corresponding
pairings. Restrict first at $M\widehat b(v)$, of order $N/M$.
Every augmented row is orthogonal to it, so apply $\phi$ to rows
and $\psi$ to columns as in Lemma~\ref{lem:restrict}. Injectivity
preserves the order $N$ of $\phi(\widehat a(v))$.

The second congruence still holds since the maps preserve pairings.
Thus every mapped column is orthogonal to $M\phi(\widehat a(v))$.
Restrict again with roles reversed. Each restriction preserves
the required pairings and divides the group order by $N/M$, giving
\[
       \frac{N^2t}{(N/M)^2}=M^2t=MN H_k(v,v)
                               =M^{k+2}\Gamma_{k+1}.
\]
At the first pivot both distinguished elements are zero, and the
same formula holds. This proves~\eqref{eq:replay} for all input columns.

\step{Replaying the pivots.}
At each pivot save its two elements before the update, the value
$t$ and both restrictions. All depend only on the pivot and
current state.

For a later column $x$, start with two zero elements. At pivot $i$
use $x^Tv_i$ and the saved column element of $v_i$ to recover $g(x)$.
By symmetry of $H_{i-1}$ the same scalar works on both sides even
when the maps differ. Append the signed coordinates and apply the
saved maps. Finally test the diagonal using $x^Tx$ and save the
update if $x$ is independent.

Hadamard's bound $\Gamma_i\le(m2^{2b})^i$ gives $O(ih)$ bits for
each group order at step $i$, including the augmented order.
By Lemma~\ref{lem:restrict}, construction, centering and evaluation
take $\SO(ib)$ bit operations at this step. Summing over the saved
pivots and the new test proves both bounds.
\end{proof}

\subsection{Scheduling the dot products}\label{sec:rect}

\begin{lemma}[Two rectangular products]\label{lem:rect}
Write $(x,y,z)$ for an $x\times y$ by $y\times z$ product.
For fixed $\eta>0$ and $b$-bit integer entries, shape
$(D,D,\lceil\sqrt D\rceil)$ costs $\SO_\eta(D^{2+\eta}b)$ bit
operations. For $1\le t\le n$, shape $(n,t,t)$ costs
$\SO_\eta(nt^{1+a_t/4+\eta}b)$. Both bounds hold for every
permutation of the dimensions.
\end{lemma}
\begin{proof}
Over $\Q$, Theorem~1.2 of Amanov, van den Berg and
Zuiddam~\cite{ABZ} gives
\[
     \omega(1,1,1/2)\le2,\qquad
     \omega(L,1,1)\le L+1+1/(4L)\quad(L\ge1).
\]
The second bound expands $(2L+1)^2/(4L)$. Transposition and
permuting the three legs of the trilinear product preserve tensor rank.

\step{Bit cost for a fixed shape.}
Fix rational exponents and positive rational slack. The tensor
rank bound supplies arbitrarily large perfect powers $B$ with
integral base dimensions and a rational bilinear identity meeting
the slack. Enumerate bases and identities in parallel, checking
coefficients. This finite setup depends only on the shape and slack.

Clear denominators on all three legs to compute a fixed multiple
$c$ of the product. Round the size parameter up to $B^p$ and
recurse on blocks for $p$ levels. Each contributes a factor $c$,
so division by $c^p$ is exact. The fixed absolute coefficient sums
bound bit growth by $O(p)$ on each side of the leaf products,
giving $O(b+p)$-bit intermediates.

Let $R$ be the rank of the formula. By flattening, each pairwise
product of the base dimensions is at most $R$. Thus a level uses
$O(R^p)$ scalar operations, including copying and padding. Fast
integer arithmetic adds only logarithmic overhead. This proves
the first bound.

\step{Uniformity in $t$.}
Handle $t=1$ directly. For $t>1$ put $\lambda=\log_t n$. Choose
a finite rational grid from $1$ to $L_0$ with $1/(4L_0)<\eta/3$.
Make it fine enough that rounding $\lambda$ down, capped at $L_0$,
gives $L$ with $1/(4L)\le1/(4\lambda)+\eta/3$. Use integer powers
for the comparisons.

Split the long side into blocks of length $\lfloor t^L\rfloor$.
The fixed formula with slack below $\eta/3$ costs
$\SO_\eta((n/t^L)t^{L+1+1/(4L)+\eta/3}b)$ in total.
Since $a_t=1/\lambda$, this gives the second bound. If the long side
is the inner dimension, the bound also covers summing partial products.
\end{proof}
After scanning the left half of an interval, we can pair all its
pivots with the right half in one product for Lemma~\ref{lem:replay}.
\begin{center}
\begin{minipage}{0.96\linewidth}
\hrule\smallskip
\noindent\textbf{Algorithm 2.} \algname{Scan}$(I)$ for a consecutive interval $I$
\smallskip\hrule\smallskip
\small
Start with an empty list $J$ and no saved pivots. Call
\algname{Scan} on $[1,n]$. Stop the entire scan when $|J|=s$.
\begin{enumerate}
\item If $I=\{j\}$, replay the saved maps on $A[:,j]$ using its
stored dot products. Compute the squared residual norm
by~\eqref{eq:replay}. If positive, append $j$ to $J$ and save the
two restrictions. Return.
\item Split $I$ into consecutive halves $I_1,I_2$. Record $k=|J|$
and run \algname{Scan}$(I_1)$.
\item Let $K$ be the indices added to $J$ after position $k$.
If $K$ is nonempty, store $A[:,I_2]^T A[:,K]$ by column index
for the leaves of $I_2$.
\item Run \algname{Scan}$(I_2)$.
\end{enumerate}
\smallskip\hrule
\end{minipage}
\end{center}

\begin{proposition}[Finding a profile prefix]\label{prop:tree}
For an $m\times n$ input one can find the first $s$ profile indices,
or all of them if there are fewer, deterministically in
\begin{equation}\label{eq:tree}
         \SO_\ee\big((mn u^\ee+(m+n)q^2)b\big),\qquad q=\min(s,r).
\end{equation}
Take $s=u$ for the full profile. If $s\le r$, one may replace $n$
by $j_s$ throughout this profile bound, including in $u$.
\end{proposition}
\begin{proof}
Algorithm~2 visits leaves in column order. Each leaf computes its
squared norm and uses Lemma~\ref{lem:replay} to test independence
against all earlier pivots. At each internal node we pair the
pivots $K$ from the left child with the right interval $T$ before
visiting $T$, using
\begin{equation}\label{eq:crossgram}
                             A[:,T]^T A[:,K].
\end{equation}
Skip empty products. Each earlier pivot and later visited column
have a unique lowest common ancestor. It supplies their dot product
exactly once, before the test. Thus every replay has its inputs
and induction in column order gives the profile, gaps included.

\step{Cost at one depth.}
Put $d=|T|$, $k=|K|$ and $\ell=\min(m,d)$. Split the larger of
$m,d$ into blocks of length $\ell$, and $k$ into blocks of length
$\lceil\sqrt\ell\rceil$. By Lemma~\ref{lem:rect} with $\eta=\ee/2$,
the cost of~\eqref{eq:crossgram} is
\[
                  \SO_\eta\big(md\,\ell^\eta(1+k/\sqrt\ell)b\big).
\]
For $m>d$ this includes summing partial products. Each partial block
has $O(\ell^{3/2})$ outputs and the sums have $O(h)$ bits.

At a fixed depth $\sum d\le n$ and $\sum k\le q$. Since
$md/\sqrt\ell=\sqrt{md\max(m,d)}\le\sqrt{mn(m+n)}$, the cost at
this depth, up to constants, $b$ and logarithms, is at most
\[
 mn u^\eta + q u^\eta\sqrt{mn(m+n)}
            \le 2mn u^{2\eta}+(m+n)q^2 .
\]
The scalar norms and replays together cost $\SO((mn+n(q+1)^2)b)$.
Summing over the logarithmic depth gives~\eqref{eq:tree}.

\step{Stopping at $j_s$.}
Start with one column and double the range until the scan stops
or reaches $n$. At each doubling compute the table with the old
range as left child, then scan the new interval as right child.
At most $2j_s$ columns enter the products and tests, and doubling
adds only logarithmic factors.
\end{proof}

\step{Recovering LU.}
If Proposition~\ref{prop:tree} gives $q=0$, return the identity
row order and empty factors. Otherwise the two passes of
Proposition~\ref{prop:known} cost $\SO((m+n)q^2b)$. For the
least-index rule use Corollary~\ref{cor:rpm}. Lemma~\ref{lem:pivot}
gives zero residual after $r$ pivots. This proves the fixed-$\ee$
bound in~\eqref{eq:rectfull} independently of the stronger bound
in Theorem~\ref{thm:full}, with no rank information.

\step{A single algorithm with vanishing exponent loss.}
A single deterministic traversal achieves input cost $mn\,u^{o(1)}b$
up to logarithms. For $L=\lceil\log(2u)\rceil$ bit steps, exhaustively
enumerate rational bilinear identities of shape $(B,B,\sqrt B)$ for
square bases $B\ge4$. Keep checked formulas of length at most $L$
with $B,R\le L$, plus a fixed direct formula.

Choose a formula maximizing the integer $j\le L$ for which
$R^j\le B^{2j+1}$. The comparisons cost $\operatorname{poly}(L)$
bit operations. The direct formula allows $j=1$. For every fixed $j$,
the tensor bound in Lemma~\ref{lem:rect} gives a qualifying finite
formula. The search eventually finds it, so $j=j(u)\to\infty$.

Use the selected formula throughout. For a block of side $\ell\ge2$,
padding to $p=\lceil\log_B\ell\rceil$ levels gives at most
$R^p\le R\ell^{2+1/j}$ leaf products. Each linear combination takes
overhead polynomial in $L$. Clearing denominators adds at most
$\operatorname{poly}(L)$ bits per level. Thus each block costs
$\SO(\ell^{2+1/j}b)$ uniformly. Handle side one directly.
Taking $\eta=1/j$ in the depth sum gives
$\SO((mn u^{2/j}+(m+n)q^2)b)$ with a constant independent of $j$.

\step{Direct dot products.}
Using direct dot products in Proposition~\ref{prop:tree} gives full
LU in $\SO(mn(1+r)b)$ since $(m+n)r^2\le2mnr$. In particular the
cubic square bound needs only classical multiplication.

Given any spanning list of $O(r)$ input columns, scan its transpose
for independent rows. Restriction to these rows is injective on
the entire column space. Scan the resulting $r\times n$ submatrix
for the ordered profile. For $r>0$, both scans and factor recovery
cost $\SO((m+n)r^2b)$ even for an unordered, redundant list.

\begin{corollary}[A direct bound for small ranks]\label{cor:thin}
For $\beta=0.172$, the first $s$ steps of Theorem~\ref{thm:full}
also admit the deterministic bound
\[
        \SO\big((mn(1+q/u^\beta)+(m+n)q^2)b\big),
        \qquad q=\min(s,r).
\]
In particular full explicit LU costs $\SO(mnb)$ for $r\le u^\beta$.
\end{corollary}
\begin{proof}
Coppersmith's thin product, as given by
Williams~\cite[Appendix C, Lemma C.1]{Williams}, uses
$O(D^2\operatorname{polylog} D)$ field operations for shape
$(D,\lfloor D^\beta\rfloor,D)$ over polynomial-size prime fields.
Its bilinear construction uses linear transforms on the inputs and
products. A transposed transform runs the additions and scalar
multiplications backwards with accumulation, at the same cost up
to constants. The trilinear identity thus works in all orientations.

\step{Keeping the primes small.}
For bounded $D$ or $\log b\ge D$, direct dot products fit
$\SO(D^2b)$. Otherwise represent each signed integer by its signed
binary digit polynomial of degree below $b$. Output coefficients
have magnitude at most $Db$. Sieve for $\lceil\log(2Db+1)\rceil$
distinct primes between $D^2$ and $2D^2$ in $\SO(D^2)$ time.
Since $\log b<D$, the prime number theorem supplies enough primes
for large $D$.

Apply the field transforms coefficientwise. Bilinearity leaves
convolutions of degree below $2b$, each costing $\SO(b)$ bit
operations. Pack nonnegative representatives in $O(\log(2Db))$-bit
blocks wide enough for the unreduced convolution, then reduce.

Recover signed coefficients by Chinese remaindering and evaluate
at two by balanced shifts and additions. The prime count and product
bit length are polylogarithmic in $2Db$, giving $\SO(D^2b)$ time.

In Proposition~\ref{prop:tree}, split $k$ into blocks of length
$\lfloor\ell^\beta\rfloor$. The product costs
$\SO(md(1+k/\ell^\beta)b)$. The function $d/\min(m,d)^\beta$
increases with $d$, so $d/\ell^\beta\le n/u^\beta$. Sum over each
depth and add the replays and factor recovery. The last assertion
follows from $(m+n)u^{2\beta}\le2mn$.
\end{proof}

\begin{corollary}[Rank-deficient orthogonalization]\label{cor:qr}
For $s=u$, the fixed-$\ee$ bound of Proposition~\ref{prop:tree}
also covers rational Gram--Schmidt factors and thin QR in the
original column order. Omit dependent directions and represent each
normalized entry by its sign and reduced square.
\end{corollary}
\begin{proof}
Scan through column $n$ even if Algorithm~2 accepts all $m$
directions earlier. Then stop accepting pivots but continue the
cross products and replays. For $[\,1\ \ 2\,]$, for instance, the
profile ends at column one but we need both coefficients. With at
most $r$ acceptances the depth sums of Proposition~\ref{prop:tree}
still apply. All replays cost $\SO(n(r+1)^2b)$.

Put $w_i=\Pi_{i-1}v_i$ and $\alpha_i=w_i^Tw_i>0$. Applied to the
accepted columns, the stack in Lemma~\ref{lem:qr} computes the exact
$w_i,\alpha_i$ in $\SO(mr^2b)$ time. For every later column $x$,
the scan recovers $H_{i-1}(x,v_i)=x^Tw_i$. This value is $\alpha_i$
for $x=v_i$ and zero for earlier columns by orthogonality. Hence
\[
     x=\sum_i w_i\,\frac{x^Tw_i}{\alpha_i}
       =\sum_i\frac{w_i}{\sqrt{\alpha_i}}\,
                    \frac{x^Tw_i}{\sqrt{\alpha_i}}.
\]
The Gram minor identity bounds each numerator and denominator in
direction $i$ by $O(ih)$ bits, both for the rational entries and
for the squares. All conversions, including signs and reduced squares
for both QR factors, cost $\SO((m+n)r^2b)$ for $r>0$. At rank zero
the factors are empty.
\end{proof}

\subsection{A supplied rank cap}\label{sec:cap}

A rank cap lets us compress both dimensions. We lift the folded
evaluation maps of~\cite[Theorem 2.8]{FG} to integer maps and
bound their loss of dimension over $\Q$.

\begin{theorem}[Worst-case cost with a rank cap]\label{thm:cap}
Put $M_*=\max(m,n)$ and $u=\min(m,n)$. Given $1\le R\le u$ with
$r\le R$, one can deterministically find the rank, the ordered
column profile and a nonsingular submatrix on those columns in
\begin{equation}\label{eq:cap}
              \SO_\ee\big((mn+M_*R^{\theta-1})b\big)
\end{equation}
bit operations. Recovering the explicit factors adds $\SO((m+n)r^2b)$.
For fixed $0<\delta<4/5$ and $R\le u^{4/5-\delta}$, the total is
$\SO_\delta((mn+(m+n)r^2)b)$.

For every $R$, the worst-case cost over matrices of rank at most
$R$ is $\widetilde\Theta((mn+(m+n)R^2)b)$. Classical matrix
products suffice for this upper bound.
\end{theorem}

\begin{proof}
\step{Constructing the maps.}
Transpose $A$ if needed so $m=M_*$ and $n=u$. Put $w=2R$,
$K=\lceil8M_*/R\rceil$ and $N=wK=O(M_*)$. Find a prime $4N<p<8N$
and a primitive element $\gamma$ of $\mathbb F_p$. A sieve, trial
division of $p-1$ and candidate tests using its prime factors take
$\SO(M_*)$ bit operations. Define integer Hankel matrices $L,T$ of
shapes $N\times m,N\times n$ by
\[
 L_{ai}=[\gamma^{(a+i)^2}]_p,\qquad
 T_{aj}=[\gamma^{(a+j)^2}]_p,\qquad 0\le a<N ,
\]
using zero-based indices and least nonnegative representatives.
Partition each matrix into consecutive blocks $L_z,T_z$ of $w$ rows,
$0\le z<K$.

\step{Loss on a rational subspace.}
For any $d$-dimensional $V\subseteq\Q^m$ with $1\le d\le R$,
\begin{equation}\label{eq:loss}
     \sum_z (d-\dim L_zV)\le\frac{d(m-1)}{w-d+1}.
\end{equation}
Choose an integer basis of $V$ over $\Q$ minimizing the $p$-valuation
of the gcd of its maximal minors. If it loses rank modulo $p$, an
integer combination vanishes modulo $p$ with some coefficient a
unit. Replace that vector by the combination divided by $p$. This
multiplies every maximal minor by the unit divided by $p$, contradicting
minimality. Thus the basis retains rank $d$. Since reduction cannot
increase image ranks, it suffices to prove the bound modulo $p$.

Remove the row and column scalings $\gamma^{a^2},\gamma^{i^2}$ to
obtain the evaluation matrix $(\omega^{ai})$, where $\omega=\gamma^2$
has order $(p-1)/2>N$. Absorb the column scalings into the reduced
subspace. Echelonize its coefficient vectors to get a polynomial
basis $f_1,\ldots,f_d$ of distinct degrees below $m$. The polynomial
\[
       F(X)=\det(f_i(\omega^a X))_{0\le a<d,\,1\le i\le d}
\]
is nonzero. Its leading coefficient is the product of the leading
coefficients times a Vandermonde determinant on the distinct powers
$\omega^{\deg f_i}$. Its degree is at most $d(m-1)$.

Suppose a block loses $e$ dimensions modulo $p$. Each of its $w-d+1$
windows of $d$ rows has rank at most $d-e$. At a window start $a_0$,
invertible constant column operations make $e$ columns vanish at
$X=\omega^{a_0}$. Thus $F$ vanishes there to order at least $e$.
Summing over distinct starts proves~\eqref{eq:loss}. For $T$ replace
$m$ by $n$.

\step{Preserving rank on both sides.}
For a rational matrix $S$ of rank $d\le R$, write $S=UV^T$ with
both factors of full column rank. By Sylvester's inequality, the
loss in $L_zST_z^T$ is at most the sum of the two losses on the
column spaces of $U,V$. The average loss is at most
$d(m+n-2)/(K(w-d+1))\le d/4$. Thus some common $z$ preserves at
least $3d/4$ dimensions. Only the proof uses reduction modulo $p$.
The algorithm works over characteristic zero.

\step{Choosing blocks.}
Start with an empty list $H$. Stack its blocks to form $L_H,T_H$
and put $q=\rk L_HAT_H^T$. At each round append an index $z$
maximizing $\rk L_{H+z}AT_{H+z}^T$. Repetitions are allowed.

To bound the remaining deficit, select $q$ rows from each of
$L_H,T_H$ giving a nonsingular $W=L'AT'^T$ of order $q$. Then
\[
          S=A-AT'^TW^{-1}L'A,\qquad \rk S=r-q .
\]
Indeed, $L'$ and $T'$ have independent rows. Extend each to an
invertible matrix and eliminate $W$ in those coordinates. Set $S=A$
when $q=0$.

The enlarged image contains a submatrix with leading block $W$ and
Schur complement $L_zST_z^T$. Thus the maximizing choice leaves
deficit at most $(r-q)/4$. After $\lceil\log(2R)\rceil$ rounds
the deficit is zero. We never form $S$.

\step{Recovering the profile.}
Since $L_HA$ has rank $r$, $L_H$ is injective on the column space
of $A$. Compute the unchanged profile on $L_HA$. Scan the transpose
of the $r$ selected original columns for a row basis.

For transposed input the first profile already gives a basis of
original rows. Restriction to these rows preserves the original
column profile, which we compute there. At rank zero use the
empty submatrix.

\step{Bit cost.}
The maps have $O(\log(2M_*))$-bit entries. Projecting on one or both
sides gives $O(b+\log(2M_*))$-bit entries. A Hankel product with a
vector is a segment of a convolution with the reversed vector.
Pack positive and negative parts separately, leaving room for each
sum. At these heights the cost for $a$ output and $c$ input
coordinates is $\SO((a+c)b)$.

Compute $LA$ by columns in $\SO(mnb)$. For each diagonal block
$L_zAT_z^T$, apply $T_z$ to each row of $L_zA$. All diagonal
blocks cost $\SO(N(n+w)b)$. For the cross blocks in each round,
apply $T$ to each of the $O(w\log(2R))$ old rows of $L_HA$.
Also apply the $O(\log(2R))$ old windows to each of the $N$ rows
of $LA$. Since $w\le2n$, all rounds together cost $\SO(mnb)$.

Each round has $K$ candidate rank tests of order $O(R\log(2R))$.
Scan profiles on $O(R\log(2R))$ rows in consecutive batches of
that width, carrying forward the accepted original columns. Pad
to square size and use~\cite[Theorem 1.2]{ZW}. All tests and scans
together cost $\SO_\ee(M_*R^{\theta-1}b)$.

The direct dot products of Proposition~\ref{prop:tree} on the same
small matrices give $\SO(M_*R^2 b)$ with classical multiplication.
Proposition~\ref{prop:known} recovers the factors. For
$R\le u^{4/5-\delta}$ choose $\ee>0$ with
$(4/5-\delta)(5/4+\ee)\le1$.

\step{Worst-case lower bound.}
Changing any one magnitude bit of the zero input keeps the rank
at most $R$ and changes the answer. This forces $\Omega(mnb)$
inspections. At rank $R\ge128$, Corollary~\ref{cor:optimal} supplies
the rectangular output bound. For bounded $R$ the input term suffices.
\end{proof}

In Theorem~\ref{thm:cap}, an underestimated cap invalidates the
guarantee on matched blocks and can go undetected. Doubling
therefore needs a separate certificate.

\section{Explicit LU without a rank promise}\label{sec:unknown}

We test a tentative profile modulo a power of two. Even if the
columns fail to span, a successful test certifies a rank cap
under which we can recompute the profile.

\subsection{Testing a tentative profile}\label{sec:candidate}
For an $n\times n$ input put $T=\lfloor n^{3/4}\rfloor$. Truncate
all caps to $n$. For a valid cap $R\le 2T$, the profile phase of
Theorem~\ref{thm:cap} costs $\SO(n^2b)$. Indeed, taking $\ee=1/24$
gives $(3/4)(5/4+1/24)=31/32$.

For $r>T$, Proposition~\ref{prop:tree} with $\ee=1/4$ followed
by Proposition~\ref{prop:known} costs $\SO(\cost(n,r,b))$ since
$nr^2>n^{5/2}$ absorbs $n^{2+1/4}$. We use this as a fallback.

\step{Controlling the cost on every input.}
Run the profile phase of Theorem~\ref{thm:cap} with cap $T$.
Enforce the prescribed image counts and sizes, stopping if any
accepted list exceeds $T$. This bounds the cost even when $r>T$.
Equivalently, stop at the worst-case time for the promised class.

Check that the list has at most $T$ entries, all distinct and in
range. For a list of length $q>0$, verify column independence by
scanning rows in batches of at most $q$, retaining a basis of
original rows. This costs $\SO_\ee(nq^{5/4+\ee}b)$ by~\cite{ZW}.
If $q=0$, test $A=0$ directly. Return empty factors for a zero
input and report a failed check otherwise.

Any failure implies $r>T$, so the fallback applies. On success
with nonzero input we have $1\le q\le r$. The selected columns
span whenever $r\le T$. For $r>T$ they may be incomplete.

\subsection{Certifying a rank bound with one modulus}\label{sec:mod}

Set $h=b+\lceil\log(2n)\rceil$ and $M=2^{2h}$. The next lemma
turns the width of a modular product into a rational rank bound.

\begin{lemma}[Rank from a modular product]\label{lem:gap}
If $A\equiv XY\pmod M$ with inner dimension $q\ge1$, then
$\rk_\Q A<2q$. More generally, with $2^t$ in place of $M$ and $t>h$,
a positive rank satisfies $r<tq/(t-h)$.
\end{lemma}
\begin{proof}
The claim is immediate for $r\le q$. Otherwise choose a nonsingular
$r$-minor. Lift the factors to integers and restrict the outer indices
to write its matrix as $X'Y'+2^t E$. Expand the determinant in columns.
Each nonzero term uses at most $q$ columns of $X'Y'$, so
$2^{t(r-q)}$ divides the determinant. Hadamard's inequality gives
\[
         2^{t(r-q)}\le|\det A[I,J]|<2^{rh}.
\]
Taking logarithms and rearranging proves the claim.
\end{proof}

\begin{proposition}[Preparing the test]\label{prop:mod}
Given $q$ independent columns $C$ one can construct a modular product
with inner dimension $q$ in $\SO(nq^2b)$ deterministic bit operations.
It agrees with $A$ modulo $M$ whenever $C$ spans.
\end{proposition}
\begin{proof}
To obtain multipliers with odd denominators, apply
Proposition~\ref{prop:known} to $C$ and choose a nonzero pivot
of least $2$-adic valuation in each column. This valuation is the
possibly negative exponent of two in a rational number. The common
scale in~\eqref{eq:leaf} lets us compare valuations by counting
trailing zeros within the same cost. Each multiplier then has
nonnegative valuation, hence odd denominator in lowest terms.

Write $PC=LU$ with $U$ invertible of order $q$. Let $L_0$ consist
of the first $q$ rows of $L$. For the selected original row list
$I$ put $W=C[I,:]$ and $D=A[I,:]$. Over the rationals,
\[
                CW^{-1}=P^{-1}LL_0^{-1}.
\]
Since $L_0$ is unit lower triangular, the right side has only odd
denominators. Compute $X=P^{-1}LL_0^{-1}\bmod M$ and $Y=D\bmod M$.
Only $L_0$ needs modular inversion, so $\det W$ may be even.

If $C$ spans, $A=CW^{-1}D$. Reducing the multipliers, inverting
$L_0$ and computing the blocked products cost $\SO(nq^2b)$.
\end{proof}

\begin{example}[Sharpness of the rank bound]\label{ex:sharp}
A matrix of rational rank $2q-1$ can agree modulo $M$ with a
product of width $q$.
For $q\ge2$ and $n\ge 2q-1$ take $s=q-1$, $x=2^d$ and $b=sd+1$,
where $d\ge2(1+\lceil\log(2n)\rceil)$. Let $J$ be the lower shift
of order $q$ and $D$ be $x^s$ times the upper shift of order $s$.
Define
\[
 W=I_q-x^sJ,\quad B[:,j]=x^{s+1-j}e_j,\quad
 C[i,:]=x^i e_{i+1}^T\quad(1\le i,j\le s).
\]
Pad $\left(\begin{smallmatrix}W&B\\C&D\end{smallmatrix}\right)$
to order $n$ with zeros. All entries meet the height bound.
The finite geometric series for $W^{-1}$ gives
\[
 (CW^{-1}B)_{ij}=
 \begin{cases}
 x^{2s+1+(s+1)(i-j)}&j\le i+1,\\
 0&j>i+1 .
 \end{cases}
\]
The superdiagonal agrees with $D_{ij}$. All entries on or below
the diagonal are divisible by $M$ since $(2s+1)d\ge 2h$. Thus
$[W^T\ C^T]^T[\,I_q\ W^{-1}B\,]$ gives a width-$q$ modular product
before padding. The Schur complement is triangular with nonzero
diagonal, so the rational rank is $2q-1$.
\end{example}

\subsection{Thin products at arbitrary heights}\label{sec:product}

The cost of checking the modular product depends on its width.
To specify the scales in~\eqref{eq:scales}, put
\[
 \ell_1=\lceil\log(2N)\rceil,\quad
 \ell_2=\lceil\log(\ell_1+1)\rceil,\quad
 \ell_3=\lceil\log(\ell_2+1)\rceil,\quad
 \lambda_N=\lceil(\ell_1^3\ell_2^2)^{1/5}\rceil .
\]
Take a sufficiently large absolute integer $C$ and put
\begin{equation}\label{eq:roundscales}
 E(N)=2^{C\lambda_N},\qquad
 \delta_N=\min\left\{\frac14,\
 \frac{\lceil(\ell_2\ell_3^2)^{1/3}\rceil}{\ell_2}\right\}.
\end{equation}
We also use
\[
 \mu_N=16C^2\left\lceil(\ell_1\ell_2^4)^{1/5}\right\rceil,
 \qquad F(N)=2^{C\lambda_N+\mu_N}.
\]
Both $E$ and $F$ are nondecreasing. Since $\lambda_N=\Theta(\Lambda(N))$
and $\mu_N=o(\lambda_N)$, we have $F(N)=E(N)^{1+o(1)}$.
The cutoff at $1/4$ affects only bounded orders.

Uzna\'nski's general work bound~\cite{thin} and the packed-output
theorem in Section~5 of that paper cover a thin inner dimension as well
as the thin outer dimension of Corollary~1.2 there. For
$n\times w$ by $w\times n$ products over a prime field of size
at most $n^{O(1)}$, the deterministic word operation bounds are
\begin{equation}\label{eq:uz}
\begin{array}{ll}
 O_\delta(n^2) & w\le\lfloor n^{1/2-\delta}\rfloor,\quad
                         0<\delta<1/2\text{ fixed},\\
 n^2\,2^{O(\Lambda(n))} & w\le\lfloor\sqrt n\rfloor .
\end{array}
\end{equation}
For $1/2\le\beta\le1$ the same work bound of~\cite[Corollary 1.2
and Section 5]{thin} gives
$n^{1+\beta+1/(4\beta)}2^{O(\Lambda(n))}$ uniformly at width
$\lceil n^\beta\rceil$. In its trilinear formula any leg can be
the output. Transposing the linear maps reverses their wires with
constant overhead. We use the deterministic time estimate including
preprocessing. A border rank bound alone would not suffice.
Operations on $O(\log n)$-bit words cost polylogarithmically many
bit operations. Pei's uniform construction~\cite[Theorem 1.3]{Pei}
also gives the fixed-gap bound.

\begin{lemma}[Two levels of Chinese remaindering]\label{lem:crt}
Suppose a product of the indicated dimensions, or a cyclic
permutation of them, costs $\SO(G(n))$ bit operations uniformly
over primes $p\le n^2$, with $G(n)\ge n^2$. The same shape over
$B$-bit integers costs $\SO(G(n)B)$ bit operations.
\end{lemma}
\begin{proof}
Let $1\le w\le n$. For $a$-bit inputs each product entry has
magnitude at most $n2^{2a}$. The first $2a+\lceil\log(2n)\rceil+2$
distinct primes have product greater than twice this bound.
Standard prime estimates bound each prime by
$O((a+\log(2n))\log(2a+2\log(2n)))$. A sieve finds them in
$\SO(a+\log(2n))$ time. Their total bit length adds only a
logarithmic factor. Balanced remainder trees and centered Chinese
remaindering~\cite{BZ} cost $\SO(n^2(a+\log(2n)))$ over all entries.

For $B\le n$, these primes are $O(n\log(2n))$.
For $\log B\ge n$, even $O(n^3)$ scalar multiplications fit the
budget since $n\le\log B$.

Otherwise start with $a=B$. A prime may exceed the range
in~\eqref{eq:uz}, but has only $O(\log B+\log(2n))=O(n)$ bits.
For each such prime compute the full integer product of the least
nonnegative input residues by repeating the construction at
$a=O(\log B+\log(2n))$. All inner primes are $O(n\log(2n))$, hence at most $n^2$ for
large $n$. Bounded orders use direct multiplication.
Reduce each reconstructed product modulo its outer prime before
the final reconstruction.

The extra factor $\log B+\log(2n)$ is polylogarithmic in $2nB$.
Thus $\SO(B)$ field products suffice and all conversions fit the
bound. The prime lists may overlap.
\end{proof}

\begin{lemma}[Uniform product bounds]\label{lem:thin}
For $B$-bit integer entries, an $s\times u$ by $u\times s$ product
costs, with logarithms in $2suB$,
\begin{equation}\label{eq:thin}
 \SO\left(\min\left\{s^2 E(s)(1+u/\sqrt s),\
                          s^2 F(s)+s u^2\right\}B\right).
\end{equation}
For $u\le s^{1/2-\delta_s}$ it costs $\SO(s^2 B)$.
For fixed $0<\eta<1/2$, multiplying $s\times s$ by
$s\times t$ costs $\SO_\eta(s^2 B)$ if $t\le 3s^{1/2-\eta}$.
\end{lemma}
\begin{proof}
\step{Width $\lfloor\sqrt s\rfloor$.}
At this width, the bound of~\cite{thin} is $s^2 2^{O(\Lambda(s))}$ word
operations, including setup, over fields of polynomial prime order.
Choose $C$ in~\eqref{eq:roundscales} so $E(s)$ bounds the exponential
factor uniformly in the range $1/2\le\beta\le1$ above.
For larger widths sum products over blocks of this size.

\step{Widths near $\sqrt s$.}
The second bound in~\eqref{eq:thin} follows from the first for
$u\le\sqrt s$ and for $u\ge\sqrt s\,E(s)$. In the latter range
$s^2E(s)(1+u/\sqrt s)\le2su^2$. For the remaining widths $u$,
we have $u\le s$ for sufficiently large $s$. Put
$\beta=\log_s u$ for the analysis. The full exponent satisfies
\[
 1+\beta+\frac1{4\beta}=2+\frac{(\beta-1/2)^2}{\beta},
 \qquad
 \log\left(s^{(\beta-1/2)^2/\beta}\right)
 =\frac{\log^2(u/\sqrt s)}{\log u}
 \le \frac{2C^2\lambda_s^2}{\log s}\le\mu_s .
\]
For the last inequality, $\lambda_s\le2(\ell_1^3\ell_2^2)^{1/5}$
and $\ell_1\le2\log s$ for $s\ge4$. The time is therefore bounded
by $\SO(s^2 F(s))$ over the stated prime fields. Direct products
cover bounded $s$.

\step{A gap that depends on $s$.}
For a varying gap we need uniform control. The proposition
\emph{Dependence on the gap} in~\cite[Section~5]{thin} gives a time
multiplier of $2^{O(\delta^{-3/2}\log(1/\delta))}$ including setup
for equal outer exponents and width $s^{1/2-\delta}$, uniformly for
$0<\delta\le1/4$. This uniformity permits the rational gap
in~\eqref{eq:roundscales}, for which
\[
 \delta_s^{-3/2}\le\max\{8,\ell_2/\ell_3\},\qquad
 \log(1/\delta_s)=O(\ell_3).
\]
The cutoff at $1/4$ contributes $8$, and rounding up the cube root
can only decrease the other inverse power. The exponent is
$O(\ell_2)$, giving a multiplier of $(\log(2s))^{O(1)}$.
Compute the gap by integer roots and bit lengths. Testing the width
against the rational power bound uses $O(\ell_2\log(2s))$-bit
integers. A constant number of blocks allows a constant multiple
of this width.

\step{A thin outer dimension.}
Use the universal circuit of~\cite[Section 5]{thin}. Fix a rational
$\beta$ strictly between $1/2-\eta$ and $1/2$. At base order $l$,
the circuit has $O_\beta(l^2)$ operations and takes $l^{O_\beta(1)}$
bit operations to generate. It is bilinear with linear input and
output maps. To permute the dimensions, transpose the maps by
accumulating coefficients backwards along the wires. This costs
only a constant factor.

Choose a sufficiently large fixed integer $a$ and set
$l=\lceil s^{1/a}\rceil$. Generating the base circuit now costs
$O(s^2)$. Its $a$-fold tensor power has long dimensions $l^a=O_a(s)$
and thin dimension $\lfloor l^\beta\rfloor^a\ge 3s^{1/2-\eta}$ for
large $s$. Apply the linear maps one coordinate at a time. Each
of the other $a-1$ indices ranges over $O_\beta(l^2)$ coordinates,
giving $O_{a,\beta}(l^{2a})$ operations in total. The scalar products
satisfy the same bound. This includes uniform circuit generation
for the required orientation.

Apply Lemma~\ref{lem:crt} in all cases, block by block
if necessary. Summing partial products adds only logarithmic
overhead in $2suB$.
\end{proof}

\subsection{Proof of the explicit LU bound}\label{sec:fullproof}

\begin{proof}[Proof of Theorem~\ref{thm:full}]
\step{Square matrices.}
Unless the zero test or fallback in Section~\ref{sec:candidate}
settles the problem, we have $q>0$ independent columns.
Construct the factors of Proposition~\ref{prop:mod}, multiply
their integer representatives and compare with $A$ modulo $M$.

A mismatch forces $r>T$ since the columns would span for $r\le T$.
Use the fallback. A match gives $r<2q$ by Lemma~\ref{lem:gap}.
Recompute the profile with the now valid cap $\min(n,2q)\le2T$,
since the first cap may have been too small. Then apply
Proposition~\ref{prop:known} with the requested row rule.

The representatives have $O(b+\log(2n))$ bits. Interleave splitting
into blocks of width $\lfloor\tau(n)\rfloor$ with the two methods
in~\eqref{eq:thin}. The first to finish costs, up to a constant,
\[
 \SO\big((n^2\Phi(n,q)+nq^2)b\big).
\]
Indeed the three bounds before multiplication by $b$ are
$n^2(1+q/\tau(n))$, $n^2E(n)(1+q/\sqrt n)$ and $n^2F(n)+nq^2$.
Since $q\le r$ and $\Phi$ is nondecreasing in its second argument,
this proves~\eqref{eq:full}. If $r\le\tau(n)$ then $\Phi(n,r)\le2$.
If $r\ge K(n)$ then $n^2 F(n)\le nr^2$. Finally, direct dot
products as in Section~\ref{sec:complete} give the cubic bound
without fast matrix multiplication. Corollary~\ref{cor:optimal}
gives the matching worst-case lower bound.

\step{Rectangular matrices.}
For $m\le n$, scan batches of at most $u=m$ consecutive columns.
Prepend the independent original columns retained so far, in order.
Pad at the bottom and right with zeros to order $2u$ and compute
the square profile. The retained columns span the processed prefix,
so each call finds exactly the next rank increases.

For $m>n$, scan the transpose first to find a basis of original rows.
Restriction to these rows preserves every column dependency. One
final padded call gives the ordered column profile. Each call has
rank at most $r$, so the $O(mn/u^2)$ calls cost
\[
 \SO\left(\left[mn\,\Phi(2u,r)+\frac{mn}{u}r^2\right]b\right).
\]
Since $mn/u=\max(m,n)$, factor recovery on the original input gives
\eqref{eq:rectfull} for full LU. The square-case estimate also gives
$\SO((mn\,2^{O(\Lambda(u))}+(m+n)r^2)b)$.

\step{Finding a prefix at unknown rank.}
For $1\le s\le u$ put $q=\min(s,r)$ in the analysis. To pay only
for rank $q$, we seek a prefix of rank exactly $s$ if one exists.

Start with a budget of one bit operation. In each trial run the
complete profile algorithm on $A$ up to the current budget. If it
finishes, take the first $s$ indices or all of them if fewer.
Otherwise bisect to find the least $j$ with $\rk A[:,1\!:\!j]\ge s$.
Set later columns to zero to preserve the dimensions. Give each
probe the same budget.

Treat a timeout provisionally as a yes. Whenever a completed
probe returns at least $s$ pivots, take its first $s$ indices in
original order. Otherwise probe the proposed boundary once more.
If that also fails, double the budget and repeat.

Only completed probes supply output, so a timeout cannot corrupt
the answer. Once the budget covers all ranks up to $q$, either
the full input finishes or $r>s$. In the latter case every timeout
has rank greater than $s$, making all comparisons correct. Since a
column raises rank by at most one, the first qualifying prefix has
rank exactly $s$ and its probe finishes within budget.

There are $O(\log(2n))$ probes per trial, and the trial budgets
sum geometrically. This gives the bound with $q$ in place of $r$
without knowing the running-time constants. Apply
Proposition~\ref{prop:known} to the \emph{original} matrix to
recover the crosses, including the trailing columns. For complete
LU with the least-index rule, Corollary~\ref{cor:rpm} also gives
the rank profile matrix.
\end{proof}

\subsection{Using the actual product width}\label{sec:width}

The proof of Theorem~\ref{thm:full} bounds the product cost over
a range of widths. Evaluating the same multiplication estimates at
the width actually reached gives a sharper bound on either side
of $\sqrt n$.

For $N\ge2$ put $x=\log N$, $y=\log E(N)=C\lambda_N$ as
in~\eqref{eq:roundscales}. For $1\le t<\sqrt N$ set
$\delta(t)=\min\{1/4,1/2-\log_N t\}$. For a sufficiently large
absolute constant $C_1$, define
\begin{equation}\label{eq:width}
 G(N,t)=
 \begin{cases}
  \min\{E(N),\,2^{C_1\delta(t)^{-3/2}\log(1/\delta(t))}\},
       &1\le t<\sqrt N,\\[2pt]
  E(N)\,2^{\log^2(t/\sqrt N)/\log t},&\sqrt N\le t\le N .
 \end{cases}
\end{equation}
Set $G(N,0)=G(1,1)=1$ and $\Phi_*(N,t)=\min\{\Phi(N,t),G(N,t)\}$.
Both $G$ and $\Phi_*$ are nondecreasing in $t$. Indeed the exponent
above $\sqrt N$ is $(z-x/2)^2/z$ for $z=\log t\ge x/2$.

\begin{refinement}[Optimal ranges at unknown rank]\label{prop:width}
Theorem~\ref{thm:full} holds with $\Phi_*$ in place of $\Phi$ for
square and rectangular matrices, including prefixes. In particular,
full LU at unknown rank costs
\begin{equation}\label{eq:fullstar}
                   \SO\big((n^2\Phi_*(n,r)+nr^2)b\big)
\end{equation}
bit operations on square inputs. For $N\ge2$ and fixed $0<c\le1$,
put
\[
 \tau_c(N)=N^{1/2-c\delta_N},\qquad
 K_*(N)=\left\lceil 2^{(y+\sqrt{x^2+y^2})/2}\right\rceil,
 \qquad x=\log N,\quad y=\log E(N).
\]
For $n\ge2$, either $r\le\tau_c(n)$ or $r\ge K_*(n)$ suffices for the bound
$\SO_c(\cost(n,r,b))$. The same holds for square prefixes with
$q=\min(s,r)$ in place of $r$. For rectangular inputs with
$u=\min(m,n)$, the cost is $\SO_c((mn+(m+n)q^2)b)$ if
$q\le\tau_c(2u)$ or $q\ge K_*(2u)$.
\end{refinement}
\begin{proof}
Let $w$ be the inner dimension of the modular product in
Section~\ref{sec:fullproof}. The $w$ selected original columns of
$A$ are certified independent over $\Q$, so $1\le w\le r$ whenever
we reach this test. We interleave the following multiplication
algorithm with the previous ones.

\step{Below $\sqrt n$.}
The uniform gap estimate in the proof of Lemma~\ref{lem:thin}
applies at the actual width $w$. To implement it with rational
parameters, put $j=\lfloor\log(n/w^2)\rfloor$. For $j\ge1$ take
\[
 \delta'=\min\{1/4,j/(2\lceil\log n\rceil)\}.
\]
Then $\delta(w)/4\le\delta'\le\delta(w)$, so
$w\le n^{1/2-\delta'}$. Replacing $\delta(w)$ by $\delta'$ changes
only the constant in the exponent of the gap estimate. Interleaving
with the width-$\lfloor\sqrt n\rfloor$ method gives the minimum
in~\eqref{eq:width}. If $j=0$, then $\delta(w)<1/(2\log n)$ and
the $E(n)$ method alone gives the smaller bound for large $n$.
Use direct products at bounded orders. Lemma~\ref{lem:crt} gives
the integer cost $\SO(n^2G(n,w)b)$.

\step{At or above $\sqrt n$.}
For $\beta=\log_n w$ the uniform exponent in
Section~\ref{sec:product} satisfies
\[
 f(\beta)=1+\beta+\frac1{4\beta}
        =2+\frac{(\beta-1/2)^2}{\beta}.
\]
Thus $n^{f(\beta)}E(n)=n^2G(n,w)$. We record how to round the
exponent, also for use in Proposition~\ref{prop:compactwidth}.
For a long dimension $d\ge2$ and any integer width
$1\le v\le\lceil d^a\rceil$ with $1/2\le a\le1$, take
$m_0=\lceil\log d\rceil$ and the least $k\ge0$ with
$d^k\ge v^{m_0}$. Use $\beta'=\max\{1/2,k/m_0\}$, padding to
$\lceil d^{\beta'}\rceil$. Since $v\le2d^a$,
$\beta'\le a+2/\log d$. The function $f$ is $1$-Lipschitz, so
$d^{f(\beta')}\le4d^{f(a)}$. Integer powers and binary search
suffice, and the algorithm never needs $a$. Take $d=n$, $v=w$,
$a=\beta$ and apply Lemma~\ref{lem:crt}.

\step{Putting the estimates together.}
Monotonicity and $w\le r$ bound the cost by $\SO(n^2G(n,r)b)$.
The remaining work in the square algorithm is unchanged. Interleaving
gives~\eqref{eq:fullstar}. The rectangular reduction uses order $2u$
and the prefix search needs only the budget through rank $q=\min(s,r)$.
This gives $\Phi_*(2u,q)$ and $\Phi_*(n,q)$ in the respective bounds.

\step{Low ranks.}
Fix $0<c\le1$ and $1\le t\le\tau_c(N)$. Since $\delta_N\le1/4$,
both terms in the minimum defining $\delta(t)$ are at least
$c\delta_N$. The estimates in Lemma~\ref{lem:thin} give
\[
 \delta(t)^{-3/2}\log\frac1{\delta(t)}
 \le c^{-3/2}\delta_N^{-3/2}
       \left(\log\frac1{\delta_N}+\log\frac1c\right)
 =O_c(\ell_2).
\]
Indeed $\delta_N^{-3/2}=O(\ell_2/\ell_3)$ and
$\log(1/\delta_N)=O(\ell_3)$. Thus~\eqref{eq:width} gives
$\Phi_*(N,t)\le G(N,t)\le(\log(2N))^{O_c(1)}$.
The exponent may depend on $c$, so the estimate need not hold
uniformly as $c$ tends to zero. The algorithm itself needs no
value of $c$. The cases $t=0$ and $N=1$ are immediate.

\step{High ranks.}
For $z=\log t\ge x/2$, the inequality $N^2G(N,t)\le Nt^2$ becomes
\[
             y+(z-x/2)^2/z\le2z-x
       \quad\Longleftrightarrow\quad z^2-yz-x^2/4\ge0.
\]
The positive root gives $K_*(N)$ after exponentiation and rounding up.
This is the exact integer cutoff for this comparison and a sufficient
condition for the running time. It gives no lower bound at smaller ranks.

Apply these estimates with $(N,t)=(n,r)$ or $(n,q)$. In the
rectangular case take $(N,t)=(2u,q)$. For $q\ge K_*(2u)$,
$mn\,\Phi_*(2u,q)\le mnq^2/(2u)\le(m+n)q^2/2$, as required.
\end{proof}

\step{Size of the improvement.}
Set $N=n$. For the same $C$ in both bounds, the excess of $\log K_*(n)$ over
$\log\sqrt{nE(n)}$ before rounding is
\[
 \frac{y^2}{2(\sqrt{x^2+y^2}+x)}\sim\frac{y^2}{4x}.
\]
For $K(n)$ the corresponding excess is
$8C^2\lceil(\ell_1\ell_2^4)^{1/5}\rceil$.
Below $\sqrt n$, take $r=\lfloor\sqrt n/2^{x^{4/5}}\rfloor$.
Here $\delta(r)\sim x^{-1/5}$ and $\delta_n x\gg x^{4/5}$, so
$\Phi(n,r)=2^{\Theta(x^{3/5}(\log x)^{2/5})}$, whereas
$\Phi_*(n,r)\le2^{O(x^{3/10}\log x)}$. At $r=\lfloor\sqrt n\rfloor$
our upper bound still contains $E(n)$. Whether this overhead is
necessary remains open. Corollary~\ref{cor:threshold} gives a sharp
output threshold for a prescribed multiplication budget.

\section{Explicit LU and integer product verification}\label{sec:verify}

The modular test in Section~\ref{sec:unknown} certifies a rank bound
but leaves the carries undetermined. For optimal LU we study product
verification over the integers. Given $1\le k\le n$ and entries of
magnitude below $2^b$, decide whether
\begin{equation}\label{eq:mmv}
 Z=XY,\qquad X\in\Z^{n\times k},\quad Y\in\Z^{k\times n},
 \quad Z\in\Z^{n\times n}.
\end{equation}
A weaker test suffices. With $T=\lfloor n^{3/4}\rfloor$
as in Section~\ref{sec:candidate}, require
\begin{equation}\label{eq:errorgap}
   \text{accept if }Z=XY,\qquad
   \text{reject if }\rk_\Q(Z-XY)>T .
\end{equation}
Either answer is valid at intermediate ranks. The time limit applies
to every input.

\begin{theorem}[LU and product verification]\label{th:eq}
The following deterministic bit bounds are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Compute explicit LU of a square matrix of unknown rank in
$\SO(\cost(n,r,b))$ bit operations.
\item Decide~\eqref{eq:mmv} exactly for every $1\le k\le n$ in
$\SO(\cost(n,k,b))$ bit operations.
\item Solve~\eqref{eq:errorgap} for $\tau(n)<k\le\min(n,K(n))$ in
$\SO(\cost(n,k,b))$ bit operations.
\end{enumerate}
For fixed $0<\xi\le1$, the reduction from \textup{(iii)} to
\textup{(i)} makes at most one call. Its width is at most
$r+\lfloor\xi r\rfloor$ and its entries have $O_\xi(b+\log(2n))$
bits. Acceptance implies $r\le2T$.
\end{theorem}

In particular, optimal LU at every rank would give a deterministic
$\SO(n^2b)$ verifier at $k=\lfloor\sqrt n\rfloor$. The reverse
reduction also needs nearby widths. We use the simpler sufficient
cutoffs $\tau(n)$ and $K(n)$ from Theorem~\ref{thm:full} throughout
this reduction.

\subsection{Proof of the equivalence}\label{sec:reductions}

For $q$ independent columns $C$ of $A$, Section~\ref{sec:integer}
selects $q$ rows $I$ with $W=C[I,:]$ nonsingular and tests whether
the interpolant $CW^{-1}A[I,:]$ is integral. If so,
Theorem~\ref{th:short} gives short integer factors. Their width
may exceed $q$, but the interpolant has rank exactly $q$.

\begin{proof}[Proof of Theorem~\ref{th:eq}]
\step{From LU to verification.}
Form
\[
             A_*=\begin{pmatrix} I_k&Y\\ X&Z\end{pmatrix}.
\]
Eliminating $I_k$ gives $\rk A_*=k+\rk(Z-XY)$. The order
$N=n+k$ is at most $2n$, with unchanged entry bound.
Run \textup{(i)} for $c\,\cost(N,k,b)\log^d(2Nb)$ bit operations,
choosing $c,d$ to cover every rank-$k$ input. Accept only if the
algorithm finishes and reports rank $k$. This happens exactly when
$Z=XY$, proving \textup{(ii)} and hence \textup{(iii)}.

\step{From the weaker test to LU.}
Fix $0<\xi\le1$. Use cubic LU for the finitely many orders with
$2T>n$. Otherwise try cap $T$ as in Section~\ref{sec:candidate}.
Return empty factors on zero input. If a check fails, use the
fallback. Success gives $q$ independent columns $C=A[:,J]$ with
$1\le q\le\min(T,r)$. They span whenever $r\le T$.

Choose $I$ by~\eqref{eq:finalrows}, put $W=A[I,J]$ and $D=A[I,:]$,
and apply Theorem~\ref{th:short} with $K_{\rm sel}=6n$.
If $CW^{-1}D$ is nonintegral then $r>T$, since spanning would give
$CW^{-1}D=A$. Otherwise we have integer factors $XY=CW^{-1}D$.

The verifier keeps the original order. For the rank calculation only,
display rows $I$ and columns $J$ first, giving
\[
 A=\begin{pmatrix}W&B\\ F&G\end{pmatrix},\qquad
 XY=\begin{pmatrix}W&B\\ F&FW^{-1}B\end{pmatrix}.
\]
Only the lower right block can differ. The Schur complement gives
\begin{equation}\label{eq:interprank}
                 \rk(A-XY)=\rk(G-FW^{-1}B)=r-q.
\end{equation}
This identity holds for any nonsingular $W$, even if $r>T$.

To compare $Z=A$ with the width-$k$ product $XY$, compute $XY$
directly at both extremes. For $k\le\tau(n)$, Lemma~\ref{lem:thin}
costs $\SO(n^2b)$. For $k>K(n)$, \eqref{eq:thin} costs $\SO(nk^2b)$
since $nF(n)\le k^2$. Otherwise call \textup{(iii)} once.

\begin{itemize}
\item Rejection proves $A\ne XY$, hence $r>T$. Use the fallback
of Section~\ref{sec:candidate}, as for failed integrality.
\item Acceptance gives $\rk(A-XY)\le T$. By~\eqref{eq:interprank},
$r\le q+T\le2T$. Recompute the ordered profile with the valid cap
$\min(n,q+T)$ in $\SO(n^2b)$ time. Use this profile and the
requested row rule to recover both factorizations.
\end{itemize}
Row selection and conversion take $\SO_\xi(nq^2b)$ time.
Since $k\le q+\lfloor\xi q\rfloor\le r+\lfloor\xi r\rfloor$
and we pass a common bit bound $b'=O_\xi(b+\log(2n))$ for $X,Y,A$,
verification fits $\SO_\xi(\cost(n,r,b))$. So do the fallback and factor recovery.
\end{proof}

\step{Other rank thresholds.}
The same proof works with $T=\lfloor n^\gamma\rfloor$ for any
fixed $1/2<\gamma<4/5$. Take rationals
$1/2<\alpha<\gamma<\beta<4/5$. Try the cap $T_0=\lfloor n^\alpha\rfloor$,
handling the finitely many orders with $2T_0>n$ directly.
Failure or rejection implies $r>T_0$, so use a traversal slack below
$2\alpha-1$. Acceptance gives $r\le q+T\le2\lceil n^\beta\rceil$.
Recompute with cap $\min(n,2\lceil n^\beta\rceil)$.
Choosing $\ee>0$ with $\beta(5/4+\ee)\le1$ in
Theorem~\ref{thm:cap} keeps both profile computations within
$\SO(n^2b)$. The algorithm never needs to evaluate $n^\gamma$.

\step{Rectangular inputs and prefixes.}
If any of the three assertions holds, the batching argument in
Section~\ref{sec:fullproof} with the optimal square cost gives
$\SO((mn+(m+n)r^2)b)$ for every rectangle. The same clocked search
gives $\SO((mn+(m+n)q^2)b)$ for a prefix of length $q=\min(s,r)$.
Conversely the complete square problem is a special case.

\subsection{Short integer factors for the interpolant}\label{sec:integer}

For Theorem~\ref{th:eq}, choose rows that bound $CW^{-1}$ and encode
its fractional parts in a finite group. This encoding tests integrality
and yields short factors without forming the dense interpolant.

Let $C\in\Z^{n\times q}$ have independent columns. For a choice of
$q$ rows $I$ with $W=C[I,:]$ nonsingular, suppose
\begin{equation}\label{eq:selbound}
 \mx{CW^{-1}}\le K_{\rm sel},\qquad
 1\le K_{\rm sel}\le (64n)^{\lceil\log n\rceil+3}.
\end{equation}
Proposition~\ref{prop:selector} attains the upper endpoint for
nested row sets. Here a single set suffices, independent of the
LU pivot rule, so we can attain
\begin{equation}\label{eq:finalrows}
                    \op{CW^{-1}}_2\le 6n.
\end{equation}

\step{Choosing the rows.}
Use Lemma~\ref{lem:qr} to round the thin orthonormal factor $Q$ of
$C$ to $Q_0$. Apply Lemma~\ref{lem:local} to all $q$ columns of $Q_0$.
Put $V=Q_0[I,:]^{-1}$, $X_0=Q_0V$ and $E_0=Q-Q_0$.
Since $\op{X_0}_2\le3n$ and $\sm(Q_0)\ge1/2$, we have
$\op V_2\le6n$. For $e=\op{E_0}_2\le n\delta$, the mesh
in~\eqref{eq:constants} gives $6ne<1/4$ and $e<1/4$.
It follows that $Q[I,:]$ is invertible and
\[
 Q\,Q[I,:]^{-1}=(X_0+E_0V)(I_q+E_0[I,:]V)^{-1},\qquad
 \op{Q\,Q[I,:]^{-1}}_2\le\frac{3n+6ne}{1-6ne}\le6n.
\]
An invertible change of column basis cancels in the interpolant,
so $CW^{-1}=Q\,Q[I,:]^{-1}$. This proves~\eqref{eq:finalrows}
in $\SO(nq^2b)$ bit operations. We may take $K_{\rm sel}=6n$.

\begin{lemma}[Splitting a generated subgroup]\label{lem:split}
Let $G=\bigoplus_{\nu=1}^q\Z/s_\nu\Z$ and
$H=\langle a_1,\ldots,a_n\rangle\le G$. Let
$L=\sum_\nu(1+\lceil\log s_\nu\rceil)$. In $\SO(nqL)$ bit
operations one can compute $x_1,\ldots,x_m\in H$ of orders $d_j>1$
and coefficients $0\le c_{ij}<d_j$ such that
\[
           H=\bigoplus_{j=1}^m\langle x_j\rangle,\qquad
           a_i=\sum_{j=1}^m c_{ij}x_j,\qquad m\le q .
\]
The orders satisfy $d_{j+1}\mid d_j$. The trivial subgroup gives
an empty list. The algorithm requires no prime factorization.
\end{lemma}
\begin{proof}
Use the pairing $\pair{x}{y}=\sum_\nu x_\nu y_\nu/s_\nu\bmod1$.
Three operations cost $\SO(L)$ each. A remainder tree reduces an
$O(L)$-bit scalar for multiplication. A balanced tree computes the
order of $x$ as the lcm of $s_\nu/\gcd(x_\nu,s_\nu)$. Another sums
the pairing fractions. Their denominators have total length $O(L)$
at each level even without cancellation.

\step{Finding a maximal order element.}
Let $d$ be the lcm of the current generator orders.
To combine elements $x,z$ of orders $a,c$, set
$D=\lcm(a,c)$, $j=\lceil\log(2D)\rceil$,
$e=\gcd(D,(D/c)^j\bmod D)$ and $f=D/e$. Then $e$ contains the
full prime powers of $D$ at primes where the valuation of $a$
exceeds that of $c$, and no others. Thus $e\mid a$, $f\mid c$,
and $\gcd(e,f)=1$. The element $(a/e)x+(c/f)z$ has order $D$
by coprimality. Modular powering uses only $O(\log(2L))$ products.
Folding this combination over all generators produces $x$ of order
$d$ in $\SO(nL)$ time. Stop if $d=1$.

\step{Splitting off the cyclic factor.}
Find $y\in G$ with $\pair{x}{y}=1/d\bmod1$.
At a coordinate of order $a>1$ invert
$x_\nu/\gcd(x_\nu,s_\nu)$ modulo $a$. The resulting coordinate
pairs to $1/a$. Use zero for order one. Merge two disjoint supports
with orders $a,c$ and local solutions $y_a,y_c$ by finding
$u a+v c=\gcd(a,c)$. The element $v y_a+u y_c$ pairs to
$1/\lcm(a,c)$. Balanced merging costs $\SO(L)$ by the same
length accounting, reducing the multipliers on the local supports.

For each current generator $z$, record
$c_z=d\pair{z}{y}\bmod d$. This is an integer residue since $dz=0$.
The map $z\mapsto c_z$ is a homomorphism to $\Z/d\Z$ sending $x$
to one. Replace $z$ by $z-c_zx$. The new generators span the
kernel, a direct complement of $\langle x\rangle$.

Repeat in the original coordinates. Each later order divides $d$.
For $m>0$, any prime dividing the last order divides all $m$ orders.
The corresponding prime-torsion subgroup has dimension $m$ in $H$ and
at most $q$ in $G$. Thus at most $q$ rounds of $\SO(nL)$ time
suffice, without finding the prime.
\end{proof}

\begin{theorem}[An integer factorization of small width]\label{th:short}
Let $C\in\Z^{n\times q}$ have independent columns, $1\le q\le n$,
and let $D\in\Z^{q\times n}$. Assume the entries of $C,D$ have
magnitude at most $2^b$. Let $I$ select $q$ rows such that
$W=C[I,:]$ is nonsingular and satisfies~\eqref{eq:selbound}.
For fixed $0<\xi\le1$, a deterministic algorithm tests whether
$CW^{-1}D$ is integral in $\SO_\xi(nq^2b)$ bit operations.

If the product is integral, the algorithm returns integer factors
$X,Y$ with $XY=CW^{-1}D$ in the same time. It never forms $XY$.
The inner dimension is at most
$q+\lfloor\xi q\rfloor$. Each entry has
$O_\xi(b+\log(2n)+\log K_{\rm sel})$ bits, hence
$O_\xi(b+\log^2(2n))$ in general and $O_\xi(b+\log(2n))$
for the rows in~\eqref{eq:finalrows}.
\end{theorem}

\begin{proof}
\step{Representing the fractional parts.}
The reduced outer product adjoint of~\cite[Corollary 4.4]{ZW} gives
\[
        W^{-1}\equiv F S^{-1} E\pmod 1,\quad
        S=\diag(s_1,\ldots,s_q),\quad \prod_\nu s_\nu=|\det W|.
\]
The integer matrices $F,E$ are reduced by columns and rows,
respectively. A fixed subcubic exponent absorbs the subpolynomial
overhead, giving $\SO(q^3b)$ time. Put $h=b+\lceil\log(2n)\rceil$.
Hadamard gives $\log|\det W|\le qh$.

Let $G=\bigoplus_\nu\Z/s_\nu\Z$ and define
$\varphi(x)=x^TS^{-1}E\bmod1$, using representatives in $[0,1)$.
This map is injective. Indeed, $u\mapsto uW^{-1}\bmod1$ on integer
rows has kernel $\Z^{1\times q}W$ and image of order $|\det W|$.
It factors through $\varphi$, whose domain has that same order.

Let $a_i$ be row $i$ of $CF$ reduced in $G$, so $\varphi(a_i)$
is the fractional part of row $i$ of $CW^{-1}$. Apply
Lemma~\ref{lem:split} to $H=\langle a_1,\ldots,a_n\rangle$ with
$L=O(qh)$. Put $y_j=\varphi(x_j)$.

\step{Testing integrality.}
Since $D$ is integral and both lists generate $H$, the product
$CW^{-1}D$ is integral exactly when every $y_jD$ is integral.
Precompute $ED$ reduced by rows modulo $S$. For both $CF$ and $ED$,
coordinate $\nu$ costs $O(h+\log s_\nu)$ bits per operand, giving
$\SO(nq^2b)$ time in total. The test uses at most $qn$ pairings,
each costing $\SO(qh)$. Reject if any test fails.

\step{Expanding the largest orders.}
Only the largest cyclic factors need extra columns.
Set $a=\lceil 2/\xi\rceil$, $s=\lfloor q/a\rfloor$,
$l=\min(s,m)$ and $B=2^{ah}$. For $j\le l$, expand $c_{ij}$
in $\ell_j=\lceil\log(d_j)/(ah)\rceil$ base-$B$
digits, giving a matrix $U\in\Z^{n\times p}$. Since
$\prod_jd_j\le|\det W|$,
\[
 p=\sum_{j\le l}\ell_j\le l+\lfloor q/a\rfloor
       \le 2s\le\lfloor\xi q\rfloor .
\]
For each digit position $0\le t<\ell_j$, put the row
$\varphi(B^t x_j)$ in $V$. Then $VD$ is integral and
$\mx{VD}\le q2^b$. Subtracting these contributions leaves
$R=CW^{-1}-UV$ with $\mx R\le K_{\rm sel}+pB$. Each row of $R$
belongs to
\[
              \mathcal L=\Z^{1\times q}+\sum_{j>l}\Z y_j .
\]
A basis of $\mathcal L$ lets us encode each possibly fractional row
of $R$ by exactly $q$ integers.

\step{A basis and its inverse.}
We seek a row basis $P$ of $\mathcal L$ with integral inverse
and $O_\xi(h)$-bit entries in both matrices.
If $l=m$, take $P=I_q$. Otherwise put $t=m-l$, $M=d_{l+1}$,
$e_i=d_{l+i}$ and $z_i=e_i y_{l+i}\in\Z^{1\times q}$ for
$1\le i\le t$. Then $e_i\mid M$ and
\[
 (s+1)\log M\le\log|H|\le qh,\qquad \log M\le ah .
\]
If $s=0$, then $q<a$ is bounded for fixed $\xi$. Triangularize
the at most $2q$ generators of $M\mathcal L$ by unimodular two-row
operations using extended gcd. Discard zero rows and divide by $M$.
Each of the $O_\xi(1)$ operations increases the maximum bit length
by at most a constant factor. The basis and its inverse by minors
therefore have $O_\xi(h)$-bit entries. The inverse is integral
because $\mathcal L$ contains every unit row.

For $s\ge1$, the bound $t\le q-s$ leaves at least $s$ spare
columns. We use them to construct a unimodular integer matrix
$S_*$ satisfying
\[
 S_*[i,:]\equiv z_i\pmod {e_i}\quad(1\le i\le t),\qquad
 \log(2+\mx{S_*}+\mx{S_*^{-1}})=O_\xi(h).
\]

\step{Completing the prescribed rows.}
Fix a prime $p_0\mid M$. Call row $i$ active if $p_0\mid e_i$.
The active $z_i$ are independent modulo $p_0$. Indeed, $z_i/p_0$
modulo one represents $(e_i/p_0)y_{l+i}$. These elements of order
$p_0$ are independent by injectivity of $\varphi$ and the direct
sum decomposition.

On the $p_0$-power component of $\Z/M\Z$, keep the active $z_i$.
Fill the remaining slots with distinct unit rows in nonpivot
columns modulo $p_0$. Chinese remaindering gives a $t\times q$
matrix $T$ modulo $M$ of full row rank over every residue field,
with row $i$ congruent to $z_i$ modulo $e_i$.

We can work componentwise without factoring $M$. To test $x$
on a current divisor $N>1$ of $M$, split $N$ into coprime parts
\[
 N_0=\gcd(N,x^{\lceil\log N\rceil}\bmod N),\qquad N_1=N/N_0 .
\]
Each prime power of $N$ lies wholly in one part. Discard parts of
modulus one. On $N_1$, $x$ is a unit. On $N_0$ it vanishes in
every residue field. Applying this test to $e_i$ identifies active
rows. In elimination, pivot only on units. On $N_0$ skip $x$ as a
pivot but retain it in ring arithmetic. For example, $2$ vanishes
modulo $2$ but survives modulo $4$. This preserves the pivot
positions in each residue field.

\step{Lifting by column operations.}
A shear adds linear combinations of one set of columns to a disjoint
set. Its inverse negates the coefficients. We reduce $T$ on the
right to $[\,I_t\ \ 0\,]$ modulo $M$ using $O_\xi(1)$ shears.
Lifting each coefficient to $[0,M)$ keeps every shear unimodular
over the integers.

Suppose $[\,A_0\ \ B_0\,]$ has full row rank in every residue
field and $A_0$ is square. To make $A_0+B_0C_0$ invertible, choose
a maximal independent set of columns of $A_0$ in each residue field.
Complete it to a basis with columns of $B_0$. Add these one to one
to the unchosen columns of $A_0$. The sums form a basis modulo
the span of the chosen columns. Recombine the zero-one choices
for $C_0$ by the splitting rule above. A second shear
clears $B_0$ using the invertible first block. Applied to $T$ this
leaves $[\,A_1\ \ 0\,]$ with $A_1$ invertible and at least $s$
spare columns.

Process at most $s$ rows per batch. Once the preceding rows are
unit rows, the remaining square diagonal block is invertible.
On its first $v\le s$ rows use the same rule to make the leading
$v\times v$ block $J$ invertible. Normalize $J$ using $v$ spare
zero columns. For upper and lower unit block shears $U_0(B)$ and
$L_0(B)$ with off-diagonal block $B$, we have
\[
 \begin{aligned}
 \diag(K,K^{-1})={}&U_0(K)L_0(-K^{-1})U_0(K)\\
                   &{}\cdot U_0(-I)L_0(I)U_0(-I).
 \end{aligned}
\]
Take $K=J^{-1}$. This normalizes the current block and restores
the spare zero columns modulo $M$. With one shear, clear all other
entries of the current rows, including those in earlier columns.
The normalized columns vanish in earlier rows, so those rows stay
fixed. The remaining diagonal block is invertible by block
triangularity. We use $O(1+t/s)=O_\xi(1)$ shears in all.

Let $L_*$ be the product of the lifted shears in application order.
Since $TL_*\equiv[I_t\ 0]\pmod M$, the first $t$ rows of
$S_*=L_*^{-1}$ agree with $T$ modulo $M$. Each shear and its inverse
have entries of magnitude at most $M$, giving the stated height. Set
\[
 \Delta=\diag(e_1,\ldots,e_t,1,\ldots,1),\qquad P=\Delta^{-1}S_* .
\]
Since $P^{-1}=S_*^{-1}\Delta$ is integral, the rows of $P$ span
every unit row over $\Z$. Modulo integer rows they give
$y_{l+1},\ldots,y_m$ and zeros. Thus they form a basis of $\mathcal L$.

\step{Cost of splitting.}
For each column, first partition the current modulus $N$ by the
first usable pivot row, with a separate part if no pivot exists.
Read the current column after all previous pivot operations.
Use $O(q)$ tests on the unassigned part. Only then distribute
the current matrix among the parts by a remainder tree for each
entry. Including the pivot update, this
costs $\SO(q^2(1+\log N))$ per column on this component.

At a fixed column, all component moduli are coprime. Their bit
lengths sum to $O(1+\log M)$. Use the same trees to reduce the
orders $e_i$ for the active-row tests. The same cost covers
inversion, since an invertible matrix has a unit pivot at every
step after splitting. Recombine by balanced Chinese remainder
trees. For $s\ge1$ the $O(1+t/s)$ batches and the lifted products
cost $\SO_\xi(q^3b)$ in total. Computing the $y_j$ takes $O(q^2)$
pairings with columns of $E$, each costing $\SO(qh)$.

\step{Recovery at small precision.}
The desired integer factors are
\begin{equation}\label{eq:short}
       X=[\,RP^{-1}\ \ U\,],\qquad
       Y=\begin{bmatrix}PD\\VD\end{bmatrix}.
\end{equation}
The rows of $RP^{-1}$ are integer coordinates in our basis.
The integrality test ensures that $PD$ is integral. Thus
$XY=RD+UVD=CW^{-1}D$ with width $q+p$. The bounds on $R,P,P^{-1}$
and the digits give the entry lengths.

Compute the $p$ elements $B^t x_j$ by remainder trees. Pairing them
with the columns of $E$ gives all $pq$ entries of $V$ in
$\SO_\xi(q^3b)$ time. Each pairing costs $\SO(qh)$.

Use a sieve and a remainder tree~\cite[Section 2.3]{ZW} to find
a prime avoiding $|\det W|$ among the first $qh+1$ primes.
An upper bound on the magnitude of every output entry is
\[
 \max\{B,\ q(K_{\rm sel}+pB)\mx{P^{-1}},\
                  q2^b(1+\mx P)\}.
\]
Take the least power $Q$ of the prime exceeding twice this bound
rounded up to an integer. With a supplied $K_{\rm sel}$ this uses
$O_\xi(h+\log K_{\rm sel})$ bits. Otherwise the upper endpoint
of~\eqref{eq:selbound} gives $O_\xi(h+\log^2(2n))$ working bits.
The soft time bound still holds, and the actual interpolation
norm determines the output lengths.

The reduced denominators in $W^{-1},P,V$ divide $|\det W|$, so
they are units modulo $Q$. Reduce the paired fractions and invert
$W$ by elimination over the prime field followed by Newton lifting.
Evaluate~\eqref{eq:short} modulo $Q$ and center the two factors.
Reductions cost $\SO_\xi(q^3b)$ and classical products cost
$\SO_\xi(nq^2b)$. We never form the dense matrix $XY$.
\end{proof}

\step{Trading width for entry length.}
For any integer $2\le a\le q$, the same construction gives width
at most $q+2\lfloor q/a\rfloor$ and entry lengths
$O(a^2h+\log K_{\rm sel})$ in $\SO(a^2nq^2b)$ bit operations.
Indeed, $\log M\le ah$ and $t/s\le2a$. We use $O(a)$ shears with
$O(ah)$-bit coefficients. The component computations over all
batches cost $\SO(a^2q^3b)$. In the digit step, $B^t<d_j$
still bounds each scalar by $O(qh)$ bits.

Multiply the lifted shears and their inverses in balanced trees.
Each product adds at most $\log q$ bits to the sum of the operand
lengths. The bounds therefore sum to $O(a^2h)$ per level. Adding
$\log K_{\rm sel}$ covers the final modular computation. Thus
$a\le q$ may grow polylogarithmically at polylogarithmic cost.

\begin{corollary}[Short integer factors]\label{cor:factor}
Fix $0<\xi\le1$ and put $N=\max(m,n)$. Every $A\in\Z^{m\times n}$
of rank $r$ with $|A_{ij}|<2^b$ is a product of two integer matrices
of width at most $r+\lfloor\xi r\rfloor$ and entry lengths
$O_\xi(b+\log(2N))$. Given $r>0$ independent columns, the
construction takes $\SO_\xi((m+n)r^2b)$ bit operations.
\end{corollary}
\begin{proof}
Pad the selected columns to length $N$ with zeros and select
rows by~\eqref{eq:finalrows}. No zero row can occur in $W$.
Pad the selected rows of the input on the right, giving $D$.
Independence and spanning give $CW^{-1}D$ equal to the padded
input. Apply Theorem~\ref{th:short} with $K_{\rm sel}=6N$ and
discard the padding in the factors. At rank zero use an empty
product. Any such product needs width at least $r$ by rank.
\end{proof}

\section{Optimal LU for matrices with low-rank blocks}\label{sec:local}

The verifier in Theorem~\ref{th:eq} keeps $Z=A$ in the original
order, so it can exploit structure in $A$ even for arbitrary $X,Y$.

\begin{theorem}[LU with a local rank bound]\label{th:range}
Fix $0<\eta<1/2$. Set $m=\lceil\sqrt n\rceil$ and partition $A$
into consecutive $m\times m$ blocks, padding the boundary with zeros.
If each block has rank at most $m^{1/2-\eta}$, a deterministic
algorithm computes explicit LU in $\SO_\eta(\cost(n,r,b))$ bit
operations. The algorithm needs no rank information. On every
input it is correct and satisfies~\eqref{eq:full}, with constants
depending on $\eta$.
\end{theorem}

\begin{lemma}[Computing the mixed term]\label{lem:mixed}
Under the block rank condition of Theorem~\ref{th:range} on $Z$,
a deterministic algorithm decides~\eqref{eq:mmv} in
$\SO_\eta(\cost(n,k,b))$ bit operations. In the same time on other
inputs, it either answers correctly or reports that the method
does not apply.
\end{lemma}
\begin{proof}
\step{Factoring each block.}
Use a slightly smaller positive rational $\eta$ if necessary.
For each block $B=Z[I,J']$, run the profile algorithm of
Section~\ref{sec:fullproof} for the $\SO_\eta(m^2b)$ time allowed
at ranks up to $m^{1/2-\eta}$. Report inapplicability on timeout
or above this threshold. Handle zero blocks directly.

For a nonzero block, take its independent profile columns $C$.
Choose rows $I_0$ by~\eqref{eq:finalrows} and put $W=C[I_0,:]$.
Then $\op{CW^{-1}}_2\le6m$, and
\[
                     B=CW^{-1} B[I_0,:]
\]
gives integer factors $B=UV$ by Theorem~\ref{th:short} with
$\xi=1$. Their width is $t\le 2m^{1/2-\eta}$ and their entries
have $O(b+\log(2m))$ bits. Selection and construction cost
$\SO(m^2b)$ because the local rank is at most $\sqrt m$. Check
$UV=B$ explicitly by Lemma~\ref{lem:thin} in $\SO_\eta(m^2b)$
time. Report inapplicability if construction or verification fails.

\step{Testing equality with one scalar.}
Write $P=XY$ and let $\pair{\cdot}{\cdot}_F$ denote the Frobenius
inner product. Use the identity
\begin{equation}\label{eq:norm}
 \op{Z-P}_F^2=\op Z_F^2+\tr((X^T X)(YY^T))-2\pair{Z}{P}_F
\end{equation}
This sum of integer squares vanishes exactly when $Z=XY$.
Dot products give the first two terms on the right in
$\SO((n^2+nk^2)b)$ time. For the mixed term, write $X_I=X[I,:]$
and $Y_{J'}=Y[:,J']$ with zero padding. Each block contributes
\[
       \pair{UV}{X_I Y_{J'}}_F
           =\pair{U^T X_I}{VY_{J'}^T}_F .
\]
Group the $k$ coordinates in batches of at most $m$. After
transposition and padding, both products have shape $m\times m$
by $m\times t$. Lemma~\ref{lem:thin} costs $\SO_\eta(m^2(1+k/m)b)$
per block. Accumulators use $O(b+\log(2n))$ bits. The
$O(n^2/m^2)$ blocks fit the budget since
\[
            n^2 k/m\le n^{3/2}k\le (n^2+nk^2)/2 .
\]
The same cost covers clocked attempts on blocks of higher rank.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:range}]
In Theorem~\ref{th:eq} take $\xi=1$ and use Lemma~\ref{lem:mixed}
to verify $Z=A$ at width $k\le2q\le2r$ with $O(b+\log(2n))$-bit
entries. There are three cases.
\begin{itemize}
\item Equality gives $r=q$ by~\eqref{eq:interprank}. Recompute the
profile with cap $q$ and recover LU by Theorem~\ref{thm:cap} and
Proposition~\ref{prop:known}.
\item Failed integrality or equality implies $r>T$, so the
large-rank algorithm meets the target.
\item If the block method is inapplicable, use Theorem~\ref{thm:full}.
The attempt costs $\SO_\eta(\cost(n,r,b))$, preserving the general bound.
\end{itemize}
\end{proof}

\begin{example}[A dense matrix of rank $\sqrt n$]
Let $n=m^2$ and take $A=(I_m+\mathbf 1\mathbf 1^T)\otimes
(\mathbf 1\mathbf 1^T)$ where $\mathbf 1$ has length $m$.
Every entry is $1$ or $2$. The block ranks are one and the
global rank is $m=\sqrt n$. The proof requires no Kronecker structure
and allows unrelated left and right factors in different blocks.
\end{example}

\step{Other block sizes.}
For any fixed $\lceil\sqrt n\rceil\le m\le n$ the same rank condition
suffices since $n^2k/m$ only decreases. For a dyadic partition into
rectangles of total area $O(n^2)$, impose the condition on each
shorter side $\ell\ge\sqrt n$. Splitting each rectangle into squares
of order $\ell$ and padding the last one at most doubles its area.

\step{Entries outside the blocks.}
For the mixed term, each remaining nonzero entry of $Z$ requires
one dot product. Thus $s$ such entries cost $\SO(skb)$, which fits
the budget for $s=O(n^{3/2})$. The other terms in~\eqref{eq:norm}
use the global Gram matrices.

\section{Product verification and a rank test}\label{sec:filter}

We reduce product verification to a rank test on $Z$. First we
check projections of $D=Z-XY$ from~\eqref{eq:mmv}. Any nonzero
error that survives has high rank, separating the possible ranks
of $Z$ into two ranges. Using~\eqref{eq:roundscales}, set
\begin{equation}\label{eq:windowscale}
        K=K(n),\qquad w=\lfloor n/F(n)\rfloor .
\end{equation}
Here $w=n^{1-o(1)}$. Assume $2K<w$ and $2w\le n$. For the
finitely many smaller orders, compute the product directly.

\begin{theorem}[LU and a test on one matrix]\label{th:gap}
Computing explicit LU deterministically in $\SO(\cost(n,r,b))$
bit operations at arbitrary unknown rank is equivalent to the
following task. Given $(n,k,b,Z)$ with $\lceil\sqrt n\rceil\le k\le K$,
one uniform deterministic algorithm must run in
$\SO(\cost(n,k,b))$ bit operations and satisfy
\begin{equation}\label{eq:gap}
   \text{accept if }\rk Z\le k,\qquad
   \text{reject if }\rk Z\ge 2w+2-k .
\end{equation}
At intermediate ranks either answer is allowed within the same
time bound. The algorithm receives only $Z$ and the parameters.
\end{theorem}

At $k=\lceil\sqrt n\rceil$ the budget is $\SO(n^2b)$.
The rejection threshold $n^{1-o(1)}$ eventually exceeds $n^\alpha$
for every fixed $\alpha<1$. In Theorem~\ref{th:eq}, the test
also receives the factors and must detect errors of rank above
$n^{3/4}$.

We combine the bivariate substitutions of Forbes and
Shpilka~\cite{FS} with two one-sided checks inspired by Bennett
et al.~\cite{BGGW}. Overlapping windows evaluate the substitutions
using small matrix products. Exact integer comparisons handle
errors that vanish modulo the chosen prime.

\begin{theorem}[Rank and support of a surviving error]\label{th:filter}
For $1\le k\le n$, a deterministic test costing
$\SO(\cost(n,k,b))$ bit operations always passes $D=0$.
If a nonzero $D$ passes, then $d=\rk D$ satisfies
\begin{equation}\label{eq:survive}
  2w+2\le d\le n-w,\qquad
  \nnz(D)\ge(w+d)(w+1).
\end{equation}
Moreover every nonzero row and column has at least $w+1$ nonzeros.
\end{theorem}

\subsection{The measurements and their cost}
Index from zero. Find a prime $10n<p<20n$ and a primitive root
$g$ modulo $p$ in $\SO(n)$ bit operations. By Bertrand's postulate
a sieve suffices for $p$. Factor $p-1$ by trial division and test
successive candidates for $g$. Then $\omega=g^2$ in $\F_p$ has
order $(p-1)/2\ge5n$.
Set $a_0=\lceil(2n-1)/w\rceil$ and form the integer Hankel matrix
\[
 M_{a,j}=[g^{(a+j)^2}]_p,\qquad
 0\le a<(a_0+1)w,\quad 0\le j<n ,
\]
where brackets denote least nonnegative residues. Let $H_0$ be
the first $w$ rows. For $0\le z<a_0$ let $M_z$ contain the $2w$
rows starting at $zw$. Over the integers, check
\begin{align}
     M_z Z M_z^T&=(M_z X)(Y M_z^T) &&(0\le z<a_0), \label{eq:windowchecks}\\
     H_0 Z&=(H_0 X)Y,\qquad
     Z H_0^T=X(YH_0^T). &&\label{eq:sides}
\end{align}
Reject as soon as an equality fails. Passing is provisional.

\step{Cost of the linear transforms.}
Multiplying a length-$n$ vector by $M$ convolves its reversal
with the Hankel coefficients. For $O(b+\log(2n))$-bit entries,
integer packing with guard bits, splitting signs if needed, costs
$\SO(nb)$~\cite{BZ}. Compute $MZ$, $MX$ and $YM^T$ with $O(n+k)$
such products. Each row of $MZ$ occurs in at most two windows.
Apply the right transforms by the same rule. All left sides,
including the one-sided checks, cost $\SO(n^2 b)$ in total.
Intermediate entries use $O(b+\log(2n))$ bits.

\step{Cost of the ordinary products.}
Partition the long side of each one-sided check into groups of size
$w$. This leaves $O(n/w)$ products of outer sizes at most $2w$
and width $k$. By the second bound in~\eqref{eq:thin}, the cost is
\[
 \SO\left(\frac{n}{w}\big(w^2 F(2w)+wk^2\big)b\right)
 \ \subseteq\ \SO(\cost(n,k,b)).
\]
Indeed $2w\le n$ and $w F(2w)\le w F(n)\le n$.

\subsection{Why a nonzero error must have high rank}
\begin{lemma}[Signed shifts]\label{lem:shifts}
If $D\ne0$ satisfies~\eqref{eq:windowchecks}, then $\rk_\Q D\ge 2w+2$.
\end{lemma}
\begin{proof}
Let $\nu$ be the minimum $p$-adic valuation of a nonzero entry
of $D$. Divide the integer identities $M_zDM_z^T=0$
from~\eqref{eq:windowchecks} by $p^\nu$ before reducing modulo $p$.
Then $B=p^{-\nu}D\bmod p$ is nonzero and $M_zBM_z^T=0$ over $\F_p$
for every window, even if $D\bmod p=0$. Only the proof uses $\nu$.

Define
\[
 F(x,y)=\sum_{0\le i,j<n} B_{ij} g^{i^2+j^2}x^iy^j\in\F_p[x,y].
\]
Modulo $p$, $M_{a,i}=g^{a^2}g^{i^2}\omega^{ai}$. Hence
$F(\omega^u,\omega^v)=0$ whenever both row indices lie in one
window.
For $-w\le h\le w$ and $0\le a\le2n-2$, the two indices
\[
             u=a+\max(0,-h),\qquad u+h=a+\max(0,h)
\]
belong to window $\lfloor a/w\rfloor$. Indeed the larger offset
from its start is at most $(w-1)+w$. Thus the polynomial
$F(x,\omega^h x)$ vanishes at $2n-1$ distinct powers of $\omega$.
Its degree is at most $2n-2$, so it vanishes identically.

For a fixed antidiagonal $i+j=l$, the coefficient of $x^l$
in these identities gives
\[
        \sum_{i+j=l} B_{ij}g^{i^2+j^2}(\omega^j)^h=0
                  \qquad(-w\le h\le w).
\]
Scaling away the negative starting exponent gives a Vandermonde
matrix on the distinct nonzero nodes $\omega^j$. Any set of at
most $2w+1$ columns is independent. Thus each nonzero antidiagonal
of $B$ has at least $2w+2$ nonzeros.

On the first such antidiagonal, take the rows of its nonzeros in
increasing order and their columns in decreasing order. Earlier
antidiagonals vanish, so this submatrix is lower triangular with
nonzero diagonal. Hence $\rk_{\F_p}B\ge2w+2$. Its nonsingular
minor lifts to a nonzero minor of $p^{-\nu}D$, which has the same
rational rank as $D$.
\end{proof}

\subsection{How many errors survive a low-rank correction?}

The rank-$h$ rigidity $\Rg_B(h)=\min_{\rk P\le h}\nnz(B-P)$
counts the fewest entries one must change over the given field
to reduce the rank to at most $h$. The one-sided tests force high
rigidity.

\begin{proposition}[Rigidity]\label{prop:rigid}
Let $D$ have positive rank $d$ and satisfy~\eqref{eq:sides}.
Then $d\le n-w$ and for every $0\le h<d$,
\begin{equation}\label{eq:rigid}
  \Rg_D(h)\ \ge\ (w+d-h)
           \left\lceil\frac{w+1}{h+1}\right\rceil .
\end{equation}
In fact, after any rank-$h$ correction at least $w+d-h$ rows and
as many columns each have at least $\lceil(w+1)/(h+1)\rceil$ nonzeros.
\end{proposition}
\begin{proof}
By the Vandermonde formula, any $w$ columns of $H_0$ are independent
modulo $p$, hence over $\Q$. Thus a subspace of $\ker H_0$ supported
on $s$ coordinates has dimension at most $\max(0,s-w)$. Both the
column space of $D$ and its transposed row space lie in this kernel,
giving $d\le n-w$ and minimum nonzero weight $w+1$.

Put $S=D-P$, $\rk P\le h$. Call a column light if its weight in $S$
is at most $\lfloor w/(h+1)\rfloor$. Among any $h+1$ light columns,
take a nontrivial dependence in $P$. The same combination in $D$
equals that in $S$, of weight at most $w$. It lies in $\ker H_0$
and thus vanishes. Hence the light columns of $D$ span a space of
dimension at most $h$.

Restricting the row space of $D$ to light positions therefore leaves
a kernel of dimension at least $d-h>0$. Its transpose lies in
$\ker H_0$, so at least $w+d-h$ positions remain outside the light
set. Each corresponding column of $S$ has weight at least
$\lfloor w/(h+1)\rfloor+1=\lceil(w+1)/(h+1)\rceil$.
Transposition gives the row bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:filter}]
A true equality passes all comparisons. Apply Lemma~\ref{lem:shifts}
and Proposition~\ref{prop:rigid} at $h=0$ to a nonzero survivor.
The cost was proved above.
\end{proof}

\subsection{Proof of the rank equivalence}\label{sec:ranktest}

\begin{proof}[Proof of Theorem~\ref{th:gap}]
\step{From LU to the rank test.}
Run optimal LU on $Z$ for its worst-case time through rank $k$,
including all constant and logarithmic factors. Accept only if it
finishes and reports rank at most $k$. This meets~\eqref{eq:gap}
within budget at every rank.

\step{From the rank test to verification.}
For $k>K$ compute $XY$ using~\eqref{eq:thin} in $\SO(nk^2b)$ time.
Otherwise set $k'=\max(k,\lceil\sqrt n\rceil)$.
Then $\cost(n,k',b)=O(\cost(n,k,b))$. Apply Theorem~\ref{th:filter}
and reject if any comparison fails.

After a pass, apply~\eqref{eq:gap} to $Z$ with parameter $k'$.
If $D=0$ then $\rk Z\le k\le k'$. If $D\ne0$ then
\[
     \rk Z\ge\rk D-\rk(XY)\ge 2w+2-k\ge 2w+2-k'.
\]
Thus the test never sees an intermediate rank. Exact verification
at every width gives optimal LU by Theorem~\ref{th:eq}.
\end{proof}

\step{A test without a width parameter.}
Equivalently, give the test only $Z$. Require acceptance at rank
$s\le K$ in $\SO(\cost(n,s,b))$ time and forbid acceptance at rank
at least $2w+2-K$. Above rank $K$ the test need not halt.
Optimal LU gives such a test. Conversely, after the preliminary
checks, accept only if the test accepts within its budget at $k'$.
The same rank inequalities prove correctness.

\begin{corollary}[Rigid negative instances]\label{cor:rigid}
In~\eqref{eq:gap} it suffices to require rejection at high rank
only for matrices that also satisfy
\begin{equation}\label{eq:Z}
 \Rg_Z(h)\ \ge\
 (3w+2-h-k)\left\lceil\frac{w+1}{h+k+1}\right\rceil ,
 \qquad 0\le h<2w+2-k .
\end{equation}
The resulting decision problem remains equivalent to optimal LU.
\end{corollary}
\begin{proof}
On a false pass $d\ge2w+2$. For $\rk R\le h$ write
$Z-R=D-(R-XY)$ where $\rk(R-XY)\le h+k$. Apply
Proposition~\ref{prop:rigid}. Increasing the width to $k'$ only
weakens the resulting conditions. The converse again follows by
clocking LU.
\end{proof}

For $k=\lceil\sqrt n\rceil$ and $h=k$, the bound in~\eqref{eq:Z}
is $n^{3/2-o(1)}$. The filter alone decides equality if $Z$ lies
closer than this bound to some rank-$k$ matrix, without needing
its decomposition. At every rank the filter detects any nonzero
$D$ of weight below $(3w+2)(w+1)=n^{2-o(1)}$.

\begin{corollary}[Allowing exceptional block rows and columns]\label{cor:exceptions}
Theorem~\ref{th:range} still holds if one can
remove at most $\lfloor w/m\rfloor$ block rows and block columns
in total to obtain the stated local rank bound. The removed indices
need not be supplied.
\end{corollary}
\begin{proof}
Apply the filter. Try the factorizations of Lemma~\ref{lem:mixed}
on each block with the same time limits. Store the successes.
For each failure, join its block row to its block column in a
bipartite graph. The exceptional indices form a vertex cover.

Find a minimum cover by augmenting paths and alternating reachability
in $O(\lceil n/m\rceil^3)$ operations. If its size exceeds the
allowance, use the unrestricted algorithm. Otherwise delete the
rows and columns it selects. On the remaining rectangle, reuse the
stored factors and restrict the Gram matrices in~\eqref{eq:norm}
to the retained indices. Reject if the rectangle contains an error.

Each retained row of $D$ is now supported on at most $w$ deleted
columns, so~\eqref{eq:sides} forces it to vanish. Each column is
then supported on at most $w$ deleted rows and also vanishes.
Apply the same LU reduction as in Theorem~\ref{th:range}.
\end{proof}

\subsection{Recovering missing entries of a product}\label{sec:mask}

Suppose $Z$ agrees with $XY$ outside a set $S$, the \emph{mask}.
Inside $S$ use zeros or arbitrary $b$-bit entries. Signed shifts
recover the product even if the marks cluster in a few rows or columns.

\begin{theorem}[Recovery on a known mask]\label{th:mask}
Let $X,Y,Z$ be as in~\eqref{eq:mmv}, $1\le k\le n$. Fix $c>0$ and
an integer $w\le W\le\lfloor n/2\rfloor$. Given a mask $S$ of
size at most $cnW$ and the promise that $Z=XY$ outside $S$, a
deterministic algorithm recovers the entire product in
\begin{equation}\label{eq:maskcost}
 \SO_c\big((n^2+nWF(n)+nk^2)b\big)
\end{equation}
bit operations. In particular, put
\[
 W_j=\min\{\lfloor n/2\rfloor,\lfloor(n+j^2)/F(n)\rfloor\}.
\]
Taking $W=W_k$ costs $\SO_c(\cost(n,k,b))$.
\end{theorem}

The decoder assumes correctness outside the mask without checking it.

\begin{proof}
\step{Distributing the marks.}
We decode one antidiagonal at a time. First arrange the columns to
give each antidiagonal fewer than $2W$ marks. If $W=0$, return $Z$.

Pad to order $N=(1+\lceil c\rceil)n$. Place the columns of
$Y$ and $Z$ in the same $n$ distinct slots among $N$, filling
unused slots with zeros. Pad the rows of $X,Z$ with zeros.
Let $L_d$ count the marks with $i+j=d\bmod N$. Each ordinary
antidiagonal lies in a single cyclic class. Set
\[
 M=\left\lfloor\frac{W}{8\lceil\log(2N)\rceil}\right\rfloor .
\]
If $M<4$, multiply directly and stop. This covers only finitely
many orders since $W\ge w=n^{1-o(1)}$. For $M\ge4$ set
\[
 f_0=8M,\qquad f_{l+1}=f_l+\lceil f_l/M\rceil .
\]
Place columns in order, minimizing
the increase in $\Psi=\sum_d f_{L_d}$ over unused slots. For a
column marked in rows $I$, slot $j$ costs
\[
                 \sum_{i\in I}\lceil f_{L_{i+j\bmod N}}/M\rceil .
\]
The marks in a column use distinct classes.
Since $\lceil f_l/M\rceil\le 9f_l/(8M)$, summing over all slots
and averaging over the at least $N-n$ available slots bounds the
chosen increment by $9|I|\Psi/(8M(N-n))$. Thus at every stage
\[
 f_0(1+1/M)^{\max_d L_d}\le\Psi
 \le N f_0\exp\left(\frac{9|S|}{8M(N-n)}\right).
\]
Using natural logarithms and $\ln(1+1/M)\ge1/(M+1)$ gives
\[
 \max_d L_d\le(1+1/M)(M\ln N+9W/8)
            \le25W/16<2W .
\]
Since $f_l\le8M\exp(9l/(8M))$ and $W/M=O_c(\log n)$, table entries
through $2W+1$ use $O_c(\log n)$ bits. Convolving each column's
reversed indicator cyclically with the increment array gives all
slot costs. Integer packing with guard bits, minimization and load
updates take $\SO_c(n)$ bit operations per column.

\step{Computing the moments.}
Use the windows of Lemma~\ref{lem:shifts} at order $N$ with
parameter $W$. Choose a prime $10N<p<20N$ and a primitive root $g$
modulo $p$. Take the least power $Q$ of $p$ exceeding
$2(2^b+k2^{2b})$. Compute $g^{(a+j)^2}$ directly modulo $Q$.
Since $\omega=g^2\bmod Q$ has order at least $5N$ modulo $p$,
the distinct nodes have unit differences modulo $Q$.

Subtract the two sides of~\eqref{eq:windowchecks} modulo $Q$.
The transforms cost $\SO_c(n^2b)$ since $\log Q=O_c(b+\log n)$.
There are $O_c(n/W)$ products of outer order $2W\le n$. Multiply
integer representatives and reduce the results modulo $Q$.
The second bound in Lemma~\ref{lem:thin} costs
$\SO_c((W^2 F(2W)+Wk^2)b)$ per product.
Since $F(2W)\le F(n)$, this gives~\eqref{eq:maskcost}.

For the padded error $D$, consider the polynomial
\[
 F(x,y)=\sum_{i,j<N}D_{ij}g^{i^2+j^2}x^iy^j\pmod Q .
\]
For each $-W\le h'\le W$, divide out the unit factors
$g^{u^2+(u+h')^2}$ as in Lemma~\ref{lem:shifts}. The windows give
$F(x,\omega^{h'}x)$ at $2N-1$ consecutive powers of $\omega$,
starting with exponent $\max(0,-h')$. These values determine the
polynomial since its degree is at most $2N-2$.

\step{Recovering one antidiagonal.}
On $i+j=d$, let $J$ be the set of marked column indices and
$t=|J|$. Skip empty sets. For $j\in J$, put $\lambda_j=\omega^j$
and $c_j=D_{d-j,j}g^{(d-j)^2+j^2}\lambda_j^{-W}$.
By the support hypothesis, the coefficients of $x^d$ for shifts
$h'=l-W$ give
\[
            m_l=\sum_{j\in J} c_j\lambda_j^l,\qquad 0\le l<t .
\]
The load bound guarantees these shifts are available. Form
\[
 H(T)=\prod_{j\in J}(1-\lambda_jT),\qquad
 A(T)=H(T)\sum_{l<t}m_lT^l\bmod T^t .
\]
The geometric series gives $A(T)=\sum_j c_j H(T)/(1-\lambda_j T)$,
as the right side has degree below $t$. Thus
\[
     c_j=-\lambda_j A(\lambda_j^{-1})/H'(\lambda_j^{-1}).
\]
The denominator is a unit even when the error is divisible by $p$.
Undo the unit scalings and center the residues. Since
$|D_{ij}|\le 2^b+k2^{2b}<Q/2$, this recovers each integer error.
Subtract the errors from $Z$ and undo the padding and placement.

\step{Interpolation cost.}
Packing multiplies length-$d$ polynomials over $\Z/Q\Z$ in
$\SO(d\log Q)$ bit operations. Monic divisors in remainder trees
reverse to series with unit constant term, invertible by precision
doubling. To interpolate values $v_i$ at nodes $x_i$, form
$G(T)=\prod_i(T-x_i)$, evaluate $G'$ at the nodes and sum
$(v_i/G'(x_i))/(T-x_i)$ in a product tree. The final numerator
takes the values $v_i$. For $d$ nodes this costs $\SO(d\log Q)$,
including unit inversions. The $2W+1$ interpolations and all
decodings thus cost $\SO_c((nW+|S|)b)$.
Finally $W_k F(n)\le n+k^2$, giving the claimed cost at $W_k$.
\end{proof}

The uniqueness statement below is the observed-corner completion
formula of Cai, Cai and Zhang~\cite[Proposition 1]{CCZ}, equivalently
the exact CUR identity~\cite[Theorem 4.1]{HH}. The mask condition
bounds the bit cost of computing the completion and its factors.

\begin{corollary}[Completion from observed rows and columns]\label{cor:complete}
Suppose an $n\times n$ integer matrix has at most $cnW_r$ missing
entries and admits a completion of rank at most $r$ with $b$-bit
entries. If the intersection of the fully observed rows and columns
has rank $r$, the completion is unique among matrices of rank at
most $r$. Given $r$, we can compute it and its explicit LU
deterministically in $\SO_c(\cost(n,r,b))$ bit operations.
\end{corollary}
\begin{proof}
If $r=0$, return zeros. Otherwise use Theorem~\ref{thm:cap} to
find a nonsingular $r$-minor $W$ in the observed intersection.
Let $C,R$ be the corresponding complete columns and rows. Every
completion of rank at most $r$ has zero Schur complement at $W$,
so it must equal $A=CW^{-1}R$.

We need only residues of $CW^{-1}$, even for large or fractional
entries. Compute $\det W$ in $\SO(r^3b)$ time. For the padded
order $N$ of Theorem~\ref{th:mask}, choose a prime $p>10N$ avoiding
$\det W$. Among the first $rh+1$ primes above $10N$ one works since
$|\det W|\le2^{rh}$. A sieve, a remainder tree and a primitive-root
search as in Section~\ref{sec:filter} cost $\SO_c(n+rh)$, since
$p=\SO_c(n+rh)$.

Take the least power $Q$ of $p$ exceeding $2^{b+1}$. Then
$\log Q=O_c(b+\log n)$. Starting with $V=W^{-1}\bmod p$, iterate
$V'=V(2I-WV)$ with doubled precision, truncated to $Q$.
Since $I-WV'=(I-WV)^2$, this gives $W^{-1}\bmod Q$ in
$\SO_c(r^3b)$ bit operations.
Compute $X=CW^{-1}\bmod Q$ and $Y=R\bmod Q$ in $\SO_c(nr^2b)$
time. Fill missing positions of $Z$ with zeros. Outside the mask,
$Z=XY$ in $\Z/Q\Z$.

Run the decoder of Theorem~\ref{th:mask} at width $r$ with window
$W_r$. Before centering, it needs only equality off the mask in
the ring and unit differences between nodes. Our prime preserves
the order bound and bit cost. Subtract the errors modulo $Q$
and center the entries of $A$. The promised height makes the lifts
unique. Compute LU with cap $r$ by Theorem~\ref{thm:cap}.
This procedure assumes a completion exists.
\end{proof}

\subsection{High-rank blocks in arbitrary positions}\label{sec:scattered}

High-rank blocks may occur anywhere. We check the other blocks
and use Theorem~\ref{th:mask} to recover the product where errors
remain possible.

\begin{theorem}[Scattered exceptional blocks]\label{th:scattered}
Use the partition of Theorem~\ref{th:range} with $m=\lceil\sqrt n\rceil$.
Fix $0<\eta<1/2$ and $c>0$. Call a block exceptional if its rank
exceeds $m^{1/2-\eta}$. If the exceptional blocks together contain
at most $cnW_r$ original positions, deterministic explicit LU costs
$\SO_{\eta,c}(\cost(n,r,b))$ bit operations. The algorithm needs
neither $r$ nor the exceptional blocks in advance.

For a prefix of $s$ steps, replace $r$ by $q=\min(s,r)$ in both
the area condition and the cost. On every input the algorithm is
correct and retains the general bound of Theorem~\ref{thm:full}.
\end{theorem}

\begin{proof}
\step{Locating possible errors.}
Run only the local factorization step of Lemma~\ref{lem:mixed}
on each block, including its rank test, time limit and check of
$UV=B$. Mark failures, including timeouts. Every marked block is
exceptional. The global width $k$ can exceed $m$.

Check each unmarked block separately. Form $G_I=X_I^TX_I$ for
each block row and $H_J=Y_JY_J^T$ for each block column. On
$I\times J$ the squared norm of the proposed product is
$\tr(G_IH_J)$. Dot products form all Gram matrices in $\SO(nk^2b)$.
Entrywise pairing computes the $O(n)$ traces in the same time.
For the mixed terms, split the $k$ coordinates into batches of
size at most $m$ as in Lemma~\ref{lem:mixed}. Reject if any
squared difference in~\eqref{eq:norm} is positive.

Otherwise $Z=XY$ outside the marked blocks. List their unpadded
positions $S$ in $\SO(n^2)$ time. If $|S|\le cnW_k$, recover $XY$
by Theorem~\ref{th:mask} and compare it with $Z$. Otherwise report
inapplicability. We may round $c$ up throughout. The attempt costs
$\SO_{\eta,c}(\cost(n,k,b))$.

\step{Complete LU.}
Apply this verifier as in Theorem~\ref{th:range} with $\xi=1$.
For $r\le T$, the tentative columns span and $r\le k\le2r$.
Hence $W_k\ge W_r$ and the allowed area suffices. For $r>T$,
the unrestricted algorithm already meets the target for large $n$.
Use it whenever the block method does not apply.

\step{Prefixes.}
Run three procedures with equal time shares, returning the first
answer. The first truncates complete LU. The second runs the
unrestricted prefix algorithm. The third uses the doubling search
of Section~\ref{sec:fullproof}. At every probe, zero columns beyond
the tested prefix to preserve the partition and use $W_s$ for both
the area allowance and the decoder.

If $r<s$, the first procedure meets the target. Otherwise zeroing
columns cannot increase a block rank, so every probe has exceptional
area at most $cnW_s$. At a probe of rank $d\le s$, independence
of the candidate columns gives $k\le2d\le2s$ whenever the
verifier is called. Thus
\[
     W_s F(n)\le n+s^2,\qquad k^2\le4s^2 .
\]
Thus~\eqref{eq:maskcost} fits $\SO_c(\cost(n,s,b))$ even below
rank $s$. Once the trial budget covers all ranks through $s$, the
search reaches and processes the first prefix of rank $s$. Earlier
timeouts give only provisional comparisons. Recover the crosses
on the original matrix as in Section~\ref{sec:fullproof}.
The second procedure guarantees the unrestricted bound.
\end{proof}

\step{A dense example at rank $\sqrt n$.}
Take $n=m^2$, $g=\lfloor n/(4w)\rfloor$ and assign the $m$ block
indices cyclically to $g$ classes. Write $t_j$ for the size of
class $j$. For each $j$ let $H_j$ be the $m\times t_j$ indicator
matrix of a partition of $m$ positions into $t_j$ nonempty sets.
In a matrix $C$, put $H_jH_j^T$ in every block whose two indices
belong to class $j$, and zero elsewhere. Add the all-ones matrix
to obtain $A$. The matrix $C$ is positive semidefinite of rank
$\sum_jt_j=m$, and its image contains the all-ones vector.
Hence $A$ has rank $m$ and entries in $\{1,2\}$. Cross-class
blocks have rank one. Within a class the block rank remains
$t_j=(4+o(1))w/m=m^{1-o(1)}$. These blocks contain
$m^2\sum_jt_j^2=(4+o(1))nw$ positions and include every diagonal
block. The area bound applies, yet any cover needs at least $m$
block rows and columns in total.

\step{Structure after a linear transformation.}
For complete LU the block condition may hold after a given
injective map $\mathcal T(Z)=\sum_{i=1}^dP_iZQ_i$ with fixed $d$.
Assume $P_i,Q_i$ are integer matrices with $O(b+\log(2n))$-bit
entries and the required left and right vector products at this
height cost $\SO(nb)$.

Compute $\mathcal T(Z)$ in $\SO_d(n^2b)$ time. Verify it against
the product formed by concatenating the $P_iX$ and stacking the
$YQ_i$. Injectivity makes this equivalent to testing $Z=XY$.
The width is $dk$ and entry lengths are $O_d(b+\log(2n))$.
If $dk>n$, computing $XY$ directly fits the budget.

For example, let $J$ shift coordinates down one place. The map
$\mathcal T(Z)=Z-JZJ^T$ takes differences along diagonals.
It is injective by telescoping since $J^n=0$.

\subsection{When leading blocks capture the rank}\label{sec:leadblocks}

For $H_t=\{1,\ldots,t\}$ define
\[
 \delta(A)=\max_{1\le t\le n}
 \left(\max\{\rk A[H_t,:],\rk A[:,H_t]\}-\rk A[H_t,H_t]\right).
\]
This measures how much rank a leading square can miss in either
direction. For example, $\delta(A)=0$ if all leading minors through
order $r$ are nonzero. The definition uses the original input order.

\begin{extension}[LU from leading blocks]\label{th:inertia}
Put $a(n)=\max\{0,w-K\}$ with $w,K$ from~\eqref{eq:windowscale}.
On the class $\delta(A)\le a(n)$, a deterministic algorithm computes
explicit LU in $\SO(\cost(n,r,b))$ bit operations without knowing $r$.
The first $s$ steps cost $\SO(\cost(n,\min(s,r),b))$.
This includes every $A=G+R$ with $G$ real symmetric positive or
negative semidefinite and $\rk R\le a(n)$, even for nonsymmetric $R$.
Only $A$ is needed. The bound on $\delta(A)$ is a promise.
\end{extension}

\begin{proof}
We handle the bounded orders excluded in~\eqref{eq:windowscale}
directly. Otherwise $2K<w$ and $a(n)=w-K=n^{1-o(1)}$.
We give a verifier for the complete input and all column prefixes.
Let $Z$ retain the first $j$ columns of $A$ with the rest set to
zero, $1\le j\le n$. For $P=XY$ of width $k>K$ compute $P$
directly within the target by~\eqref{eq:thin}. Suppose $k\le K$.

\step{Detecting a nonempty antidiagonal.}
First check that $P$ vanishes beyond column $j$.
For the corresponding suffix $Y_0$ of $Y$ compute
$\op{XY_0}_F^2=\tr((X^TX)(Y_0Y_0^T))$ in $\SO(nk^2b)$ time.
Reject a nonzero value.

Apply the moment computation of Theorem~\ref{th:mask} to
$D=Z-P$ at order $n$ with window $w$, without padding, column
permutation or a mask. Use its prime power $Q>2(2^b+k2^{2b})$,
where $b$ bounds all three input heights. Compute the powers
$g^{(a+i)^2}$ directly modulo $Q$. Reject if any window
discrepancy is nonzero modulo $Q$. The transforms and products
cost $\SO(\cost(n,k,b))$ since $wF(n)\le n$.
Only the ring identities before decoding are needed.

On a pass, every nonempty antidiagonal of the \emph{integer} $D$
has at least $2w+2$ nonzero entries. Indeed, interpolation as in
Theorem~\ref{th:mask} gives zero moments modulo $Q$ for shifts
$-w,\ldots,w$ on each antidiagonal. If it had only
$1\le l\le2w+1$ nonzeros, the first $l$ shifts would give a
square Vandermonde system up to unit column scalings. Its
determinant is a unit modulo $Q$ because the nodes are distinct
modulo $p$. The $l$ entries would vanish modulo $Q$, hence over
$\Z$ by the height bound. Using $Q$ preserves the support even
when some entries vanish modulo $p$.

\step{The first discrepancy forces a rank increase.}
Use zero-based indices. Suppose $D\ne0$, and let $d$ be the
smallest index sum of a nonzero entry. Put
\[
 t=\min\{j,\lceil d/2\rceil\},\qquad H=\{0,\ldots,t-1\}.
\]
Then $D[H,H]=0$ since $2(t-1)<d$. At most one of the $2w+2$
or more nonzeros on this antidiagonal lies on the main diagonal.
At least $w+1$ lie strictly above it or at least $w+1$ lie
strictly below it. Their smaller indices belong to $H$.
Indeed, each is below $d/2$ and no greater than the column
index, which is below $j$. In particular $t\ge1$.

Order the selected rows increasingly and their matched columns
decreasingly. Earlier antidiagonals vanish, so the resulting
submatrix is lower triangular with nonzero diagonal. Depending
on the chosen side, this shows
\[
         \max\{\rk D[H,:],\rk D[:,H]\}\ge w+1 .
\]

\step{Using the common leading square.}
Because $t\le j$, the matrices $P$ and $Z$ agree on the square
$A[H,H]$. The column spaces of $Z[H,:]$ and $P[H,:]$ both
contain its column space. Consequently
\[
 \begin{aligned}
 \rk D[H,:]
 &\le \rk Z[H,:]+\rk P[H,:]-\rk A[H,H]\\
 &\le \delta(A)+k\le w .
 \end{aligned}
\]
The transpose gives $\rk D[:,H]\le w$, a contradiction.
We used $\delta(A)$ only on the original matrix.

\step{LU and prefixes.}
Apply the reduction of Theorem~\ref{th:eq} with $\xi=1$ and common
input height $O(b+\log(2n))$. The verification cost at a probe
of rank $d'$ is $\SO(\cost(n,d',b))$ because $k\le2d'$. The
doubling search of Section~\ref{sec:fullproof} uses only the
probes just analyzed. It recovers the indices for the requested
prefix within the claimed bound. Recover the factors on the
original input.

\step{Semidefinite perturbations.}
For a semidefinite $G$ and any $H=H_t$, the columns of $G[H,H]$
span $G[H,:]$. This follows by writing $\pm G=UU^T$ and using
$\rk(U[H,:]U[H,:]^T)=\rk U[H,:]$. Thus the columns of $A[H,:]$
lie in the sum of the column spaces of $A[H,H]$ and $R[H,:]$.
The corresponding statement for rows follows by transposition.
Hence $\delta(A)\le\rk R$, as required.
\end{proof}

For symmetric inputs the smaller of the positive and negative
eigenvalue counts bounds $\delta(A)$ by the same argument.
In contrast, the block permutation
$\left(\begin{smallmatrix}0&I\\I&0\end{smallmatrix}\right)$ of
even order $n$ has $\delta(A)=n/2$. The verifier does not certify
the class promise.

\step{An equivalent ordering problem.}
For arbitrary square inputs, optimal LU is equivalent to the
following task. Given $Z$ of unknown rank $d$, find row and column
permutations putting it in an order with $\delta\le a(n)$ in
$\SO(\cost(n,d,b))$ deterministic bit operations.
The task asks only for the two permutations.

Indeed, optimal LU supplies the row order and the pivot columns.
Move those columns to the front in pivot order. All leading minors
through order $d$ are nonzero, so the resulting $\delta$ is zero.
Conversely, to verify $Z=XY$ at width $k$, run the ordering
algorithm for its worst-case budget over $d\le k$. Reject on
timeout, since a true product has rank at most $k$. On completion
permute $Z$ and the corresponding outer dimensions of $X,Y$.
The verifier just proved applies with $j=n$ and costs
$\SO(\cost(n,k,b))$. The ordering algorithm must meet its output
guarantee whenever it finishes, even on high-rank inputs.
Theorem~\ref{th:eq} now gives the claimed equivalence.

\subsection{Two sufficient forms of approximation}

\step{Multiplicative rank approximation.}
Suppose a deterministic $\SO(n^2b)$-bit algorithm returns $a$ with
$s/f(n)\le a\le s$ for $s=\rk Z$. If
\[
                      f(n)<(2w+2-K)/K,
\]
accepting exactly when $a\le k$ solves~\eqref{eq:gap}. In particular
any fixed $f(n)=n^{1/2-\xi}$ with $0<\xi<1/2$ suffices for large $n$,
since the right side is $\Theta(\sqrt n/F(n)^{3/2})$.
The existence of such an algorithm remains open here.

\step{A prime-field version.}
It also suffices to distinguish rank at most $k$ from rank greater
than $(2w+2-k)/2$ over $\F_p$ in
$O((n^2+nk^2)\log^{O(1)}(2np))$ bit operations, uniformly in the prime.
Indeed, set $u=b+\lceil\log(2n)\rceil$ and reduce $Z$ modulo the
first $2u+1$ primes. If $\rk_{\Q}Z\le k$, every reduced rank is
at most $k$. If $s=\rk_\Q Z\ge 2w+2-k$, take a nonzero $s$-minor
$\Delta$. For $s_p=\rk_{\F_p}(Z\bmod p)$ we have
$p^{s-s_p}\mid\Delta$. Lift a rank-$s_p$ factorization modulo $p$
to integers and expand the minor in columns. Every nonzero term
uses at least $s-s_p$ columns from the part divisible by $p$.

If every $s_p\le(2w+2-k)/2\le s/2$, then
\[
     |\Delta|\ge\left(\prod_p p\right)^{s/2}
           \ge 2^{(2u+1)s/2}>2^{us},
\]
contrary to Hadamard's inequality. Reject if any test rejects.
The primes are $O(u\log(2u))$. Sieving, remainder trees and all
tests fit $\SO(\cost(n,k,b))$. Unbounded $b$ permits primes beyond
any polynomial in $n$, hence the $\log p$ dependence. We use this
implication in one direction only.

\section{Limits of the verification tests}\label{sec:limits}

The following bounds concern only the specified measurements.
An algorithm with access to the full input may use other information.

\subsection{Can the projections certify a rank cap?}

The projected blocks in Theorem~\ref{thm:cap} recover the profile
under a rank promise. A matrix of rank close to $n$ can give the
same observations.

\begin{proposition}[Indistinguishable ranks]\label{prop:kernel}
Let $A_0=\diag(I_q,0_D)$ with $D=n-q>0$. On this input a deterministic
procedure adaptively evaluates $s$ integer linear forms on the trailing
block, with coefficients of magnitude at most $M_0\ge1$. It may also
read the fixed entries outside the block. Put
\[
    t=1+\left\lfloor
       \frac{s\log(1+2D^2M_0)}{D}\right\rfloor .
\]
If $t\le D$, some ternary matrix of rank at least $n-t+1$ gives
the same transcript as $A_0$.
\end{proposition}
\begin{proof}
Fix the forms chosen on $A_0$. We seek a common zero of high rank.
Identify the binary vector space of dimension $D$ with the field of
$2^D$ elements and take the binary matrices of the linear maps
\[
                x\longmapsto\sum_{i=0}^{t-1} a_i x^{2^i}
                   \quad(a_i\in\mathbb F_{2^D}).
\]
Two distinct coefficient lists give a nonzero difference polynomial
of degree at most $2^{t-1}$. Its kernel has at most $2^{t-1}$ elements,
so the difference has binary rank at least $D-t+1$. In particular
all $2^{Dt}$ matrices are distinct.

Each form takes at most $1+2D^2M_0$ values on these matrices.
By the choice of $t$, two matrices agree on every form. Their
integer difference $E$ is ternary and lies in the common kernel.
Its rational rank is at least $D-t+1$ since a nonsingular binary
minor lifts to an odd determinant. Determinism now gives identical
queries and answers on $\diag(I_q,E)$ and $A_0$ by induction.
\end{proof}

For example, take $q\le\sqrt n$, $M_0=n^{O(1)}$ and
$s=\SO(n^{3/2})$ at bounded input height. The ranks can then be
$q$ and $n-\SO(\sqrt n)$. At cap $\lfloor\sqrt n\rfloor$ this
covers the entries of the matched projected blocks and a
polylogarithmic number of rounds of cross blocks. The argument
leaves open tests that use nonlinear measurements, intermediate
dense arrays from the projection, or the full input.

\subsection{Testing a proposed product}

We count linear measurements of $D=Z-XY$ and then add partial
row and column norms.

\begin{proposition}[Size of a linear test]\label{prop:linear}
The comparisons~\eqref{eq:windowchecks}--\eqref{eq:sides} use $O(nw)$
scalar linear forms in $D$. For large $n$ some nonzero ternary
matrix $D$ passes them all. For $1\le t\le n$, any fixed rational
linear map that detects every nonzero integer matrix of rank at most
$t$ at arbitrary heights needs at least $nt$ scalar outputs.
\end{proposition}
\begin{proof}
There are $4w^2a_0+2wn=O(nw)$ forms. Their integer coefficients
have magnitude at most $p^2$. On the $2^{n^2}$ binary matrices the
number of transcripts is at most
$(1+2n^2p^2)^{O(nw)}=2^{o(n^2)}$, since $w\log n=o(n)$.
Two matrices give the same transcript. Their difference $D$ is
nonzero, ternary and in the common kernel. Thus $X=0$, $Y=0$ and $Z=D$
pass the linear tests. A norm test would reject this example.

The same obstruction applies if one adds the prime-power window
tests of Theorem~\ref{th:inertia} at $j=n$, $k=\lceil\sqrt n\rceil$
and $b=1$. The additional $O(nw)$ residues have $O(\log n)$ bits
each. The combined transcript count is still $2^{o(n^2)}$.
Subtract two colliding binary matrices as above. This gives a
nonzero ternary discrepancy passing both sets of tests, necessarily
of rank at least $2w+2$ by Lemma~\ref{lem:shifts}.

For the second claim, matrices supported on the first $t$ rows
form a space of dimension $nt$. With fewer outputs the kernel
contains a nonzero rational matrix in this space. Clearing
denominators gives an integer matrix of rank at most $t$.
\end{proof}

Even many partial norms cannot replace the mixed term
in~\eqref{eq:norm}.

\begin{proposition}[Matching partial row and column norms]\label{prop:norms}
Fix partitions of the rows and columns into $t$ nonempty groups each,
where $1\le 2t\le k$. For sufficiently large $n$ there exist integer
$X,Y,Z$ of width $k$ and entry length $O(nt\log(2n))$ with
$Z\ne P=XY$ such that all comparisons
\eqref{eq:windowchecks}--\eqref{eq:sides} pass, and
\[
 \sum_{j\in J'} Z_{ij}^2=\sum_{j\in J'} P_{ij}^2,\qquad
 \sum_{i\in I} Z_{ij}^2=\sum_{i\in I} P_{ij}^2
\]
for every row $i$, column $j$, column group $J'$ and row group $I$.
In particular this holds for the full row and column norms at $t=1$.
\end{proposition}
\begin{proof}
Take a nonzero ternary $D$ from Proposition~\ref{prop:linear}.
We seek a low-rank rational $P$ such that $Z=P+D$ preserves all
the specified norms. For $i\in I$, $j\in J'$ put
\[
                 P_{ij}=a_i b_j(u_{i,J'}-v_{I,j}).
\]
The nonzero integer weights $a_i,b_j$ will be shared by all blocks.
The $u$ term contributes one outer product per column group and
the $v$ term one per row group. Thus $P$ has rank at most $2t$.

In each rectangle $I\times J'$, join row $i$ to column $j$
whenever $D_{ij}\ne0$. Let $B$ be the vertex-by-edge incidence
matrix with $+1$ at the row end and $-1$ at the column end.
Assign each edge the diagonal weight $D_{ij}a_i b_j$ in $W$ and
the value $D_{ij}^2$ in $c$. With potentials $u,v$ collected in
$x$, expanding the squared norm differences gives
\[
                  BWB^Tx=-Bc/2.
\]
On each connected component the right side sums to zero. Fix one
potential at zero and delete its equation, which follows from the
others. It suffices to make each reduced matrix nonsingular.
Isolated vertices impose no conditions.

By Cauchy--Binet the reduced determinant is a sum of products of
edge weights, each multiplied by a squared reduced incidence minor.
A cycle makes the minor zero. For a spanning tree, removing leaves
shows that its square is one.

Even for signed $D$, these tree terms cannot all cancel.
Substitute $a_i=z^{ni}$ and $b_j=z^j$ with zero-based indices.
The edge exponents $ni+j$ are distinct, so greedy exchange gives
a unique minimum spanning tree for these exponents. Only its term
contributes the lowest power of $z$.

The product of the reduced determinants over all rectangles is
therefore a nonzero polynomial in the vertex weights. Its degree
is at most $4nt$ because each vertex occurs in $t$ rectangles and
each tree edge contributes degree two. By induction on the number
of variables, the univariate root bound gives a point of
$\{1,\ldots,4nt+1\}^{2n}$ where this polynomial is nonzero.
These shared weights give rational solutions in every rectangle.

The direct sum of the reduced systems has order at most $2nt$.
Doubling both sides gives integer coefficients of magnitude
$n^{O(1)}$. Cramer's rule and Hadamard's inequality give a common
positive denominator $q$ and numerators of $O(nt\log(2n))$ bits.
Multiply $P,Z,D$ by $q$, placing the factor $q$ on the potential
side of each outer product. Pad the integer factors with zeros to
width $k$. The squared norms scale by $q^2$ and the linear forms
by $q$. All equalities persist and the error remains nonzero.
\end{proof}

In Proposition~\ref{prop:norms} the mixed term in~\eqref{eq:norm}
reveals the error.

\subsection{Linear tests for high rank}

Applying a linear test that detects every error of rank above $T$
to a product already encodes a smaller product. Write $R(a,k,c)$
for the bilinear rank over $\Q$ of multiplying an $a\times k$
matrix by a $k\times c$ matrix.

\begin{proposition}[A restriction of the product tensor]\label{prop:tensor}
Let $\mathcal L$ be a rational linear map on $n\times n$ matrices
whose kernel contains only matrices of rank at most $T<n$.
The bilinear rank of $(X,Y)\mapsto\mathcal L(XY)$ is at least
$R(n-T,k,n-T)$.
\end{proposition}
\begin{proof}
In suitable row and column bases, a kernel element of maximum rank
$d\le T$ has the form $B=\diag(I_d,0)$. For any kernel element $G$,
every $(d+1)$-minor of $B+xG$ vanishes for all rational $x$, hence
identically. Adjoin one row and one column to the leading
$d\times d$ block. The coefficient of $x$ in this minor is the
corresponding trailing entry of $G$. Thus all kernel elements
vanish on the trailing square.

In the original bases this means that $M\mapsto UMV$ factors
linearly through $\mathcal L(M)$ for full-rank matrices $U,V$ of
shapes $(n-d)\times n$ and $n\times(n-d)$. Choose a right inverse
$U'$ of $U$ and a left inverse $V'$ of $V$. With $X=U'X'$ and
$Y=Y'V'$, linear postprocessing recovers $X'Y'$. Restricting the
outer indices to the first $n-T$ proves the bound.
\end{proof}

This bilinear rank bound gives no superquadratic bit lower bound.
It leaves open nonlinear rank tests and general algorithms that
can inspect $Z$.

\section{Compact storage and exact queries}\label{sec:encoding}

The modular factors recover the input exactly, even when a residue
does not identify its rational entry. For each query we reconstruct
only the rows and columns needed to evaluate a minor or solve a system.

\subsection{Computing the profile}\label{sec:skinny}

We interleave three profile algorithms and take the first result.
This avoids the $nr^2b$ cost of explicit output at large ranks.

\begin{proposition}\label{prop:prof}
For a square input we can compute the ordered profile $J$ in
$\SO_\ee(C_\ee(n,r)b)$ deterministic bit operations. For $r>0$ this
includes a nonsingular order-$r$ submatrix $W_*$ of $A[:,J]$ and
its signed determinant.
\end{proposition}
\begin{proof}
The first term of~\eqref{eq:budget} follows from Section~\ref{sec:fullproof}.
For the second, scan the input in batches. Append the next
$t=\min(q+1,\text{number left})$ columns to the $q$ accepted ones,
forming $C$ of width $w=q+t$.

Compute the ordered profile of $C^TC$. Over $\Q$, positivity gives
$\ker C^TC=\ker C$, also for coefficient vectors supported on any
prefix. Thus $C^TC$ and $C$ have the same profile. Discarded columns
lie in the span of earlier accepted ones, so the new indices also
give the next profile columns of the input.

The Gram entries have $O(h)$ bits. Lemma~\ref{lem:rect} and
\cite[Theorem 1.2]{ZW} give a batch cost of
$\SO_\ee((nw^{1+a_w/4+\ee}+w^\theta)b)$.
Here $w^\theta\le n w^{1+a_w/4+\ee}$ since
$1+a_w+a_w^2/4-9a_w/4=(1-a_w)(1-a_w/4)\ge0$.
Since $w\le2t$ except possibly in the last batch, the widths sum
to at most $3n$. Also $w\le\min(n,2r+1)$. Scaling $\rho$ by a
constant changes $\rho^{a_\rho/4+\ee}$ by at most a constant factor,
as its logarithm is $(\log\rho)^2/(4\log n)+\ee\log\rho$.
Summing gives the second term.

Proposition~\ref{prop:fastprof} gives the third. Interleaving the
three runs requires no rank estimate.

For $W_*$, partition $A[:,J]$ into blocks of at most $r$ rows.
Select a row basis in each block from the profile of its transpose.
Merge adjacent bases in pairs, retaining a basis of the at most
$2r$ original rows at each merge. The final $r$ rows span $A[:,J]$.
Compute their signed determinant by~\cite[Theorem 1.2]{ZW}.

The total cost is $\SO_\ee(nr^{\theta-1}b)$. It fits all three
terms of~\eqref{eq:budget} by $r^{\theta-1}\le r^2$, the inequality
above for $w=r$, and $1+5a/4\le f(a)$ for $0\le a\le1$.
\end{proof}

\subsection{Compressing projection corrections}\label{sec:compress}

For $a=a_\rho$ with $1/2<a<1$, the third term in~\eqref{eq:budget} improves the exponent
of the Gram matrix bound by
$2+a^2/4-f(a)=(1-a)(-a^2+3a-1)/(4a)>0$.
At $r=n^{3/4}$, for example, the exponent drops from $137/64$ to
$25/12$ before the $\ee$ terms.

We obtain this saving by forming inner products only as needed.
Even a short interval may follow many accepted
columns. Before entering it, we compress their projection using
the Smith generators and digit expansion of Zhou and Wang~\cite{ZW}.

\begin{proposition}[A rank-sensitive profile]\label{prop:fastprof}
For a square matrix of unknown rank we can compute the ordered
profile in $\SO_\ee(n^{f(a_\rho)+\ee}b)$ deterministic bit operations.
\end{proposition}
\begin{proof}
Double the rank cap $R$ from $1$ up to $n$, truncating at $n$.
Restart as soon as a trial accepts $R+1$ columns.
The final cap satisfies $R\le2\rho$. In each trial set $a=\log_n R$
and take $a=0$ if $n=1$.

Fix $B_0=2^{28}$ and round $R$ up to a power $D$ of $B_0$.
Divide the columns into blocks of width $D$ and pad with zeros
until the block count is a power of two. The total width is
$O_{B_0}(n)$. Traverse a binary tree on the blocks and a complete
$B_0$-ary tree within each block, visiting children in order.

\step{When to compute inner products.}
For the padded input, compute the diagonal of $G=A^TA$ directly.
Before entering a child $T$, let $I$ list the columns accepted
in earlier siblings. Compute $G_{TI}=A[:,T]^TA[:,I]$ and keep
the entries needed later.

Each accepted column meets each later column once, at their lowest
common ancestor. Thus at block entry we know its products with all
earlier accepted columns and their mutual products. We never need
all of $G_{TT}$.

\step{What each node stores.}
Within a block, let $G$ denote the local Gram matrix at a node of
width $d$. Let $H$ be its Gram matrix after projecting off the
columns accepted before the node. Store the correction as
\begin{equation}\label{eq:compactstate}
      \lambda(G-H)=K+L_*Z^{-1}P_* .
\end{equation}
All stored data are integral. Here $\lambda>0$, $Z$ is nonsingular
of order at most $d$, and the two rectangular matrices have outer
dimension $d$. At height $h_*$ all magnitudes are at most $2^{h_*}$.
Start with $h_*=2b+\lceil\log(16B_0 n)\rceil$. For a block $X_*$
with previously accepted columns $V_*$, initialize
\[
 \lambda=1,\quad K=0,\quad Z=V_*^TV_*,\quad
 L_*=X_*^TV_*,\quad P_*=V_*^TX_* .
\]
The order of $Z$ is at most $R\le D$. Empty matrices contribute
zero and have determinant one. At a leaf, recover the scalar $H$
from the original diagonal entry. Accept exactly when $H>0$.

\step{Updating the projection.}
For a child $T$ and the corresponding list $I$, write $L_I,P_I$
for the rows of $L_*$ and columns of $P_*$ indexed by $I$.
Use the same convention for $T$. Form
\[
 W=\begin{pmatrix}Z&P_I\\ L_I&\lambda G_{II}-K_{II}\end{pmatrix},
 \quad X=\begin{bmatrix}L_T&\lambda G_{TI}-K_{TI}\end{bmatrix},
 \quad Y=\begin{bmatrix}P_T\\ \lambda G_{IT}-K_{IT}\end{bmatrix}.
\]
The Schur complement $\lambda H_{II}$ of $Z$ is positive definite
for nonempty $I$, since the new columns are independent modulo the
old span. Thus $W$ is invertible. Let $H'$ be the Gram matrix on
$T$ after also projecting off $I$. Block inversion gives
\begin{equation}\label{eq:compactblock}
 \begin{aligned}
 Q&=K_{TT}+XW^{-1}Y\\
  &=\lambda(G_{TT}-H_{TT})+
             \lambda H_{TI}H_{II}^{-1}H_{IT}
   =\lambda(G_{TT}-H').
 \end{aligned}
\end{equation}
For empty $I$ the extra term vanishes. Neither $Z$ nor $W$ needs
to be symmetric. As $G_{TT}-H'$ is the Gram matrix of projections
onto the accepted span, $\mx Q\le\lambda n2^{2b}\le2^{2h_*}$.

\step{Reducing the order to the child width.}
We must reduce the inverse from order at most $2d$ to at most
$d/B_0$. The entries of $W,X,Y$ have magnitude at most $2^{2h_*+1}$,
so Hadamard's inequality gives $\log|\det W|\le7dh_*$.
Use~\cite[Corollary 4.4]{ZW} to compute
\[
               W^{-1}\equiv F\diag(s_i^{-1})E\pmod 1,
          \qquad s_i\mid s_{i+1},\quad \prod_i s_i=|\det W|,
\]
where $F$ is reduced by columns and $E$ by rows.
Set $t=16B_0h_*$ and take $\sigma$ to be the largest $s_i\le2^t$,
or $1$ if none exists. By divisibility, multiplying by $\sigma$
removes all terms with $s_i\le2^t$ modulo one. In each remaining
outer product reduce both vectors modulo $d_i=s_i/\sigma$.

Expand these terms in base $2^t$ by~\cite[Lemma 4.1]{ZW}.
Concatenate the outer factors and take the block diagonal sum of
the middle matrices to obtain
\[
 \sigma W^{-1}\equiv L_0Z_0^{-1}P_0\pmod 1,\qquad
 \det Z_0=\prod_{s_i>2^t}d_i,\qquad \mx{Z_0^{-1}}\le2 .
\]
For the base-$2^t$ digit counts $\ell_i$ the order satisfies
\[
     \sum_{s_i>2^t}\ell_i
     \le\sum_{s_i>2^t}(1+\log d_i/t)
     \le 2\log|\det W|/t < d/B_0 .
\]
Indeed, $1+\log d_i/t\le2\log s_i/t$ since $s_i>2^t$.
The three integral factors have magnitudes at most $(d+1)2^t$. Set
\[
 \lambda'=\sigma\lambda,\quad L'=XL_0,\quad P'=P_0Y,\quad
 Z'=Z_0,\qquad K'=\sigma Q-L'Z_0^{-1}P'.
\]
The congruence makes $K'$ integral. Equation~\eqref{eq:compactblock}
then gives the child's invariant. The entries of $L',P'$ have
magnitude at most $2^{t+4h_*+1}$, so
\[
 \mx{K'}\le 2^{t+2h_*}+2(d+1)^2\mx{L'}\mx{P'}
             <2^{2t+10h_*+4}.
\]
Thus $h_*'=4t=64B_0h_*$ suffices.

\step{Recovering the integer correction.}
Choose a prime avoiding $\det W$ by~\cite[Section 2.3]{ZW}.
It also avoids $\det Z_0$. Compute $K'$ modulo the least power
exceeding twice the bound above, then center its entries.

Use the recursive pivoted factorization and triangular inversion
of Section~\ref{sec:prime} to invert $W,Z_0$ over the prime field
in $\SO_\ee(d^\theta)$ field operations. Lift the inverse of $W$
by $Y_0\mapsto Y_0(2I-WY_0)$ and similarly for $Z_0$, skipping
empty matrices. Each iteration doubles the precision. The modulus
has $O(t)$ bits since $h_*$ absorbs the prime size. This avoids
computing the integer part of $W^{-1}$ separately.

For fixed $B_0$ the generators, digit conversions, inversions and
products cost $\SO_\ee(d^\theta h_*)$ per node. The digit conversions
sum to $\SO(d^2 h_*)$ over all orders. Once $|\det W|$ is known,
the prime search takes $\SO(d h_*)$. Use the exponent slack from
Section~\ref{sec:prior}.

The $B_0$ children have width $d/B_0$ and height bound $64B_0h_*$.
Their combined $d^\theta h_*$ cost is at most
$64B_0^{2-\theta}\le1/2$ times the parent's. Thus all local work
costs $\SO_\ee(nR^{\theta-1}b)$, within the claimed bound since
$f(a)\ge1+5a/4$ on $[0,1]$.

\step{Cost of the inner products.}
At a depth with child width $d$, there are $O_{B_0}(n/d)$ children.
Each accepted index contributes only to later siblings, giving
$\sum |I|\le B_0 R$ at this depth.

For $d\le n$, split the inner dimension $n$ into blocks of length
$d$ and each $I$ into chunks of at most $q=\lceil dR/n\rceil$
indices. The preceding bounds give $O_{B_0}(n/d)$ chunks in total.
Since $R=n^a$ we have $dR/n\le d^a$. Each product now has shape at
most $(d,d,\lceil d^a\rceil)$. By~\cite[Corollary 4.17]{ABZ} and
the bit conversion in Lemma~\ref{lem:rect}, its cost is
$\SO_\ee(d^{f(a)+\ee}b)$.

For uniformity, compare integer powers to round $a$ up on a fixed
rational grid in $[0,1]$ of mesh below $\ee/2$. Since $f$ is
$1$-Lipschitz, at least half the exponent slack remains for the
bilinear identity. The cost per depth is
\[
       \SO_\ee\big((n/d)^2 d^{f(a)+\ee}b\big)
                 \subseteq\SO_\ee(n^{f(a)+\ee}b).
\]
For $d>n$ the constant number of children gives the same bound
after padding the long sides to $O_{B_0}(n)$. This includes storage
accesses and additions. The numbers of depths and trials are
logarithmic. Replacing $a$ by $a_\rho$ costs at most a constant
factor since $R\le2\rho$ and $f$ is $1$-Lipschitz.
\end{proof}

\begin{corollary}[Rectangular profiles]\label{cor:rectfast}
Let $u=\min(m,n)$ and $a=\log_u\rho$, interpreted as zero when $u=1$.
The ordered column profile can be found without a rank promise in
$\SO_\ee(mn\,u^{f(a)-2+\ee}b)$ bit operations.
\end{corollary}
\begin{proof}
For $m\le n$, scan blocks of $u$ columns. Prepend the at most $u$
accepted original columns to each block and pad to order $2u$.
The rank is at most $r$ and $\log_{2u}\rho\le a$. For $m>n$, run
this procedure on the transpose to select a row basis, then compute
its column profile. A row basis preserves every column dependency.
Both cases use $O(mn/u^2)$ square problems.
\end{proof}

\subsection{Choosing a prime and a row order}\label{sec:prime}

Preserving rank alone can change the first pivot. The matrix with
rows $(3,1),(6,2)$ has rank one over both $\Q$ and $\mathbb F_3$,
but its first pivot moves from column one to column two modulo $3$.
Keeping the profile columns independent preserves every prefix
rank, since reduction cannot increase rank.

Compute $J$ by Proposition~\ref{prop:prof}. For $r>0$ use its
$|\det W_*|$ in the sieve and remainder tree of~\cite[Section 2.3]{ZW}.
This gives an odd prime $p$ of $O(\log(2nh))$ bits that preserves
independence.

Eliminate $A[:,J]$ over $\mathbb F_p$ with row pivoting to obtain
$P$. All $\Delta_i$ in this order are units modulo $p$. Let $q=p^e$
be the least positive power greater than $2^{b+1}$, so $\log q=O(h)$.
Find $e$ by doubling and binary search, using repeated squaring in
$\SO(b)$ bit operations. Over $\Z/q\Z$ factor $W_r=L_0U_0$ with
$L_0$ unit lower triangular. Store
\begin{equation}\label{eq:code}
       \bar L=B[:,J]U_0^{-1},\qquad
       \bar U=L_0^{-1}B[I_r,:],\qquad P,\quad J,\quad q .
\end{equation}
At rank zero omit the prime computation and return empty arrays and
the identity permutation.

\begin{lemma}[Encoding]\label{lem:code}
The representation~\eqref{eq:code} takes $\SO(nrb+n)$ bits. It can
be constructed deterministically in $\SO_\ee(C_\ee(n,r)b)$ bit operations
and determines both factorizations in~\eqref{eq:target} uniquely.
\end{lemma}
\begin{proof}
Over $\Q$, $B=B[:,J]W_r^{-1}B[I_r,:]$ by the rank identity.
All pivot minors are units, so normalized LU of $W_r$ reduces to
the unique normalized LU over $\Z/q\Z$. By~\eqref{eq:out}
and~\eqref{eq:border} the rational denominators divide the
corresponding leading minors. Thus $\bar L,\bar U$ are the
reductions of the rational factors.

Conversely, centering $\bar L\bar U\bmod q$ recovers $B$ because
$\mx B<q/2$. This determines every signed minor. Each array has
$nr$ entries, and $P,J$ take $O(n\log(2n))$ bits.

To bound the cost, consider $t$ columns on $m\ge t$ rows. Process
the first half recursively, solve for the other upper block, update
the remaining rows and recurse on the second half. Apply later row
exchanges to the earlier lower blocks as well. Full column rank
modulo $p$ guarantees a pivot at every step.

The two-block inverse formula gives triangular inversion in
$\SO_\ee(t^\theta b)$ bit operations. The work outside the recursive
calls uses $O(\lceil m/t\rceil)$ products of order $O(t)$ and costs
$\SO_\ee(mt^{\theta-1}b)$. At depth $\ell$ these costs sum to
$\SO_\ee(nr^{\theta-1}2^{-\ell(\theta-2)}b)$, allowing a constant
for rounding widths. The sum converges since $\theta>2$.

Repeat the recursion modulo $q$ in the fixed order. Every scalar
inverse exists. Multiplying over the integers~\cite{Pass} and
reducing needs no further units. Blocking the products
in~\eqref{eq:code} costs $\SO_\ee(nr^{\theta-1}b)$. By
Proposition~\ref{prop:prof}, $nr^{\theta-1}$ fits all three terms
of~\eqref{eq:budget}, leaving room for the profile and prime search.
\end{proof}

\subsection{Recovering one entry or one step}\label{sec:query}

Fix $i=k+1$. Since $\bar L$ is lower trapezoidal and $\bar U[:,J]$
is upper triangular, rows $I_i$ and columns $J_i$ of
the product~\eqref{eq:code} use only the first $i$ inner indices.

\step{One entry.}
Divide $\UU_{iv}=\det B[I_i,J_k+v]$ by $\Delta_k$ for an upper entry
or $\LL_{ui}=\det B[I_k+u,J_i]$ by $\Delta_i$ for a lower entry.
A repeated index gives zero. Each query needs $O(1)$ centered
products and signed determinants of order at most $i$.
By~\cite[Theorem 1.2]{ZW} the cost including fraction reduction is
$\SO_\ee(i^\theta b)$, also for a diagonal entry of $D$.

\step{One pivot step.}
Recover the panels $B[:,J_i]$ and $B[I_i,:]$ in
$\SO_\ee(ni^{1+a_i/4+\ee}b)$ bit operations by Lemma~\ref{lem:rect},
or read them directly if stored. For $k>0$ solve
\begin{equation}\label{eq:solves}
              W_k x=B[I_k,j_i],\qquad
              W_k^T y=B[i,J_k]^T
\end{equation}
over $\Q$. Compute $\Delta_k$ and set $x'=\Delta_k x$ and
$y'=\Delta_k y$. The two solves and the signed determinant cost
$\SO_\ee(i^\theta b)$ by~\cite[Theorem 1.2]{ZW}. By Cramer's rule
$x',y'$ are integral with $O(ih)$-bit entries. The step is
\begin{equation}\label{eq:queries}
 \begin{aligned}
  \LL[:,i]&=\Delta_k B[:,j_i]-B[:,J_k]x',\\
  \UU[i,:]&=\Delta_k B[i,:]-(y')^T B[I_k,:].
 \end{aligned}
\end{equation}
For $k=0$ the matrix-vector products vanish. Read the new
determinant from $\LL_{ii}$ and use~\eqref{eq:out} for the rational
entries.

Split $x'$ into $O(i)$ signed base-$2^h$ digit columns. Multiplying
$B[:,J_k]$ by this matrix of $O(h)$-bit entries costs
$\SO_\ee(ni^{1+a_i/4+\ee}b)$ by Lemma~\ref{lem:rect}. A balanced
tree of shifts and additions recombines each row in $\SO(ib)$ time.
Treat $y'$ similarly on the transpose.

The product bound covers the $\SO(nib)$ final scalar work and the
solves, since $i^\theta\le ni^{1+a_i/4+\ee}$ as in
Proposition~\ref{prop:prof}. For $i$ of order $\sqrt n$ the step
exponent before slack is $25/16$. Square blocking gives $13/8$.

\step{Exact storage bound.}
For exact queries alone, store $B[:,J]$ and $B[I_r,:]$ in signed
$(b+1)$-bit slots. These panels suffice for all minors and solves.
Keep unused rows in increasing original order. Store $J$, the $r$
pivot row indices in order and a sorted copy of them. To locate
the $t$th unused row, binary search for the least $z$ with at least
$t$ unused indices in $[1,z]$. Subtracting the pivot count from $z$
gives this count in polylogarithmic time.

For $r>0$ these lists use $O(r\log(2n))$ bits, covered by $O(nrb)$.
At rank zero one flag suffices when the dimensions and $b$ are known.
Use~\eqref{eq:code} when modular residues are also needed.

For a matching lower bound, take $n\ge2$. Set the first $r$ rows
to $[T\ Z]$ with $T$ unit upper triangular of order $r$ and the
other rows to zero. Each strictly upper entry of $T$ and each
entry of $Z$ ranges independently from $0$ to $2^b-1$. This gives
$2^{b(rn-r(r+1)/2)}$ inputs of the same rank and profile, with
$rn-r(r+1)/2\ge rn/4$. The permutation and exact factors determine
the input. Counting distinct binary encodings gives a worst-case
lower bound of $\Omega(nrb)$ bits. For $n=r=1$ use the signed
nonzero inputs.

\subsection{Recovering a prefix}\label{sec:both}

\begin{proof}[Proof of Theorem~\ref{thm:prefix}]
Lemma~\ref{lem:code} and Section~\ref{sec:query} give the encoding
and queries. Fix the order as in Section~\ref{sec:prime}.
For any requested length $s$, read $B[:,J_s],B[I_s,:]$ or recover
them from~\eqref{eq:code}. By triangular support
(Section~\ref{sec:query}), classical multiplication costs
$\SO(ns^2b)$. Apply Proposition~\ref{prop:known} in the stored
order. The total cost per request is $\SO(ns^2b)$ regardless of
rank or previous requests.
\end{proof}

\step{Prescribing the first pivots.}
To prescribe the first $s$ pivots at construction, compute $J$
and apply Proposition~\ref{prop:known} with the specified rule to
the first $s$ profile columns. This costs $\SO(ns^2b)$ and leaves
the other rows in a temporary order.

To extend the order, take $W_*$ and its signed determinant from
Proposition~\ref{prop:prof}.
Choose an odd prime avoiding
\begin{equation}\label{eq:avoid}
                   |\det W_*|\prod_{i=1}^s|\Delta_i|.
\end{equation}
Form the $O((r+s^2)h)$-bit integer in~\eqref{eq:avoid} by a product tree. A sieve
and remainder tree find a prime of $O(\log(2nh))$ bits in
$\SO((r+s^2)b)$ bit operations~\cite[Section 2.3]{ZW}. Avoiding
$|\det W_*|$ preserves the profile rank, and avoiding the other
factors preserves the prescribed pivots.

Eliminate $W_s$ modulo this prime with the first $s$ rows fixed.
By the Schur rank identity the remaining $r-s$ profile columns
retain full column rank in the trailing block. Complete the row
permutation there by field elimination. Sort the unused rows in
increasing original order.

Apply the resulting permutation of the remaining rows to the lower
columns already computed. The upper rows and first $s$ determinants
stay unchanged. Store the short integer panels in this order, or
use~\eqref{eq:code} to retain modular information. Storing and
reordering the explicit prefix costs $\SO(ns^2b)$. The rest fits
\eqref{eq:prefix}.

\subsection{Direct modular recovery}\label{sec:direct}

For comparison with Tables~\ref{tab:costs} and~\ref{tab:ranks}, choose the order and
prime as in Section~\ref{sec:prime}. Lift to the least power of
$p$ exceeding $2(\sqrt n\,2^b)^s$, which has $O(sh)$ bits. Factor
$W_s$ modulo this power and solve on both panels. The running
products of the pivots give $\Delta_i$ modulo the same power.

Before centering, scale column $i$ of the modular lower factor by
$\Delta_i$ and row $i$ of the modular upper factor by $\Delta_{i-1}$.
By~\eqref{eq:border} and Hadamard's inequality, centering recovers
the signed bordered minors without lifting fractions.

Once the order is known, the panels cost
$\SO_\ee(ns^{\theta-1}\cdot sb)=\SO_\ee(ns^\theta b)$ bit operations.
For $s=n$ this gives $\SO_\ee(n^{13/4+\ee}b)$. For $s\le n^{5/9}$
the cost fits $\SO_\ee(n^\theta b)$ since $1+(5/9)\theta\le\theta$.
For the full-rank comparison, using the uniform multiplication
bound of~\cite[Proposition B.1]{YZ} in the same recursion gives
$\SO(n^{13/4+o(1)}b)$ after the order is fixed.
The interval algorithm reaches the exponent $5/8$ by lifting only
bounded projected products.

\subsection{Faster preprocessing for intermediate ranks}\label{sec:compactwidth}

The compact representation can also use the width estimate
of Section~\ref{sec:width}. This saves a factor depending on the
rank before we begin to lift any entries.

\begin{refinement}[Compact preprocessing at the actual width]\label{prop:compactwidth}
At unknown rank $r\ge1$, the ordered profile, the prime and row
order of Section~\ref{sec:prime}, and both pivot panels can be
computed deterministically in
\begin{equation}\label{eq:compactwidth}
 \SO_\ee\!\left(\left[\min\{n^2G(n,r),n^\theta\}
                             +nr^{\theta-1}\right]b\right)
\end{equation}
bit operations. In Theorem~\ref{thm:prefix} and
Propositions~\ref{prop:adaptive} and~\ref{prop:rational} we may
therefore replace $C_\ee(n,r)$ by
\[
 C_\ee^*(n,r)=
      \min\{C_\ee(n,r),\ n^2G(n,r)+nr^{\theta-1}\}.
\]
\end{refinement}
\begin{proof}
Interleave the profile algorithms below with the algorithms of
Proposition~\ref{prop:prof}. The first completed run gives $J$ and
$r$. In particular we always have the $n^\theta$ alternative.
The row-basis merges, signed determinant and choice of prime and
permutation take $\SO_\ee(nr^{\theta-1}b)$ by
Proposition~\ref{prop:prof} and Lemma~\ref{lem:code}. Reading the
two panels and forming~\eqref{eq:code} fit this cost. We choose the
row order once, after the profile computation.

For $r<\sqrt n$, Proposition~\ref{prop:width} gives the profile
within $\SO(n^2G(n,r)b)$ since $nr^2\le n^2$. For $r\ge\sqrt n$
and $n\ge2$, put $a=\log_n r$. Then $n^2G(n,r)=n^{f(a)}E(n)$.
Use the traversal and compressed corrections of
Proposition~\ref{prop:fastprof}, changing only the cost of the
batched inner products. In a trial with cap $R\le2r$, all local
corrections still cost $\SO_\ee(nR^{\theta-1}b)$.

At a depth with child width $d\le n$, each scheduled product has
two dimensions at most $d$ and a third at most $\lceil dR/n\rceil$.
Since $r=n^a$ and $d\le n$,
\[
             dR/n\le2d n^{a-1}\le2d^a .
\]
Split the third dimension in half, rounding up as needed. The
rounding argument in Section~\ref{sec:width} uses only the actual
width of each piece. The uniform multiplication estimate for
$(d,d,\lceil d^a\rceil)$ and Lemma~\ref{lem:crt} now give
$\SO(d^{f(a)}E(d)b)$ per product. For $d=1$ use scalar arithmetic.

There are $O_{B_0}((n/d)^2)$ products at this depth. Since
$f(a)\ge2$ and $E$ is nondecreasing, their total cost is
$\SO(n^{f(a)}E(n)b)$. For $d>n$ there are only $O_{B_0}(1)$
children of width $O_{B_0}(n)$ and the third dimension is at most
$2r$. Splitting the long sides at $n$ and the third in half gives
the same bound. The numbers of depths and trials are logarithmic.
The case $n=1$ is immediate.
\end{proof}

For instance, let $r=\lfloor n^{3/4}\rfloor$ and $\hff=\SO(b)$.
Since $f(3/4)=25/12$ and $1+(3/4)(\theta-1)\le25/12$ for
$0<\ee\le7/36$, Proposition~\ref{prop:adaptive} now gives
$\SO(n^{25/12}E(n)b)$ for both explicit forms. The bound that
uses only the rank is $\SO(n^{5/2}b)$.

\subsection{Adaptive recovery of both forms}\label{sec:adaptive}

Direct modular recovery uses a worst-case bound for every minor.
Steffy~\cite{Steffy} studies early termination for linear systems
by reconstructing and checking a solution at intermediate precisions.
For explicit LU, we test only the pivot rows and columns. Batching
these checks gives the same cost per trial as modular factorization
and the two panel solves. Both Propositions~\ref{prop:adaptive}
and~\ref{prop:rational} use this test.

\step{An exact test on two panels.}
Suppose $B=PA$ has known rank $r\ge1$ and $W_r=B[I_r,J]$ is
invertible. Given integer matrices $X,Y$ of sizes $n\times r$
and $r\times n$ and a nonsingular diagonal integer matrix $D'$ of
order $r$, let $Z=X(D')^{-1}Y$. For row and column sets
$\mathcal S,\mathcal T$, test whether
\begin{equation}\label{eq:paneltest}
 \rk_{\Q}
 \begin{pmatrix}
   D' & Y[:,\mathcal T]\\
   X[\mathcal S,:] & B[\mathcal S,\mathcal T]
 \end{pmatrix}=r .
\end{equation}
The Schur complement of $D'$ vanishes precisely when $Z$ and $B$
agree on this rectangle. First use $\mathcal T=J$ and partition
the rows into sets $\mathcal S$ of size at most $r$. Then use
$\mathcal S=I_r$ and batch the columns in the same way.

If all tests pass, $Z$ agrees with $B$ on both panels.
In particular $Z[I_r,J]=W_r$, so $\rk Z=r$ since $\rk Z\le r$.
Applying the exact CUR identity~\cite[Theorem 4.1]{HH} to both
matrices gives
\begin{equation}\label{eq:panelidentity}
 Z=Z[:,J]W_r^{-1}Z[I_r,:]
   =B[:,J]W_r^{-1}B[I_r,:]=B .
\end{equation}
The converse is immediate. The last equality requires the known
rank of $B$. For instance, $I_2$ and $\diag(1,0)$ agree on their
first row and column but have different ranks. Hence this test
cannot certify a tentative profile in Section~\ref{sec:candidate}.

There are $2\lceil n/r\rceil$ tests. Pad each matrix with zero
rows or columns to order $2r$. For entries of $O(t)$ bits the
total cost by~\cite[Theorem 1.2]{ZW} and~\cite[Section 4.3]{Pass}
is
\begin{equation}\label{eq:panelcost}
       \SO_\ee\big((n/r)\,r^\theta t\big)
          =\SO_\ee(nr^{\theta-1}t).
\end{equation}
This includes copying $D'$ into each batch.

\begin{proof}[Proof of Proposition~\ref{prop:adaptive}]
Compute $r,J,p,P$ as in Section~\ref{sec:prime} in
$\SO_\ee(C_\ee(n,r)b)$ time. Fix this order for the whole
computation. All $\Delta_i$ are units modulo $p$.

\step{One trial.}
Start at $t=b$ and double $t$ on failure. Take the least power $Q$
of $p$ exceeding $2^{t+1}$. Factor $W_r$ modulo $Q$ in the fixed
order and solve on both panels as in~\eqref{eq:code}. Multiply
the successive pivots to obtain $\Delta_i\bmod Q$. Scale column
$i$ of the lower factor by $\Delta_i$ and row $i$ of the upper
factor by $\Delta_{i-1}$ modulo $Q$. Center the results and the
minors in $(-Q/2,Q/2)$. Denote the candidates by $X,Y,d_i$ and
put $d_0=1$.

Check that every $d_i$ is nonzero, that $X$ is lower trapezoidal,
that $Y[i,j]=0$ for $j<j_i$, and that $X_{ii}=Y_{i,j_i}=d_i$.
Apply~\eqref{eq:paneltest} with $D'=\diag(d_{i-1}d_i)_{i=1}^r$.
Reject the trial if any check fails.

\step{Why acceptance is conclusive.}
By~\eqref{eq:panelidentity}, dividing column $i$ of $X$ by $d_i$
and row $i$ of $Y$ by $d_{i-1}$ gives a normalized rational
factorization of $B$. Its restriction to $W_r$ is the unique LU
with unit lower diagonal. Triangular solves then determine the
two full factors uniquely. The first $i$ upper pivots have product
$\prod_{k=1}^i(d_k/d_{k-1})=d_i$, which must equal $\Delta_i$.
Thus $X=\LL$ and $Y=\UU$ by~\eqref{eq:out}. Once $t\ge\hff$,
centering gives the true integers, so the test must pass.

\step{Cost.}
Here $\log Q=O(t+\log p)=\SO(t)$. The modular computation costs
$\SO_\ee(nr^{\theta-1}t)$ by Lemma~\ref{lem:code} with the new
precision. The centered test entries, including the products in
$D'$, have $O(t+\log p)$ bits. Hence~\eqref{eq:panelcost} gives
the same bound. Scaling, reducing fractions and writing the
entries take $\SO(nrt)$ bit operations. The trial heights sum to
$O(\hff)$. Interleave the trials with the $\SO(nr^2b)$ algorithm
of Proposition~\ref{prop:known} on the same profile and row order.
Buffer the provisional factors and return only the first completed
result. This gives~\eqref{eq:adaptive}.
\end{proof}

\subsection{Recovering rational factors before the integer factors}\label{sec:rational}

\begin{proof}[Proof of Proposition~\ref{prop:rational}]
Use the same preprocessing and doubling schedule. This time take
the least power $Q$ of $p$ exceeding $2^{2t+1}$ and compute
the normalized factors modulo $Q$.

\step{Reconstruct the fractions.}
Apply fast rational reconstruction~\cite{WP} to each entry with
bounds $|a|<2^t$ and $1\le d<2^t$ for a fraction $a/d$. Check
lowest terms, the residue and $\gcd(d,Q)=1$. The absolute cross
difference of any two candidate fractions for one residue is
less than $2^{2t+1}<Q$, so they must agree. At low precision the
true fraction may lie outside these bounds, so uniqueness alone
does not certify the factors. Reject failure, a wrong zero pattern,
a diagonal entry of the lower factor different from one or a zero
upper pivot. Denote the candidates by $\widehat L,\widehat U$.

\step{Choose denominators.}
For each factor try both rows and columns. Compute the least common
denominator of each row or each column, discarding an orientation
as soon as a running least common multiple reaches or exceeds
$2^t$. This keeps intermediate products below $2^{2t}$. Reject
if either factor loses both orientations. Otherwise choose one
remaining orientation for each factor and form integer matrices
\[
          X=R\widehat L S,\qquad Y=T\widehat U V .
\]
The diagonal matrices $R,V$ have order $n$, and $S,T$ have order
$r$. Use the selected denominators on one side of each factor and
the identity on the other. All diagonal entries are positive and
less than $2^t$.

\step{Certify the product.}
We have
\[
       X(ST)^{-1}Y=R\widehat L\widehat U V .
\]
Use~\eqref{eq:paneltest} with $D'=ST$ and with $RBV$ in place of
$B$. Scaling preserves rank and the nonsingularity of the corner.
Form only the entries of $RBV$ on the two tested panels. These
entries and those of $X,Y,ST$ have $O(t)$ bits. Acceptance proves
$\widehat L\widehat U=B$, hence both normalized factors are exact.
For $t\ge H$ every true denominator is a unit modulo $Q$ by
Section~\ref{sec:prime}, all fractions reconstruct correctly, and
each factor has an admissible orientation. Thus the trial succeeds.

The reconstructions, capped least common multiples and scalings
cost $\SO(nrt)$ per trial. Modular computation and certification
cost $\SO_\ee(nr^{\theta-1}t)$ as before. Summing through the first
successful trial proves~\eqref{eq:rational}.

\step{Expand the integer output.}
Starting with $\Delta_0=1$, compute
$\Delta_i=\Delta_{i-1}U_{i,j_i}$ by multiplication and exact
division. Form the entries of $\LL,\UU$ by~\eqref{eq:out}. For
a zero rational entry write zero before accessing the relevant
minor. For a nonzero entry $a/d$ with integer output
$z=\Delta a/d$, we have $|\Delta|\le |z|d$, so the operation
costs $\SO(H+\bits(z))$. Forming $\Delta_i$ costs
$\SO(H+\bits(\Delta_{i-1})+\bits(\Delta_i))$. Each $\Delta_i$
occurs at a pivot of both integer factors, so their output lengths
cover the running minors and the products $\Delta_{i-1}\Delta_i$.
The expansion costs $\SO(nrH+\sff)$ in total. The first term is
already covered by~\eqref{eq:rational}.
\end{proof}

\step{Why the exact test is needed.}
Let $e$ be the column of nine ones and take the natural order in
\[
 B=\begin{pmatrix} I_9&e\\ e^T&-1\end{pmatrix}
  =\begin{pmatrix} I_9&0\\ e^T&1\end{pmatrix}
   \begin{pmatrix} I_9&e\\ 0&-10\end{pmatrix}.
\]
For $p=3$ and $t=b=1$ the first modulus is $Q=9$. Every entry
reconstructs, but the last pivot $-10$ becomes $-1$. The candidate
product has bottom-right entry $e^Te-1=8$ in place of $-1$.
The two values agree modulo $9$, and~\eqref{eq:paneltest} rejects
the candidate over $\Q$.

\step{Two outputs of different lengths.}
Use the natural pivot order and $b=2$ in both examples.
For $A=2I_n$ we have $H=O(1)$ and $\hff=\Theta(n)$, but only
$O(n)$ nonzero integer entries. Including the zeros gives
$\sff=O(n^2)$, so Proposition~\ref{prop:rational} computes both
forms in $\SO_\ee(n^\theta)$ time.

Now let $T_0$ have ones on and below the diagonal and zeros above.
Put $D_0=\diag((-1)^{i-1})_{i=1}^n$ and $A=2T_0D_0T_0^T$.
Then $A_{ij}=2\sum_{k=1}^{\min(i,j)}(-1)^{k-1}\in\{0,2\}$,
$L=T_0$ and $U=2D_0T_0^T$. Again $H=O(1)$ and $|\Delta_i|=2^i$.
Column $i$ of $\LL$ and row $i$ of $\UU$ now each have $n-i+1$
nonzero entries of magnitude $2^i$. Each integer factor occupies
$\Theta(\sum_{i=1}^n i(n-i+1))=\Theta(n^3)$ bits.

\section{Lower bounds for explicit output}\label{sec:lower}

One input must work for every pivot order in Theorem~\ref{thm:lower}.
For large $b$ we construct it explicitly. For general $b$ we use
divisibility for integer factors and singularity estimates for
reduced fractions. Ratios within a row eliminate diagonal scaling.

\subsection{Pivot orders and repeated rows}\label{sec:copies}

Any valid pivot prefix extends to $r$ pivots by the Schur rank
identity. Move the chosen rows and columns to the front in pivot
order. The nonsingular pivot block $W$ of order $r$ factors as
$W=L_0U_0$. The change of basis between two such factorizations is
both lower and upper triangular, hence invertible diagonal.

The full upper factor equals $L_0^{-1}$ times the selected rows
of the permuted input. Thus scaling acts on entire upper rows even
when $r<n$. It also absorbs any invertible diagonal in an LDU
factorization.

Expand a nonsingular order-$r$ matrix $A^*$ to order $n$ by repeating
each row and column $\lfloor n/r\rfloor$ or $\lceil n/r\rceil$
times. The rank stays $r$. Call the copies of one row or column a
class. Each pivot uses two new classes since duplicate rows or
columns make a pivot block singular. By~\eqref{eq:border}, entries
in unused classes agree with those in $A^*$ for the same pivots.
Each unused column of $A^*$ contributes at least $\lfloor n/r\rfloor$
entries to the expanded row.

\subsection{An explicit family for reduced fractions}\label{sec:cauchy}

A rank-one update of a scaled Cauchy matrix gives a formula for
the minors that controls cancellation in each ratio. Set $d=r$ and
\begin{equation}\label{eq:hardinput}
 \begin{aligned}
 H&=\lcm(1,\ldots,2d),& b_0(d)&=\lceil\log(2H^3)\rceil,\\
 T&=H^2\,2^{b-b_0(d)},&
 A^*_{ij}&=H\left(1+\frac{T+i}{i+j}\right)
       \quad(1\le i,j\le d).
 \end{aligned}
\end{equation}
For integer $b\ge b_0(d)$ the entries are positive integers below
$2HT\le2^b$. Since $A^*_{11}>HT/2$, the input height is $b+O(1)$.

To see that $\log H=\Theta(d)$, note that each prime power
contributes at most one to the factorial valuation difference for
$\binom{2d}{d}$. Thus $\binom{2d}{d}\mid H$ and $\log H\ge2d-\log(2d+1)$.
Conversely, set $H_a=\lcm(1,\ldots,a)$. Each new prime power in
$(a,2a]$ contributes one to the valuation of $\binom{2a}{a}$, so
$H_{2a}\mid H_a\binom{2a}{a}$. Iterating to the next power of two
gives the upper bound. Hence $b_0(d)=\Theta(d)$.
Since $b_0(d)<2+3\log H$ and $b\ge b_0(d)$,
\[
  \log T=b-b_0(d)+2\log H
       > b-\tfrac13 b_0(d)-\tfrac43\ge\tfrac23b-\tfrac43 .
\]

\begin{lemma}[Minors of the constructed matrix]\label{lem:cauchy}
For ordered lists $I,J$ of $k$ distinct row and column indices, put
$C_{ij}=1/(i+j)$, $X=\prod_{i\in I}(T+i)$ and
$Y=\prod_{j\in J}(T-j)$. Then
\begin{equation}\label{eq:minor}
             \det A^*[I,J]=H^k\det C[I,J]\,(2X-Y).
\end{equation}
In particular every square minor is nonzero.
\end{lemma}
\begin{proof}
The Cauchy determinant is
\[
  \det C[I,J]=
   \frac{\prod_{\alpha<\beta}(i_\beta-i_\alpha)(j_\beta-j_\alpha)}
        {\prod_{i\in I,j\in J}(i+j)}.
\]
Clearing denominators leaves an alternating polynomial in each list,
of total degree at most $k(k-1)$. Dividing by both Vandermonde
products leaves a constant. Setting $i_k=-j_k$ in the cleared
identity reduces it to the constant for size $k-1$, starting at one.

For $k>0$ let $w^T=\mathbf1^TC[I,J]^{-1}$. The identity
\[
           1-\sum_{i\in I}\frac{w_i}{z+i}
            =\frac{\prod_{j\in J}(z-j)}{\prod_{i\in I}(z+i)}
\]
follows since the numerator on the left is monic of degree $k$
and vanishes at every $j\in J$. The rank-one determinant lemma for
$\diag(T+i)_{i\in I} C[I,J]+\mathbf1\mathbf1^T$ gives the multiplier
$1+\sum_i w_i/(T+i)=2-Y/X$. This proves~\eqref{eq:minor}, including
empty lists by convention. Since $X\ge Y>0$, every minor is nonzero.
\end{proof}

\begin{lemma}[Cancellation in one Schur row]\label{lem:cancel}
After $k$ pivots with lists $I,J$, take any remaining Schur row
$u$ and its entries $a_v,a_w$ in distinct remaining columns.
For $d\ge128$ both the numerator and denominator of the reduced
ratio $a_v/a_w$ have magnitude at least $2^{(k+1)b/2}$.
\end{lemma}
\begin{proof}
Write $I^+=I+u$ and $F_v=2(T+u)X-(T-v)Y\ge T^{k+1}$.
The bordered determinant identity and Lemma~\ref{lem:cauchy} give
\begin{equation}\label{eq:ratio}
 \frac{a_v}{a_w}=\frac{F_v}{F_w}\,
     \frac{\prod_{j\in J}(v-j)\prod_{i\in I^+}(i+w)}
          {\prod_{j\in J}(w-j)\prod_{i\in I^+}(i+v)}.
\end{equation}
First bound cancellation in $F_v/F_w$. Put $Z=(T+u)X$ and
$g=\gcd(F_v,F_w)$. Since $F_v-F_w=(v-w)Y$,
\[
 g\mid |v-w|\gcd(F_v,Y)=|v-w|\gcd(2Z,Y)
             \mid 2|v-w|\gcd(Z,Y).
\]
We used $\gcd(a,cb)\mid |c|\gcd(a,b)$ for $c\ne0$.
Any prime $p$ dividing both $Z$ and $Y$ divides some $i+j\le2d$
with $i\in I^+,j\in J$, hence divides $H$. For every $j\in J$,
$v_p(T)\ge2v_p(H)>v_p(j)$ implies $v_p(T-j)=v_p(j)$. Thus
\begin{equation}\label{eq:gcd}
             g\mid 2|v-w|\prod_{j\in J}j,\qquad g\le2d^{k+1}.
\end{equation}
The empty product covers $k=0$.

The second fraction in~\eqref{eq:ratio} has numerator and denominator
of magnitude at most $d^k(2d)^{k+1}$. After reduction it can cancel
at most this factor from either part of the reduced first fraction.
Each final magnitude is therefore at least
\[
                  \frac{T^{k+1}}{2d^{k+1}d^k(2d)^{k+1}} .
\]
Writing $V$ for either magnitude, we obtain
\[
 \log V\ge (k+1)\log T-k-2-(3k+2)\log d
       \ge (k+1)\big(\tfrac23 b-\tfrac{10}3-3\log d\big).
\]
For $d\ge128$, the lower bound on $\log H$ gives
\[
 b\ge b_0(d)\ge1+6d-3\log(2d+1)\ge20+18\log d .
\]
The difference in the last inequality is positive at $128$ and
increasing thereafter. Thus $\log V\ge(k+1)b/2$ for every $k$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lower}\ref{it:rat}]
For a nonzero reduced rational $z=c/e$ with $e>0$, define
$\htq(z)=\log\max(|c|,e)$. Scaling a row leaves its ratios unchanged.
For every $\lambda\in\Q^\times$ and distinct remaining columns of $A^*$,
\[
    \htq(\lambda a_v)+\htq(\lambda a_w)
       \ge\htq(a_v/a_w)\ge(k+1)b/2 .
\]
Cross multiplication gives the first inequality. Thus at most one
remaining column class has height below $(k+1)b/4$. Including a
common row denominator in $\lambda$ gives the same bound for integer
numerators.

Expand $A^*$ as in Section~\ref{sec:copies}. For $k<\lfloor r/2\rfloor$
at least $(r-k-1)\lfloor n/r\rfloor\ge n/4$ entries in the next upper
row have the claimed height. Put $t=\min(s,\lfloor r/2\rfloor)\ge s/3$.
The bit count is at least
\[
             \sum_{k=0}^{t-1}\frac n4\frac{(k+1)b}{4}
                         =\frac{nb\,t(t+1)}{32}=\Omega(ns^2b).
\]
The same input works for every pivot sequence and prefix length.
\end{proof}

\subsection{Integer factors at every height}\label{sec:signs}

The standard fraction-free factors store bordered minors without
cancelling common row factors. Even for $b=1$, we can force many
nonzero minors divisible by large powers of two.

\begin{proof}[Proof of Theorem~\ref{thm:lower}\ref{it:int}]
Let $E$ be an $r\times r$ matrix of independent uniform signs and
put $A^*=2^{b-1}E$. Fix sets $I,J$ of $k$ rows and columns and
$u\notin I$. Condition on the entries in the pivot rows or columns.
If $A^*[I,J]$ is invertible, the entries of the residual row
\[
              A^*[u,J^c]-A^*[u,J] A^*[I,J]^{-1} A^*[I,J^c]
\]
are conditionally independent. Each is a fresh sign times $2^{b-1}$
minus a constant, hence nonzero with probability at least $1/2$.
By Hoeffding's inequality~\cite{Hoeffding}, the probability of fewer
than $(r-k)/4$ nonzeros is at most $\exp(-(r-k)/8)$. This also bounds
the unconditional probability of an invertible pivot block with too
few nonzeros in the row.

Reordering either set cancels against the inverse, so the residual
depends only on $I,J$. A union bound over
$0\le k\le\lfloor r/500\rfloor$, both sets and $u$ gives
\[
       r^2(500\mathrm e)^{2r/500}\exp(-499r/4000)
       < r^2\,2^{-r/8}\le \tfrac14 .
\]
For $k>0$, use $\binom rk\le(\mathrm e r/k)^k$ and monotonicity
of $k\log(\mathrm e r/k)$. The case $k=0$ is immediate.
Since $500\mathrm e<2^{11}$ and $\ln 2<7/10$, the base-two decay
rate exceeds $499/2800-22/500>1/8$. Finally $r^2\,2^{-r/8}$ equals
$1/4$ at $128$ and decreases thereafter.

An $i$-dimensional subspace contains at most $2^i$ sign vectors by
injective projection onto $i$ coordinates. Exposing rows in order
gives nonsingularity probability at least
$\prod_{j=1}^r(1-2^{-j})\ge1/4$, since
$\prod_{j=2}^r(1-2^{-j})\ge1-\sum_{j=2}^r2^{-j}$.
The failure probability above is strictly below $1/4$, so for each
$r\ge128$ some nonsingular $E$ meets all density bounds.

Every nonzero order-$l$ minor of $A^*$ is divisible by $2^{bl-1}$.
Scaling gives $2^{(b-1)l}$, and subtracting the first row from the
others in a sign minor gives another $2^{l-1}$. Each nonzero standard
upper entry after $k$ pivots therefore needs at least $b(k+1)$ bits.

Repeat rows and columns as in Section~\ref{sec:copies}. Each of
the first $\lfloor r/500\rfloor+1$ pivot rows has at least
$(r-k)\lfloor n/r\rfloor/4\ge499n/4000$ nonzeros. Summing over
$t=\min(s,\lfloor r/500\rfloor+1)\ge s/500$ steps gives
$\Omega(nbt^2)=\Omega(ns^2b)$. Randomness enters only in the
existence proof.
\end{proof}

\begin{corollary}[Materializing the trailing matrices]\label{cor:trailing}
At full rank, writing every trailing Bareiss matrix explicitly after each
pivot can require $\Omega(n^4b)$ bits for every $b\ge1$.
\end{corollary}
\begin{proof}
Take the sign example with $r=n$. At each of the $\Omega(n)$ stages
$\lceil n/1000\rceil\le k\le\lfloor n/500\rfloor$, each of $\Omega(n)$
remaining rows has $\Omega(n)$ nonzeros. Each is a signed
order-$(k+1)$ minor requiring $\Omega(nb)$ bits by divisibility.
\end{proof}

\subsection{Reduced factors at every height}\label{sec:random}

Reduction can cancel the common divisor of the sign minors. Instead,
we bound the probability of a short integer relation between two
bordered minors. Linearity in the last column turns this relation
into a single singularity event.

\begin{lemma}[Two last columns]\label{lem:two}
Let $B$ be a $d\times(d-1)$ matrix and $X,Y$ be $d$-vectors, all
entries independent uniform integers in $[-m,m]$, $m=2^b-1$.
For any real $p,q$ not both zero and any $d,b\ge1$,
\[
        \Pr\{\det[B,\ pX-qY]=0\}\le 2^{-cbd}
\]
for an absolute $c>0$ independent of $p,q$.
\end{lemma}
\begin{proof}
Swap $X,Y$ if needed so that $p\ne0$. For fixed $B,Y$ the bad
vectors $X$ satisfy an affine equation. Partition the cube into
$2^d$ boxes using $[-m,-1]$ and $[0,m]$ in each coordinate. Within
each nonempty solution set subtract one fixed solution. This maps
its elements injectively to $z\in[-m,m]^d$ with $\det[B,z]=0$,
even for the zero linear form. Averaging over $B,Y$ gives
\[
 \Pr\{\det[B,pX-qY]=0\}
       \le 2^d\Pr\{\det[B,X]=0\}\le 2^d m^{-c_0 d}
\]
by Karingula and Lovett~\cite[Theorem 1]{KL}. Since $\log m\ge b-1$,
this is at most $2^{-c_0bd/2}$ for all $b$ above an absolute constant.

For the remaining bounded heights, divide all columns by
$\sigma=\sqrt{m(m+1)/3}$ and the last also by $\sqrt{p^2+q^2}$.
Singularity is unchanged. The rows are independent copies of a
vector with independent centered coordinates of variance one and
magnitude at most $\sqrt6$. The subgaussian singularity bound of
Rudelson and Vershynin~\cite[Theorem 1.2, with error parameter zero]{RV}
gives $\lambda^d$ for an absolute $\lambda<1$. Decrease $c$ to
cover these heights.
\end{proof}

\begin{lemma}[Large ratios on many steps]\label{lem:many}
There exist absolute constants $\delta\in(0,1/8)$, $\tau>0$, $C_0>0$
and $r_0$ such that for each $r\ge r_0$ and $b\ge1$ some nonsingular
order-$r$ input $E$ of height at most $b$ satisfies the following.
For both $E$ and $E^T$, after any $d-1$ valid pivots all remaining
entries are nonzero, and the ratio of any two entries in distinct
columns of a remaining row has height greater than $\tau bd$ in either range
\begin{enumerate}[label=\textup{(\alph*)}]
\item $(1-2\delta)r\le d\le(1-\delta)r$,
\item $1\le d\le r/2$ and $b\ge C_0\log(2r/d)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Draw $E$ as in Lemma~\ref{lem:two}. Fix $d$ rows $I$, $d-1$ columns
$J$, and distinct $v,w\notin J$. Put $D_v=\det E[I,J+v]$ and define
$D_w$ with the same orders on $I,J$. Consider the event
\[
 pD_v-qD_w=0,\quad (p,q)\in\Z^2\setminus\{(0,0)\},\quad
                       \max(|p|,|q|)\le 2^{\tau bd}
\]
for some such pair. This covers either minor vanishing or a ratio
of height at most $\tau bd$. For each fixed pair the probability
is at most $2^{-cbd}$ by linearity and Lemma~\ref{lem:two}. There
are at most $9\cdot 2^{2\tau bd}$ pairs. Set $\tau=c/8$. Summing
over the index sets, both final columns and both orientations gives
failure probability at most
\begin{equation}\label{eq:union}
 18r^2\binom rd\binom r{d-1}2^{-3cbd/4}.
\end{equation}
For (a), choose $\delta$ so that
$6\delta\log(\mathrm e/(3\delta))<c/8$. When $r\ge1/\delta$ both
complementary set sizes are at most $3\delta r$. By
$\binom rj\le(\mathrm e r/j)^j$ and monotonicity, the logarithm
of the product of the binomials is at most $cr/8$. Since $d\ge3r/4$,
the sum of~\eqref{eq:union} over (a) tends to zero uniformly in $b$.

For (b), the logarithm of the full prefactor in~\eqref{eq:union}
is at most $12d\log(2r/d)$. Use the same binomial bound and
$d\log(2r/d)\ge\log(2r)$ for $1\le d\le r/2$. Choose $C_0$ with
$3cC_0/4\ge16$. Each summand is then at most $(2r)^{-4}$.

Taking $q=0$ in Lemma~\ref{lem:two} gives
$\Pr\{\det E=0\}\le2^{-cbr}$. For sufficiently large $r$ the total
failure probability is below one. The counted sets cover every
pivot sequence. Reordering changes both minors by the same sign,
and the preceding determinant cancels by~\eqref{eq:border}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lower}\ref{it:all}]
For $r\ge r_0$ expand $E$ as in Section~\ref{sec:copies}.
At a step $d$ in Lemma~\ref{lem:many}, at most one remaining
column class in the scaled upper row can have height at most
$\tau bd/2$, since two would give a ratio of height at most $\tau bd$.

Range (a) leaves at least $\delta r$ other classes with at least
$n/(2r)$ copies each. Increasing $r_0$ if needed gives at least
$\delta r/2$ such steps, hence $\Omega(nr^2b)$ bits.

For a prefix of length $s\ge4$, use the integers
$\lceil s/4\rceil\le d\le\lfloor s/2\rfloor$. For $s<4$ use $d=1$.
This gives $\Omega(s)$ steps, each with $d=\Omega(s)$ and at least
$r/2$ other classes. Since $\log(2r/d)\le3\log(2r/s)$, part (b)
applies with $C\ge3C_0$. Summing gives $\Omega(ns^2b)$.

For $E^T$ the same event holds. Each lower column is a transposed
Schur row divided by the pivot, an allowed scaling. The bounds
therefore hold simultaneously for both factors.

For $128\le r<r_0$, take $r_0>128$ and increase $C$ beyond
$\max_{128\le j<r_0} b_0(j)$. For $b\ge b_0(r)$ use the explicit
family in Section~\ref{sec:cauchy}.

To check lower columns in that family, fix $J^+=J+v$ and vary the
appended row $u$. The changing factor is
$F_u=2(T+u)X-\prod_{j\in J^+}(T-j)$. Two such factors differ by
$2(u-w)X$, so their gcd divides
$2|u-w|\gcd(X,\prod_{j\in J^+}(T-j))$.
At a prime $p$ common to the two products we have
$v_p(T+i)=v_p(i)$ for $i\in I$ as in~\eqref{eq:gcd}.
The gcd is at most $2r^{k+1}$. Exchanging row and column indices
preserves the bounds on the Cauchy products, giving the same ratio
bound for lower columns.

For the finitely many remaining $(r,b)$ the prefix condition is
vacuous. Repeating a nonsingular sign matrix such as
$\mathbf1\mathbf1^T-2I$ gives $n$ nonzeros in the first upper row
and first lower column. Decrease the absolute constant to cover
these bounded parameters.
\end{proof}

\subsection{All prefixes in the original column order}\label{sec:dyadic}

\begin{proof}[Proof of Theorem~\ref{thm:lower}\ref{it:fixed}]
Use blocks of doubling size so each prefix completes a block of
comparable size. A common strip of columns makes its output rows
long. Let $D=1+2+4+\cdots+2^h$ be maximal with $D\le r/2$, using
$h$ as a local index. Take
\[
 A=\begin{pmatrix}
       \diag(E_1,E_2,E_4,\ldots,E_{2^h}) & Z\\
       0 & F
    \end{pmatrix},
 \qquad F=\diag(I_{r-D},0_{n-r}).
\]
For each $d\ge r_0$ use $E_d$ from Lemma~\ref{lem:many}.
For smaller orders use the identity. In the $d$ rows of $Z$ beside
$E_d$, repeat its columns cyclically to width $n-D$. In the first
row of $Z$ alone, alternate $1$ and $2^b-1$. The rank is $r$ and
all first $D$ columns are profile columns.

Each block pivots on its own rows. Later blocks vanish in the
current columns. Earlier blocks have exhausted their rows without
changing the current ones, including the strip $Z$. For $d\ge r_0$
each copy in $Z$ receives the same updates as its column in $E_d$,
regardless of the entries below it in $F$. Each class has at least
$\lfloor(n-D)/d\rfloor\ge n/(4d)$ copies. By Lemma~\ref{lem:many}(a),
the block contributes $\Omega(nd^2b)$ bits even after row scaling.

Let $d$ be the largest block completed in the first $s$ steps.
If $s<D$, then $s<4d-1$. Otherwise maximality gives $r/2<4d-1$.
In either case $d\ge s/8$, proving the bound for $d\ge r_0$.

For smaller $d$ we have $s<8r_0$. The first pivot row alone costs
$\Omega(nb)$. For $b\ge2$ the alternating entries have ratio $2^b-1$
of height at least $b-1$. For $b=1$ both are nonzero. This gives
one absolute constant for all prefixes.
\end{proof}

\subsection{Short prefixes with free pivots}\label{sec:short}

Theorem~\ref{thm:lower}\ref{it:fixed} depends on column order.
With both orders free, every input admits a short prefix of small
rational entries. Move the pivot columns first and count only
factor entries, excluding permutations.

\begin{theorem}[Short prefixes with free pivots]\label{thm:short}
Let an $m\times n$ input of rank $r\ge1$ have $q$ distinct entries.
There is a pivot order for which all reduced entries in the first
\[
 s_0=\left\lfloor\frac{\log r}{3\log(2q^2)}\right\rfloor
       \ \ge\ \left\lfloor\frac{\log r}{15b}\right\rfloor
\]
steps have $O(b)$ bits. For inputs over $\{0,1\}$ all these pivots
are $\pm1$ and both rational factors have entries in $\{-1,0,1\}$
through those steps.

Conversely, for $r\ge128$ and every $b\ge1$, some rank-$r$ input
requires $\Omega((m+n)sb)$ bits for the first $s$ steps simultaneously
for all $1\le s\le r$, all valid pivot orders and all rational
diagonal rescalings. Thus for $1\le s\le\lfloor\log r/(15b)\rfloor$
the worst-case minimum rational output size is
$\Theta((m+n)sb)$.
\end{theorem}

\begin{proof}
\step{Extracting a staircase.}
We first find a submatrix in which each row is constant to the
right of the diagonal and each column is constant below it.

In a submatrix of rank $D\ge2$, remove a nonconstant column and
group rows by their values in it. The remaining rank is at least
$D-1$. By subadditivity under stacking, some row class retains
rank at least $(D-1)/q$. Keep it and mark an outside row. Group
the remaining columns by their values on this row. On the retained
rows, keep a column class of rank at least $(D-1)/q^2\ge D/(2q^2)$.

Record the marked row and removed column. Repeating on the retained
rectangle yields at least $\lfloor\log_{2q^2}r\rfloor$ pairs, since
the rank before each required extraction is at least $2$. In
extraction order the pairs satisfy
\[
 A_{ij}=\begin{cases}
    a_i&i<j,\\ d_i&i=j,\\ c_j&i>j .
 \end{cases}\qquad d_i\ne c_i .
\]
The retained classes define the last constants even if we stop
extracting pairs.

\step{Keeping the interpolation vectors short.}
Let $I,J$ be the rows and columns selected so far. Put $W=A[I,J]$,
$a=(a_i)_{i\in I}$ and $c=(c_j)_{j\in J}$. After each pivot,
discard the staircase through the larger of the two indices used.
Every future column then restricts to $a$ on $I$, and every future
row to $c^T$ on $J$. Maintain
\[
 u=W^{-1}a,\qquad v^T=c^TW^{-1},\qquad h_0=c^Tu=v^Ta ,
\]
starting with empty vectors and $h_0=0$. For fresh indices $i,j$
the pivot is $p=A_{ij}-h_0$. If $p\ne0$, set
$\beta=(a_i-h_0)/p$ and $\alpha=(c_j-h_0)/p$. Block elimination gives
\[
 u'=\binom{(1-\beta)u}{\beta},\qquad
 v'=\binom{(1-\alpha)v}{\alpha},\qquad
 h_0'=h_0+(a_i-h_0)(c_j-h_0)/p .
\]
Call the zero vector and coordinate vectors simple. Keep one vector
simple and the other supported on at most two coordinates, with
$O(b)$-bit numerators and common denominator. Keep $h_0$ equal
to zero or an input value.

Suppose $v$ is simple. Consider the next three indices $t,t+1,t+2$.
\begin{enumerate}
\item If $a_i\ne h_0$ for $i=t$ or $i=t+1$, choose that $i$ and
$j=i+1$. Then $p=a_i-h_0$, $\beta=1$, $u'$ is simple and $h_0'=c_j$.
The only possible nonzero coefficients of $v'$ are $1-\alpha,\alpha$.
Both have denominator $p$ and numerators formed by subtracting
two elements of the input alphabet augmented by zero.
\item Otherwise $a_t=a_{t+1}=h_0$. If $c_t\ne h_0$, choose
$i=t+1,j=t$. Then $\alpha=1,\beta=0$. The vector $v'$ is simple,
$u$ extends by zero and $h_0$ stays fixed.
\item In the remaining case choose $i=j=t$. Since $d_t\ne c_t=h_0$,
we have $p\ne0$ and $\alpha=\beta=0$. Both vectors extend by zero.
\end{enumerate}
For simple $u$, apply the transposed rule. The diagonal case needs
only $d_t\ne h_0$ when $a_t=c_t=h_0$, also true after transposition.
Each pivot uses at most three indices, giving $s_0$ steps. With
the original labels the new row and column on the full input are
\[
     U_{\rm new}=A[i,:]-v^TA[I,:],\qquad
     L_{\rm new}=(A[:,j]-A[:,J]u)/p .
\]
The support and coefficient bounds give $O(b)$-bit parts at
every step. For binary inputs each nonzero difference $p$ is
$\pm1$ and $\alpha,\beta\in\{0,1\}$. Both vectors remain simple,
giving the binary claim. Finally $q<2^{b+1}$ implies
$3\log(2q^2)\le15b$.

\step{A matching output lower bound.}
For $b<64$, count the individually written positions. For $b\ge64$,
draw an order-$r$ matrix with independent uniform entries in
$[-2^b+1,2^b-1]$. Fix sets of $k<r/2$ pivot rows and columns.
Condition on all entries in those rows or columns. Skip singular
pivot blocks. Otherwise, by~\eqref{eq:schur}, each remaining Schur
row consists of independent uniform variables shifted by rational
numbers fixed by the exposed entries and the two sets.

In a fixed order, form $D=\lfloor(r-k)/2\rfloor$ disjoint column
pairs. A pair is bad if either member vanishes or their ratio has
height at most $b/4$. Expose the first member. If nonzero, at most
$2\cdot2^{b/2}$ nonzero ratios and a zero second member are bad.
Including the chance that the first vanishes gives a bad probability
of at most $2^{2-b/2}\le2^{-30}$.

By independence the probability that at least half the pairs are
bad is at most $2^D(2^{-30})^{D/2}=2^{-14D}$. A union bound over
both orientations, all remaining rows and all index sets gives
\[
    2r\sum_{k<r/2}\binom rk^2 2^{-14(r/4-1)}
      \le 2r\,4^r2^{-14(r/4-1)}<1/4
          \qquad(r\ge128).
\]
The singularity probability is at most $1/(2^{b+1}-2)$. Projection
onto independent coordinates shows that a $k$-dimensional subspace
meets the integer cube of side $2^{b+1}-1$ in at most
$(2^{b+1}-1)^k$ points. Expose columns in order and sum the geometric
bound. Thus some nonsingular instance has all the required good pairs.

After any nonzero scaling, at least one member of each good pair
has height greater than $b/8$. Otherwise the ratio has height at
most $b/4$. Repeat rows and columns to dimensions $m,n$ as in
Section~\ref{sec:copies}. Each step with $k<r/2$ now costs
$\Omega(nb)$ bits in the upper row and $\Omega(mb)$ in the lower
column. At least half of every prefix consists of such steps.
\end{proof}

\step{Finding a short prefix in input time.}
We can find a prefix of this kind deterministically in $\SO(mnb)$
bit operations, with a smaller constant in its length. Put
$R_0=\min(r,\lfloor u^{0.172}\rfloor)$, $u=\min(m,n)$.
Request $\lfloor u^{0.172}\rfloor$ steps by Corollary~\ref{cor:thin},
stopping at exhaustion. This gives a nonsingular $R_0$-minor
without knowing the rank.

Extract $\lfloor\log_{2q^2}R_0\rfloor$ pairs from that minor,
where $q$ now counts its distinct entries. Each round needs at
most $2R_0$ rank tests of order at most $R_0$. Over logarithmically
many rounds the direct cubic routine costs
$\SO(R_0^4 b)\subseteq\SO(mnb)$. Only the pivot rows and columns
need the staircase pattern, so the interpolation formulas still
apply to the full matrix. This guarantees at least
$\lfloor 0.172\log r/(15b)\rfloor-1$ steps whenever this number
is positive.

\begin{corollary}[Cost of explicit factors]\label{cor:optimal}
For $m\times n$ inputs of unknown rank, the worst-case bit cost of
complete explicit LU at rank $r$ is $\Omega((mn+(m+n)r^2)b)$.
This holds separately for the reduced rational factors and the
standard integer factors. On square inputs in the original column
order, the first $s$ steps require $\Omega((n^2+ns^2)b)$ bits in
the worst case if the algorithm must work at every rank at least $s$.
\end{corollary}
\begin{proof}
The complete factors and permutations determine the input. Start
with a padded rank-$r$ identity. Flipping any magnitude bit gives
another valid input, possibly of different rank. Without a rank
promise a correct deterministic algorithm must inspect every
magnitude bit, costing $\Omega(mnb)$.

For $r\ge128$ expand the full-output construction to $m$ rows and
$n$ columns. The upper rows require $\Omega(nr^2b)$ bits and the
lower columns $\Omega(mr^2b)$. The standard integer factors are
diagonal rescalings of the rational ones. For bounded $r$ the input
bound suffices. Taking the maximum loses at most a constant factor.

For $s\le n/2$, put $s$ independent unit columns at the end of
an otherwise zero matrix. Flipping any magnitude bit in the first
$n-s$ columns keeps the rank at least $s$ and changes the first
profile index. This forces $\Omega(n^2b)$ bit inspections.

For $n\ge128$ Theorem~\ref{thm:lower}\ref{it:fixed} with $r=n$
gives the output bound. It also covers the input term for $s>n/2$.
For bounded $n$, take a diagonal matrix with an arbitrary nonzero
$b$-bit first diagonal entry. Its first pivot suffices under the
prescribed normalization.
\end{proof}

\begin{corollary}[Rational trailing matrices]\label{cor:rattrail}
For every $b\ge1$, recording every rational trailing Schur matrix
at full rank may require $\Omega(n^4b)$ bits, even under arbitrary
pivoting and independent nonzero row scalings at each stage.
\end{corollary}
\begin{proof}
Take $r=n$ in range (a) of Lemma~\ref{lem:many}. After scaling,
each remaining row has $\Omega(n)$ entries of height $\Omega(nb)$.
There are $\Omega(n)$ rows at each of $\Omega(n)$ such stages.
\end{proof}

\section{Exact Cholesky decomposition}\label{sec:chol}

Let $A\in\Z^{n\times n}$ be symmetric positive definite with
$\mx A<2^b$. In the given order there is a unique lower triangular
matrix $C$ with positive diagonal such that $A=CC^T$. Its entries
can be irrational, but their squares are rational. We write each
entry separately as
\[
       \big(\sgn C_{ij},\, C_{ij}^2\big),\qquad 1\le j\le i\le n,
\]
with the square in lowest terms and zero encoded by $(0,0/1)$.
This determines the entry exactly without factoring integers.
For the rational $LDL^T$ factorization we write $A=L\Pi L^T$,
reserving $D$ for the fraction-free normalization in~\eqref{eq:target}.
Here $L$ is unit lower triangular and $\Pi$ is positive diagonal.
Then $C=L\Pi^{1/2}$ by uniqueness.

Lourenco and Moreno-Centeno~\cite[Section~4]{LM22} give bit bounds
for sparse integer-preserving Cholesky algorithms in terms of their
integer arithmetic work. Here we ask how many bits it costs to
write the entries of $C$ itself. The general LU lower bound does
not answer this question, since its hard inputs need not be
symmetric positive definite.

\begin{theorem}[Output size of exact Cholesky]\label{thm:chol-lower}
For every $n\ge6$ and $b\ge2$, there is a symmetric positive
definite integer matrix $A$ of order $n$ with $\mx A<2^b$ such
that for $\Omega(n^2)$ pairs $i>j$, the reduced denominator of
$C_{ij}^2$ has $\Omega(nb)$ bits.
All diagonal entries of $A$ equal $2^b-1$, each row has at most
four nonzeros, and $\kappa_2(A)<10$.

On the same input, for any positive rationals $\rho_1,\ldots,\rho_n$,
writing the reduced fractions $\rho_j C_{ij}^2$ separately requires
$\Omega(n^3b)$ bits. The rational unit lower factor $L$ alone also
requires $\Omega(n^3b)$ bits.
\end{theorem}

\begin{proof}
Put $k=\lfloor n/2\rfloor$, $m=n-k$ and $d=2^b-1$. Attach one
leaf to each of the first $k$ vertices of a path of length $m-1$.
List the path vertices first and the leaves last, in attachment
order. With $B$ the adjacency matrix of the path and
$E=[e_1,\ldots,e_k]\in\Z^{m\times k}$, take
\begin{equation}\label{eq:chol-tree}
 A=dI_n-\begin{pmatrix}B&E\\ E^T&0\end{pmatrix}.
\end{equation}
For vectors $u,v$ of lengths $m,k$, respectively,
\[
 |u^TBu+2u^TEv|
 \le 2\op u_2^2+2\op u_2\op v_2
 \le (1+\sqrt2)(\op u_2^2+\op v_2^2).
\]
The last constant is the larger eigenvalue of
$\left(\begin{smallmatrix}2&1\\1&0\end{smallmatrix}\right)$.
Thus $A$ is positive definite and
$\kappa_2(A)\le(d+1+\sqrt2)/(d-1-\sqrt2)<10$ since $d\ge3$.

\begin{center}
\begingroup\setlength{\unitlength}{1mm}\small
\begin{picture}(115,18)
\put(0,15){\makebox(23,0)[r]{Path vertices}}
\put(0,3){\makebox(23,0)[r]{Leaves}}
\put(30,15){\line(1,0){80}}
\multiput(30,3)(16,0){6}{\line(0,1){12}}
\newcommand{\vertex}[3]{\put(#1,#2){\color{white}\circle*{6.4}}\put(#1,#2){\color{linkink}\circle{6.4}}\put(#1,#2){\makebox(0,0){\sffamily\footnotesize #3}}}
\vertex{30}{15}{1}\vertex{46}{15}{2}\vertex{62}{15}{3}
\vertex{78}{15}{4}\vertex{94}{15}{5}\vertex{110}{15}{6}
\vertex{30}{3}{7}\vertex{46}{3}{8}\vertex{62}{3}{9}
\vertex{78}{3}{10}\vertex{94}{3}{11}\vertex{110}{3}{12}
\end{picture}\par
\smallskip
\small The tree in~\eqref{eq:chol-tree} for $n=12$. The labels give the elimination order.
\endgroup
\end{center}

\step{Eliminating the path.}
At leaf $j$, the eliminated set consists of the path and leaves
$1,\ldots,j-1$. The Schur complement depends only on this set.
To compute it, eliminate these $j-1$ leaves first. Each subtracts
$1/d$ from its path diagonal, leaving the path block
\[
       T_j=dI_m-B-d^{-1}\sum_{\ell<j}e_\ell e_\ell^T .
\]
The remaining leaves couple to the path through $-e_j,\ldots,-e_k$.
Their Schur complement is $dI_{k-j+1}-T_j^{-1}[j{:}k,j{:}k]$.
With $x=T_j^{-1}e_j$, its first column gives
\begin{equation}\label{eq:chol-leaf}
 C_{m+j,m+j}^2=d-x_j,\qquad
 C_{m+i,m+j}=-\frac{x_i}{\sqrt{d-x_j}}\quad(j<i\le k).
\end{equation}

\step{Small nonzero entries.}
Set $x_0=x_{m+1}=0$. Every diagonal of $T_j$ exceeds two.
At a negative minimum the corresponding entry of $T_jx$ would
be negative. A zero minimum would propagate along the path to
$j$, contradicting $(T_jx)_j=1$. Thus $x>0$. A positive maximum
can occur only at $j$, so $1\ge(d-2)x_j$ and $x_j\le1$.
For $\ell>j$, the equation
$x_{\ell-1}=d x_\ell-x_{\ell+1}$ gives
$x_{\ell-1}\ge(d-1)x_\ell$ by backward induction from $\ell=m$.
Since $d-1\ge2^{b-1}$, we obtain
\[
  0<C_{m+i,m+j}^2\le(d-1)^{-2(i-j)}\le2^{-b(i-j)} .
\]
A positive reduced fraction this small has denominator at least
$2^{b(i-j)}$. Put $t=\lfloor k/3\rfloor$. The $t^2$ choices
$1\le j\le t$ and $2t<i\le3t$ prove the first claim.

\step{Column scaling.}
For $1\le j\le t$ and $t<i\le2t$, pair leaves $i$ and $i+t$.
The ratio of their squared entries in column $m+j$ is at least
$(d-1)^{2t}$, even after scaling the column of squares by $\rho_{m+j}$.
If both fractions had numerators and denominators below $(d-1)^t$,
their ratio would be smaller. Each of the $t^2$ disjoint pairs
therefore contributes at least $t\log(d-1)=\Omega(nb)$ bits.
Taking $\rho_j=1/C_{jj}^2$ gives $L_{ij}^2$. Squaring
a reduced rational at most doubles the lengths of its numerator
and denominator. This proves the claim for $L$.
\end{proof}

\begin{corollary}[Optimal bit complexity of exact Cholesky]\label{cor:chol}
For $b\ge2$, computing the explicit Cholesky factor of an $n\times n$
positive definite integer matrix in the given order has deterministic
worst-case bit complexity $\widetilde\Theta(n^3b)$. The same bound
holds for rational $L\Pi L^T$. Both outputs can be computed together
using classical matrix multiplication.
\end{corollary}
\begin{proof}
All leading principal minors $\Delta_j$ are positive. Apply
Proposition~\ref{prop:known} with both orders fixed and $s=n$.
By symmetry the two integer factors in~\eqref{eq:out} are transposes.
With $\Delta_0=1$ we have
\[
 A=\LL D^{-1}\LL^T=L\Pi L^T,\qquad
 \Pi_{jj}=\frac{\Delta_j}{\Delta_{j-1}},\qquad
 C=\LL D^{-1/2}=L\Pi^{1/2}.
\]
In particular the diagonal of $C$ is positive. Output
\begin{equation}\label{eq:chol-code}
 \sgn C_{ij}=\sgn\LL_{ij},\qquad
 C_{ij}^2=\frac{\LL_{ij}^2}{\Delta_{j-1}\Delta_j}.
\end{equation}
The operands in column $j$ have $O(j(b+\log n))$ bits by Hadamard's
inequality. Squaring, multiplying and reducing by a gcd cost
$\SO(jb)$ per entry. Summing over the $n-j+1$ entries in each column
gives $\SO(n^3b)$ bit operations for the conversion.
Theorem~\ref{thm:chol-lower} gives both lower bounds.
\end{proof}

\step{Scope of the bound.}
For $b=1$, positive definiteness forces every diagonal entry to be
one and the order-two principal minors force every off-diagonal
entry to vanish. Writing the triangle of $I_n$ takes $\Theta(n^2)$
bits. The prescribed order matters. In~\eqref{eq:chol-tree}, eliminating
the leaves first and then the path from one end gives only $O(n)$
nonzero factor entries.

\step{Positive semidefinite inputs.}
For a positive semidefinite $A$ of unknown rank $r$, use the
convention that a zero pivot gives a zero column. Theorem~\ref{th:inertia}
finds the profile $J$ in $\SO((n^2+nr^2)b)$ bit operations.
Return zero if $r=0$. In a Gram representation, $J$ selects the
first independent vectors,
so $A[J,J]$ is positive definite. Apply Proposition~\ref{prop:known}
to these columns with the same pivot rows. Restore the original row
labels and insert zero columns outside $J$. Indeed, at a skipped
index the corresponding Gram vector lies in the span of earlier
pivots, so its residual row and column vanish. Formula~\eqref{eq:chol-code}
with column $\ell$ placed at $j_\ell$ costs $\SO(nr^2b)$, and
writing zeros costs
$O(n^2)$ bits. The resulting factor is lower triangular and the
total cost is $\SO((n^2+nr^2)b)$.

\section{Open questions}\label{sec:discussion}

\step{Unknown rank.}
Can we attain $\SO((n^2+nr^2)b)$ at every rank? At $r=\lfloor\sqrt n\rfloor$
this would reduce our $\SO(n^2 2^{O(\Lambda(n))}b)$ bound to
$\SO(n^2b)$. Theorems~\ref{th:eq} and~\ref{th:gap} give equivalent
questions about product verification and the rank of a single matrix.
Corollary~\ref{cor:rigid} narrows the possible counterexamples to a
proposed product. Proposition~\ref{prop:norms} shows why adding row
and column norms to the linear tests still leaves some errors undetected.

Theorem~\ref{th:inertia} isolates another obstacle. At every rank
$r\le a(n)$ its class promise holds automatically, since
$\delta(A)\le r$. On an unrestricted input, however, accepting
a low-rank candidate also requires ruling out high-rank inputs
outside the class. The prime-power tests alone do not justify that
inference. Section~\ref{sec:limits} explains why a small collection
of fixed linear measurements can miss high-rank discrepancies.

\step{Dependence on the output.}
Proposition~\ref{prop:rational} pays for the largest numerator,
denominator and selected common denominator throughout the two
panels. Can we replace $nr^{\theta-1}H$ by a bound in terms of
the total length of the reduced factors while keeping the same
preprocessing cost?

\step{Width of integer factors.}
Can we replace $r+\lfloor\xi r\rfloor$ by $r$ in
Corollary~\ref{cor:factor} while retaining the same entry length and
bit cost?

\step{Short prefixes.}
With free pivoting, what is the worst-case size of the shortest
rational prefix of $s$ steps? Theorem~\ref{thm:short} answers this
for $s\le\log r/(15b)$. Theorem~\ref{thm:lower}\ref{it:all} covers
complete factors and prefixes with $b\ge C\log(2r/s)$. The range
between these bounds remains open for separately written entries.

\section*{AI disclosure}
\addcontentsline{toc}{section}{AI disclosure}
OpenAI's ChatGPT assisted with developing and checking mathematical
arguments, including the Cholesky lower bound, searching the
literature, drafting and revising the manuscript, and writing
verification scripts. The author is responsible for the mathematical
claims, proofs and references.

\appendix
\section{Computing the forward pairing maps}\label{app:pair}

Following~\cite[Sections 4--5]{LiQR}, we construct the two maps of
Lemma~\ref{lem:restrict} by solving one congruence per component.
We batch updates to the same long coordinate to keep the cost
quasilinear.

Set $\lambda=1+\lceil\log |G|\rceil$ and discard trivial factors.
For the trivial group or $y=0$, use the identity maps.

\subsection{Splitting the cyclic factors}

Form a coprime base for the distinct values greater than one among
$d_\nu$ and $\gcd(d_\nu,y_\nu)$. Its elements $q>1$ are pairwise
coprime and may be composite. Bernstein's algorithms
\cite[Theorems 18.2 and 21.3]{Bernstein} give the base and express
each input as a product of base powers in sparse form.

For each modulus $d$ and each of its base powers $t=q^e$, $e>0$,
map the two coordinates $u,v$ to
\[
             u_t=u\bmod t,\qquad v_t=(d/t)^{-1}v\bmod t .
\]
These Chinese remainder maps preserve the pairing since
$\sum_t(d/t)u_tv_t\equiv uv\pmod d$. Apply the second map to $y$
as well. Components for distinct base elements have coprime
denominators, so the pairing vanishes modulo one exactly when each
component does.

Fix a base element $q$. The coordinates with $y_i=0$ are free.
Call the remaining coordinates active and write
\[
       d_i=q^{a_i+f_i},\qquad y_i=q^{a_i}c_i,\qquad
       \gcd(c_i,q)=1,\qquad f_i>0 .
\]
This works for composite $q$ because the base includes the gcd
data and the second map scales by a unit. Multiply $u_i$ by $c_i$
and $v_i$ by $c_i^{-1}$ modulo $d_i$. Now $y_i=q^{a_i}$ on the
active coordinates, so orthogonality means
\begin{equation}\label{eq:ker}
                           \sum_i u_i/q^{f_i}=0\pmod 1 .
\end{equation}

\subsection{Solving the orthogonality condition}

Use the identity maps on components with no active coordinates.
Otherwise sort the active coordinates by increasing $a_i$, breaking
ties by decreasing $f_i$. Mark the first index and each new strict
maximum of $f_i$ as a record.

For each unmarked $i$, let $j$ be the last preceding record.
Since $a_j\le a_i$ and $f_j\ge f_i$, we can eliminate $i$ by
\begin{equation}\label{eq:shear}
  u_j\gets u_j+q^{f_j-f_i}u_i\bmod d_j,\qquad
  v_i\gets v_i-q^{a_i-a_j}v_j\bmod d_i .
\end{equation}
The divisibilities $d_j\mid q^{f_j-f_i}d_i$ and
$d_i\mid q^{a_i-a_j}d_j$ make both maps well defined. Reversing
the signs gives the inverses. The two changes to the pairing cancel.
The second update sends $y_i$ to zero, freeing $u_i$.

Renumber the records $1,\ldots,l$. Both $a_i$ and $f_i$ now increase
strictly. Set $f_0=0$, $\delta_i=f_i-f_{i-1}$ and
$t_i=q^{a_i+f_{i-1}}$. To make the sum in~\eqref{eq:ker} telescope,
write the record coordinates as
\begin{equation}\label{eq:param}
           u_i=q^{\delta_i}z_i-z_{i+1}\bmod d_i,\qquad
           z_i\in\Z/t_i\Z,\quad z_{l+1}=0 .
\end{equation}
The map is well defined because $q^{\delta_i}t_i=d_i$ and
$t_{i+1}=q^{a_{i+1}-a_i}d_i$ for $i<l$. Since $q^{f_i}\mid d_i$,
any integer representatives give
\[
 \sum_{i=1}^l\frac{u_i}{q^{f_i}}
 \equiv\sum_{i=1}^l\left(\frac{z_i}{q^{f_{i-1}}}
                   -\frac{z_{i+1}}{q^{f_i}}\right)
 = z_1\equiv0\pmod1 .
\]
Back substitution proves injectivity. By the last coordinate,
the character in~\eqref{eq:ker} has image of order $q^{f_l}$. The kernel
has order $\prod_i d_i/q^{f_l}=\prod_i t_i$, so the map is onto
the kernel.

To compute $\phi$, solve~\eqref{eq:param} in decreasing index order,
\[
                  z_i=(u_i+z_{i+1})/q^{\delta_i}\bmod t_i .
\]
The division is exact because a preimage exists and $d_i$ is
divisible by $q^{\delta_i}$. The dual map $\psi$ sends $v_1$ to
$v_1\bmod t_1$ and for $i>1$ gives
\[
                  v'_i=v_i-q^{a_i-a_{i-1}}v_{i-1}\bmod t_i .
\]
Collecting the coefficients of $z_i$ in the pairing gives the
identity in Lemma~\ref{lem:restrict}. Forward substitution shows
that the dual map is onto. It sends $y$ to zero. Both maps act as
the identity on free coordinates.

The distinguished elements in different components have pairwise
coprime orders. Their product is $\ord(y)$, so the full target has
order $|G|/\ord(y)$ and the kernel of $\psi$ is $\langle y\rangle$.

\subsection{Bit cost}

The moduli and each reduced vector take $O(\lambda)$ bits apart
from indices. Let $X$ be the product of the distinct inputs to the
coprime base algorithm and $Y$ the product of the base elements.
Then $Y\mid X$ and $\log X\le 2\log|G|$. Set
$m=\lceil\log(8\lambda)\rceil$ in the auxiliary size parameters
of \cite[Theorems 18.2 and 21.3]{Bernstein}. The arithmetic costs
for the base and the exponents are $O(m^5\lambda\mu(12\lambda))$
and $O(m^3\lambda\mu(6\lambda))$, respectively. Fast multiplication,
exact division and gcd allow $\mu(t)=\log^{O(1)}(2+t)$ up to a
constant~\cite{BZ}.

Including copies for repeated moduli, the sparse lists have total
exponent weight $\sum_{i,q}e_{iq}\log q=\sum_i\log d_i$.
Grouping entries by bit length and using $O(\log(2\lambda))$-bit
indices keeps the list operations within the same soft
bound~\cite[Sections 5.1--5.2]{LiQR}.

For each original $d$, use a remainder tree to compute $d\bmod t^2$
for all its base powers $t$. Dividing each residue by $t$ gives
$(d/t)\bmod t$ without dividing the full modulus at every leaf.
The squared moduli have total length $O(\log d)$. Unit inversions,
splitting and normalization therefore cost $\SO(\lambda)$ for
setup and for each vector.

\step{Updating a record.}
In~\eqref{eq:shear}, let $I_j$ contain the indices assigned to record
$j$ and put $\ell_i=1+\lceil(a_i+f_i)\log q\rceil$. To update the
record only once, visit $I_j$ in order of increasing $f_i$.
Start with $R=p=0$ and at each visit set
\[
     R\gets (q^{f_i-p}R+u_i)\bmod q^{a_j+f_i},\qquad p\gets f_i .
\]
The sum $R$ holds the contributions of the processed $u_i$'s at
exponent $p$. Each change of exponent multiplies the previous
modulus by $q^{f_i-p}$, so the accumulation is exact. At the end
add $q^{f_j-p}R$ to $u_j$. Each visit costs $\SO(\ell_i)$ and the
final addition costs $\SO(\ell_j)$.

\step{Updating the dual coordinates.}
Copy $v_j$ into $w$ and visit $I_j$ in order of decreasing $f_i$.
Reduce $w$ successively modulo $q^{a_j+f_i}$ and use the residue
in the correction $q^{a_i-a_j}w$ to $v_i$. Each modulus divides
the previous one. Charge the first dividend to $j$ and each later
dividend to the preceding index. Keep the original $v_j$ for the
final dual map.

Compute powers as needed. The sets $I_j$ are disjoint, so both
scans cost $\SO(\lambda)$. The remaining operations in~\eqref{eq:param}
and its dual involve only adjacent records. Each length contributes
a constant number of times, giving the same cost for setup and per
vector.

\section{Nested row selection and bounded interpolation}\label{app:small}

We choose the first $s$ rows of $P$ to satisfy~\eqref{eq:bound}.
The first two lemmas select a single set of rows for
Section~\ref{sec:integer}. Recursion makes these sets nested.

Let $C_*=A[:,J_s]$ have independent columns and let $n$ bound both
dimensions. We use Euclidean vector norms and the spectral matrix
norm $\op{\cdot}$. For a full column rank matrix $C$ and a row list
$R$ selecting an invertible square submatrix, put
\[
              \I(C,R)=C(C[R,:])^{-1}.
\]
Each row gives the coefficients of that row of $C$ in the selected
basis. Invertible right multiplication preserves these coefficients.
If the prefixes $C_k=A[:,J_k]$ admit nested row lists $R_k$ with
$\op{\I(C_k,R_k)}\le K$, subtracting the interpolant in~\eqref{eq:schur}
gives
\begin{equation}\label{eq:interp}
                    \mx{S_k}\le (1+K)\sqrt n\,2^b .
\end{equation}
Thus it suffices to have $\log K=O(\log^2(2n))$. Set
\begin{equation}\label{eq:constants}
 d=\lceil\log n\rceil,\qquad W=64n,\qquad K=W^{d+3},
                 \qquad \delta=2^{-\lceil30\log K\rceil}.
\end{equation}
The number of fractional bits for mesh $\delta$ is the bit length
of $K^{30}-1$. Break ties by choosing the smallest index and use a fixed
rule for rounding midpoints.

\subsection{Preparing the orthonormal basis}\label{sec:qr}

The exact QR computation in~\cite[Theorem 1]{LiQR} can use the
single-panel procedure of Section~\ref{sec:onepanel}. It needs no
row selector.

\begin{lemma}[Rounding the orthonormal factor]\label{lem:qr}
The thin orthonormal factor $Q$ of $C_*$ in column order can be
rounded entrywise to mesh $\delta$ in $\SO(ns^2b)$ deterministic
bit operations. The rounded matrix $Q_0$ satisfies
$\op{Q_0-Q}\le n\delta$, $\op{Q_0}\le 2$ and $\sm(Q_0)\ge1/2$.
\end{lemma}
\begin{proof}
Use the integer matrix
\[
            \begin{pmatrix} C_*^T C_*\\ C_* \end{pmatrix}
\]
as one panel. Always pivot at $(i,i)$ in the top block.
After $k$ steps the two blocks are $C_*^T\Pi_k C_*$ and $\Pi_k C_*$,
where $\Pi_k$ projects orthogonally onto the orthogonal complement
of the first $k$ columns. Indeed, for $v=\Pi_k C_*[:,k+1]$ the pivot
is $\alpha=v^Tv>0$ and the next projector is $\Pi_k-vv^T/\alpha$.

Every entry has magnitude at most $n2^{2b}$ throughout. Choose the
least power of two strictly greater than $2n2^{2b}$ as the scale.
Computing the initial Gram matrix by dot products costs $\SO(ns^2b)$.
The leading Gram determinants are at most $(n2^{2b})^k$.
Lemma~\ref{lem:update} therefore gives the same total cost for the
pivots.

The next column of $Q$ is $v/\sqrt{\alpha}$. Its signs come from
$v$. The squares $v_j^2/\alpha$ have numerators and denominators
of $O(sh)$ bits by~\eqref{eq:border} applied to the panel. Binary
search using squared dyadic midpoints rounds each absolute value
in $\SO(sb)$ bit operations. The Frobenius error bounds the spectral
error by $n\delta$. The singular values of $Q$ are all one, which
gives the remaining bounds.
\end{proof}

The first $k$ columns of $Q$ equal $C_k$ times an invertible matrix,
since every leading block of the triangular QR factor is nonsingular.
From here on the algorithm uses only $Q_0$ and dyadic matrices.

\subsection{Selecting rows in one block}\label{sec:exchange}

\begin{lemma}[Dyadic row selection]\label{lem:local}
Let $C$ be a dyadic $m\times k$ matrix on the mesh~\eqref{eq:constants},
where $1\le k\le m\le n$, $\op C\le K$ and $\sm(C)\ge1/K$.
In $\SO(mk^2)$ bit operations we can find $k$ distinct rows $R$ and
a matrix $Z$ on the same mesh such that, for $X=\I(C,R)$,
\begin{equation}\label{eq:local}
                 \op X\le3n,\qquad \op{Z-X}\le K^{-15}.
\end{equation}
\end{lemma}
\begin{proof}
We add columns in order and exchange rows to limit the interpolation
coefficients. Each exchange more than doubles the absolute determinant
of the selected submatrix of a nearby matrix.

Start with $R$ empty and $Z$ of width zero. For each column $v$ of
$C$ in order, form $q=v-Zv_R$, choose $i$ maximizing $|q_i|$, and
set $w=q/q_i$. Append $i$ to $R$ and update
\begin{equation}\label{eq:append}
                   Z\gets [\,Z-wZ[i,:]\quad w\,].
\end{equation}
While $p=\max_{i,\ell}|Z_{i\ell}|>2$, choose a maximizing pair,
replace $R_\ell$ by $i$ and update
\begin{equation}\label{eq:exchange}
             Z\gets Z-\frac{Z[:,\ell]}{Z_{i\ell}}(Z[i,:]-e_\ell^T).
\end{equation}
Evaluate each right side exactly in the old coordinates. Round
the result once to the mesh, keeping the identity rows exact.

Before rounding,~\eqref{eq:append} interpolates the enlarged prefix
because the residual $q$ vanishes on the old rows. In~\eqref{eq:exchange}
the new pivot row becomes $e_\ell^T$ and the other selected rows stay
fixed. Solving for the old row $R_\ell$ in terms of the new rows
gives this change of basis.

\step{Rounding error.}
View the stored $Z$ as exact interpolation for a nearby prefix
$\widehat C$. If one update introduces rounding error $E$, change
the prefix by $E\widehat C[R,:]$ using the \emph{new} selected
rows. These rows stay fixed since $E[R,:]=0$. At each append,
extend the previous perturbation by a zero column.

For the first $10k\lceil\log K\rceil$ updates, the cumulative
perturbation in norm is at most
\[
       20nk\lceil\log K\rceil K\delta\le K^{-25}.
\]
Indeed, $\op E\le n\delta$ and $\op{\widehat C}\le2K$ by induction.
Every exact prefix of $C$ has least singular value at least $1/K$,
so $\sm(\widehat C)\ge1/(2K)$ over these updates.

\step{Number of exchanges.}
At each append, $q$ is the product of the enlarged nearby prefix
and a vector with last coordinate one. Thus $\op q\ge1/(2K)$ and
$|q_i|\ge1/(2K\sqrt n)$. The append is well defined and selects
a new row.

Each append multiplies the absolute selected determinant by $|q_i|$.
Each exchange multiplies it by $p>2$. Rounding leaves it unchanged.
Starting with the empty determinant, after $t$ appends and $e$
exchanges we have
\[
         2^e(2K\sqrt n)^{-t}
            \le |\det\widehat C[R,:]|\le (2K)^t .
\]
Hence $e\le t\log(4K^2\sqrt n)$. The update count $t+e$ stays
below the cap used in the rounding estimate.

At termination $\op Z\le2n$ and $\op{\widehat C[R,:]^{-1}}\le4nK$
because $\widehat C\,\widehat C[R,:]^{-1}=Z$. The inverse
perturbation formula applied to $C$ gives
$\op{C[R,:]^{-1}}\le8nK$. Thus
\[
 \op{X-Z}
   =\op{\big((C-\widehat C)-Z(C-\widehat C)[R,:]\big)C[R,:]^{-1}}
   \le (1+2n)K^{-25}\,8nK\le K^{-15}.
\]
This proves~\eqref{eq:local}.

\step{Intermediate bit lengths.}
A row exchange can express a minor in terms of a larger one.
To bound every intermediate entry we therefore control minors
of all orders. For $1\le j\le k$ put
\[
 H_j=\sum_{a=1}^j\frac1a,\qquad f_j=W^{1+H_k-H_j},\qquad
 F_j=f_j^j,\qquad F_0=1 .
\]
These quantities enter only the proof. We show by induction that
each $j$-minor of the stored $Z$ has absolute value at most $F_j$.
After an append each entry has magnitude at most $5$, since the
previous entries have magnitude at most $2$ and $\mx w\le1$.
Hadamard's inequality gives the bound.

At an exchange of width $t$, a $j$-minor before rounding is a
determinant ratio in the old basis. For the numerator, start with
the new basis rows and replace the $j$ rows indexed by the minor's
columns with the full rows indexed by its rows. In the new basis
this determinant equals the minor up to sign.

In the old basis at most $j+1$ numerator rows differ from unit rows,
including the exchanged row. The denominator has absolute value $p$.
Expanding along unit rows bounds the ratio by $F_{\min(t,j+1)}/p$
since the $F_j$ increase.

For $j<k$ we have $F_{j+1}/F_j=f_j/W$. If $p>f_j/(4\sqrt j)$,
the ratio is at most $F_j/2$ by $W\ge8\sqrt j$ and, when $j=t$,
by $p>2$. If $p\le f_j/(4\sqrt j)$, the exchanged column has
entries bounded by $1$. All other entries are bounded by $2p$
by~\eqref{eq:exchange}. Hadamard's inequality gives
$(2p\sqrt j)^j\le F_j/2$.

These bounds hold before rounding for all smaller minors as well.
By multilinearity the extra error from rounding is at most
\[
      \sum_{a=1}^j \binom ja^2 a!\,\delta^a F_{j-a}
         \le F_j\big(\exp(j^2\delta)-1\big)<F_j/2 .
\]
This completes the induction. Since $\log F_1=O(\log^2(2n))$, the
stored coordinates have polylogarithmic bit length. The terms in
each dot product share a dyadic denominator. Each output entry needs
only one final rounded quotient of polylogarithmic length. An update
costs $\SO(mk)$ bit operations, so all updates cost $\SO(mk^2)$.
\end{proof}

\subsection{Selecting rows for every prefix}

\begin{proposition}[Nested pivot rows]\label{prop:selector}
In $\SO(ns^2b)$ bit operations one can choose the first $s$ rows
of $P$ so that all $W_i$ for $1\le i\le s$ are invertible
and~\eqref{eq:bound} holds. Let $R_i$ list the first $i$ selected
original rows and let $C_i$ contain the first $i$ independent
columns under consideration. Then $\op{\I(C_i,R_i)}\le K$ for
$K$ in~\eqref{eq:constants}. Hence~\eqref{eq:selbound} holds with
$K_{\rm sel}=K$ for every prefix. The remaining rows may appear
in any order.
\end{proposition}
\begin{proof}
The left recursion orders a selected set of rows. The right recursion
chooses the remaining pivots from a rounded Schur complement.

Start with $Q_0$ from Lemma~\ref{lem:qr}. At a node $B_0$ of width
one, select a row whose entry has largest absolute value. Otherwise
write $B_0=[C\ D_0]$ with $k$ columns in $C$, where $k$ is half
the width rounded down. Apply Lemma~\ref{lem:local} to obtain $R$
and $Z$. Let $T$ list the remaining rows. Recurse on
\[
  B_1=C[R,:],\qquad
  B_2=\operatorname{round}_\delta\big(D_0[T,:]-Z[T,:]D_0[R,:]\big).
\]
Use the order returned on $R$, followed by the rows selected from
$T$. At the root append all unused rows.

The right branch uses the dyadic matrix $Z$ and the rounded block
$B_2$. The exact interpolant $X=\I(C,R)$, the exact Schur complement
$S$ and the inverses below appear only in the error analysis.

\step{Conditioning of the two blocks.}
Let $S=D_0[T,:]-X[T,:]D_0[R,:]$ and
$a=\max(1,\op{B_0},1/\sm(B_0))$. If $a\le K$, then
$\op{B_2-S}\le K^{-15}\op{B_0}+n\delta\le2K^{-14}$.
Since $C=XB_1$, we have $\sm(B_1)\ge\sm(B_0)/(3n)$.

For each vector $v$, choose $u$ so that $Cu+D_0v$ vanishes on $R$.
The remaining entries are $Sv$, so $\op{Sv}\ge\sm(B_0)\op v$.
Also $\op S\le (1+3n)\op{B_0}$. Thus $a$ grows by at most a factor
$W$ per level, including rounding. Its initial value is at
most two and the depth is at most $d$. Hence $a\le2W^d<K$
throughout, as required by the local selector.

\step{Interpolation for every prefix.}
We first transfer the bounds from each rounded block to its exact
Schur complement. Suppose $V=C_0[R,:]^{-1}$ for a prefix $C_0$ of
a node and $t=\op{\I(C_0,R)}\le K$. Then
$\op V\le t/\sm(C_0)\le K^2$. For $\op E\le 2K^{-14}$ the identity
\[
       \I(C_0+E,R)=(\I(C_0,R)+EV)(I+E[R,:]V)^{-1}
\]
shows that the selected submatrix stays invertible. The new interpolation
norm is at most $2t$ since $t\ge1$. Apply this to each prefix of $B_2$
and the corresponding exact Schur block.

At a leaf the norm is at most $\sqrt n$. Suppose both children
have prefix norms at most $t$. For prefixes in the left block,
the bound is $3nt$ by composition with $X$. For a longer prefix,
let $Y$ interpolate the additional columns of $S$ on the new rows
$V_0\subseteq T$, with $\op Y\le2t$. Extend $Y$ by zero rows on
$R$ to obtain $\bar Y$. Up to the ordering of $R$, the parent
interpolation matrix is
\begin{equation}\label{eq:parent}
                 [\, X-\bar Y X[V_0,:]\quad \bar Y\,].
\end{equation}
Indeed, subtract from a vector in the enlarged column span the
interpolant of its values on $R$. The residual vanishes on $R$
and its restriction to $T$ lies in the span of the new Schur columns.
Interpolating on $V_0$ gives~\eqref{eq:parent}. Only the zero vector
vanishes on all selected rows, proving invertibility. The norm is
at most $3n+2t(1+3n)\le Wt$.

At the root we obtain $\sqrt n\,W^d$. Returning from $Q_0$ to $Q$
costs at most another factor of two. Since $2\sqrt n\,W^d<K$,
invariance under right multiplication gives~\eqref{eq:interp} for
every selected prefix of $C_*$. Take $M$ to be the least power of
two strictly greater than $2(1+K)\sqrt n\,2^b$. Squaring both sides
allows an integer comparison.

\step{Bit cost.}
At a node with $m$ rows and width $w$, selection and Schur arithmetic
cost $\SO(mw^2)$. At each depth the widths sum to at most $s$ and
all row counts are at most $n$. The dyadic work therefore costs
$\SO(ns^2)$ in total. Lemma~\ref{lem:qr} gives the remaining
$\SO(ns^2b)$ cost.
\end{proof}

\section{Exact checks on small matrices}\label{app:checks}

Run \texttt{node checks/run-all.js} in the source directory to execute
the 23 checks. They compare exact integer and rational calculations
on finite examples. They do not test asymptotic running times.
The README lists the scripts by topic.

\step{Factor recovery and queries.}
The tests compare Lemma~\ref{lem:update} with signed minors on every
ternary matrix of orders one and two and on larger examples with
skipped columns. They check~\eqref{eq:code} against rational
elimination, including the rank-one example in Section~\ref{sec:prime}.
They also test composite bases, the Gram scan, two-panel recovery
and the row permutation in Section~\ref{sec:both}.

\step{Adaptive recovery.}
On all $19\,683$ ternary matrices of order three and 96 larger
matrices, \texttt{Check-Adaptive-LU.js} compares modular recovery
with exact elimination. For each of the $19\,778$ nonzero inputs,
it tests all four choices of denominator orientation in
Proposition~\ref{prop:rational} and checks that~\eqref{eq:paneltest}
rejects a deliberately corrupted factor. It also records $8\,345$
rejections at insufficient precision.

The independent Python checks in the archive compare both recovery
algorithms with exact elimination on $19\,943$ inputs, including
the zero matrix. They reproduce the order-ten example in
Section~\ref{sec:rational} separately and check $300\,790$ comparisons
for the upper cutoff and $90\,882$ width splits in
Propositions~\ref{prop:width} and~\ref{prop:compactwidth}.

\step{Row selection.}
Row-replacement determinants check interpolation with tied pivots,
repeated rows and a basis change with coefficient $2^{103}$.
The suite reconstructs all $6\,561$ ternary $2\times4$ matrices
and checks~\eqref{eq:finalrows} with dyadic rounding on all $624$
ternary $3\times2$ matrices of rank two.

\step{Profiles and projections.}
On 784 matrices, the suite checks Lemma~\ref{lem:replay} and
Proposition~\ref{prop:tree} against bordered Gram determinants
and counts each required dot product. It tests~\eqref{eq:leaf},
breakdown and partial pivoting on 108 matrices and compares 190
projected profiles with exact ones, including inputs that vanish
modulo the auxiliary prime.

\step{Free pivots and compression.}
The checks cover both interpolation systems and the Schur rows
and columns on 781 arbitrary and 51 constructed inputs. They test
\eqref{eq:compactblock} and 120 correction updates, including cases
where no denominator survives or an order drops below the digit base.

\step{Verification.}
The tests cover the Schur rank identity, minimum-valuation pivots,
Example~\ref{ex:sharp} and two levels of Chinese remaindering.
They verify~\eqref{eq:interprank} on all $234\,882$ invertible
submatrices of positive order in the $19\,683$ ternary matrices
of order three. One modular match leaves a nonzero Schur complement.

\step{Integer factors and recovery.}
The suite checks cyclic splittings, integrality and centered lifts
in Section~\ref{sec:integer}, as well as 24 unimodular lifts modulo
$60$ and 48 products. In 96 trials over $\Z/211^6\Z$ it recovers
$2\,534$ marked entries, including $1\,521$ nonzero errors divisible
by $211$.

\step{Discrepancies.}
Tests cover signed shifts, kernel witnesses, rigidity, the mixed
term in~\eqref{eq:norm}, exceptional blocks, finite-field ranks
and the partial norms of Proposition~\ref{prop:norms}.
The separate script \texttt{checks/LU-Leading-Checks.js} tests the
leading-square inequalities, truncated prefixes and prime-power
window identities of Theorem~\ref{th:inertia}.

\step{Output size.}
The tests verify the identities for~\eqref{eq:hardinput},
repetition counts on both sides of $r^8=n^5$, the finite estimate
in Lemma~\ref{lem:cancel} and the Sylvester construction at four
input heights.

\step{Exact Cholesky decomposition.}
The Python script \texttt{checks/cholesky.py} checks
\eqref{eq:chol-code} against rational symmetric elimination and
reconstructs the input from the encoded columns. For the trees
in~\eqref{eq:chol-tree} it also tests the decay, reduced denominators
and column ratios in Theorem~\ref{thm:chol-lower}. Singular Gram
matrices test zero columns before and between positive pivots.

\begingroup
\small
\raggedright
\bibliographystyle{alpha}
\bibliography{Fast-Exact-Gaussian-Elimination-and-LU}
\endgroup
\end{document}